\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\needspace}[1]{\Needspace*{#1}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\SO}{\mathrm{SO}}

\newcommand{\PGSO}{\mathrm{PGSO}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\std}{\mathrm{std}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\isosum}{\boxplus}
\newcommand{\fg}{\mathfrak{g}}

\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\expandafter\def\csname IIa@cor:cone\endcsname{10.6}\expandafter\def\csname IIaN@cor:cone\endcsname{Corollary~10.6}
\expandafter\def\csname IIa@cor:landing-split\endcsname{9.9}\expandafter\def\csname IIaN@cor:landing-split\endcsname{Corollary~9.9}
\expandafter\def\csname IIa@cor:noncuspidal-eight\endcsname{7.1}\expandafter\def\csname IIaN@cor:noncuspidal-eight\endcsname{Corollary~7.1}
\expandafter\def\csname IIa@cor:split-lift\endcsname{6.7}\expandafter\def\csname IIaN@cor:split-lift\endcsname{Corollary~6.7}
\expandafter\def\csname IIa@eq:I1I2\endcsname{10.1}\expandafter\def\csname IIaN@eq:I1I2\endcsname{(10.1)}
\expandafter\def\csname IIa@eq:L3E\endcsname{1.3}\expandafter\def\csname IIaN@eq:L3E\endcsname{(1.3)}
\expandafter\def\csname IIa@eq:all-forms\endcsname{6.4}\expandafter\def\csname IIaN@eq:all-forms\endcsname{(6.4)}
\expandafter\def\csname IIa@eq:count3\endcsname{10.3}\expandafter\def\csname IIaN@eq:count3\endcsname{(10.3)}
\expandafter\def\csname IIa@eq:counts\endcsname{10.2}\expandafter\def\csname IIaN@eq:counts\endcsname{(10.2)}
\expandafter\def\csname IIa@eq:decisive\endcsname{5.1}\expandafter\def\csname IIaN@eq:decisive\endcsname{(5.1)}
\expandafter\def\csname IIa@eq:four-lines\endcsname{10.6}\expandafter\def\csname IIaN@eq:four-lines\endcsname{(10.6)}
\expandafter\def\csname IIa@eq:no-trivial\endcsname{4.1}\expandafter\def\csname IIaN@eq:no-trivial\endcsname{(4.1)}
\expandafter\def\csname IIa@eq:not-adjoint\endcsname{6.2}\expandafter\def\csname IIaN@eq:not-adjoint\endcsname{(6.2)}
\expandafter\def\csname IIa@eq:parameter\endcsname{2.1}\expandafter\def\csname IIaN@eq:parameter\endcsname{(2.1)}
\expandafter\def\csname IIa@eq:refined\endcsname{8.1}\expandafter\def\csname IIaN@eq:refined\endcsname{(8.1)}
\expandafter\def\csname IIa@eq:shape\endcsname{1.2}\expandafter\def\csname IIaN@eq:shape\endcsname{(1.2)}
\expandafter\def\csname IIa@eq:split-support\endcsname{6.3}\expandafter\def\csname IIaN@eq:split-support\endcsname{(6.3)}
\expandafter\def\csname IIa@eq:stable-identity\endcsname{3.1}\expandafter\def\csname IIaN@eq:stable-identity\endcsname{(3.1)}
\expandafter\def\csname IIa@eq:strict-bound\endcsname{6.1}\expandafter\def\csname IIaN@eq:strict-bound\endcsname{(6.1)}
\expandafter\def\csname IIa@eq:three-terms\endcsname{3.2}\expandafter\def\csname IIaN@eq:three-terms\endcsname{(3.2)}
\expandafter\def\csname IIa@eq:two-lines\endcsname{10.4}\expandafter\def\csname IIaN@eq:two-lines\endcsname{(10.4)}
\expandafter\def\csname IIa@eq:two-lines-bounds\endcsname{10.5}\expandafter\def\csname IIaN@eq:two-lines-bounds\endcsname{(10.5)}
\expandafter\def\csname IIa@eq:two-maps\endcsname{1.1}\expandafter\def\csname IIaN@eq:two-maps\endcsname{(1.1)}
\expandafter\def\csname IIa@lem:A4\endcsname{10.12}\expandafter\def\csname IIaN@lem:A4\endcsname{Lemma~10.12}
\expandafter\def\csname IIa@lem:G2-classes\endcsname{9.3}\expandafter\def\csname IIaN@lem:G2-classes\endcsname{Lemma~9.3}
\expandafter\def\csname IIa@lem:GL7-transfers\endcsname{2.10}\expandafter\def\csname IIaN@lem:GL7-transfers\endcsname{Lemma~2.10}
\expandafter\def\csname IIa@lem:GST-fixed-S\endcsname{5.4}\expandafter\def\csname IIaN@lem:GST-fixed-S\endcsname{Lemma~5.4}
\expandafter\def\csname IIa@lem:SO8-parameter\endcsname{2.8}\expandafter\def\csname IIaN@lem:SO8-parameter\endcsname{Lemma~2.8}
\expandafter\def\csname IIa@lem:adjoint-type\endcsname{2.9}\expandafter\def\csname IIaN@lem:adjoint-type\endcsname{Lemma~2.9}
\expandafter\def\csname IIa@lem:all-sums\endcsname{2.2}\expandafter\def\csname IIaN@lem:all-sums\endcsname{Lemma~2.2}
\expandafter\def\csname IIa@lem:average\endcsname{5.3}\expandafter\def\csname IIaN@lem:average\endcsname{Lemma~5.3}
\expandafter\def\csname IIa@lem:clifford\endcsname{10.11}\expandafter\def\csname IIaN@lem:clifford\endcsname{Lemma~10.11}
\expandafter\def\csname IIa@lem:closure-basic\endcsname{2.5}\expandafter\def\csname IIaN@lem:closure-basic\endcsname{Lemma~2.5}
\expandafter\def\csname IIa@lem:compact-forms\endcsname{3.1}\expandafter\def\csname IIaN@lem:compact-forms\endcsname{Lemma~3.1}
\expandafter\def\csname IIa@lem:corrections\endcsname{3.2}\expandafter\def\csname IIaN@lem:corrections\endcsname{Lemma~3.2}
\expandafter\def\csname IIa@lem:cubic-adjoint\endcsname{6.4}\expandafter\def\csname IIaN@lem:cubic-adjoint\endcsname{Lemma~6.4}
\expandafter\def\csname IIa@lem:density\endcsname{2.3}\expandafter\def\csname IIaN@lem:density\endcsname{Lemma~2.3}
\expandafter\def\csname IIa@lem:disjoint\endcsname{4.1}\expandafter\def\csname IIaN@lem:disjoint\endcsname{Proposition~4.1}
\expandafter\def\csname IIa@lem:dual-constituents\endcsname{9.2}\expandafter\def\csname IIaN@lem:dual-constituents\endcsname{Lemma~9.2}
\expandafter\def\csname IIa@lem:elements\endcsname{10.1}\expandafter\def\csname IIaN@lem:elements\endcsname{Lemma~10.1}
\expandafter\def\csname IIa@lem:exponent-forces\endcsname{6.3}\expandafter\def\csname IIaN@lem:exponent-forces\endcsname{Lemma~6.3}
\expandafter\def\csname IIa@lem:finite-expansion\endcsname{5.5}\expandafter\def\csname IIaN@lem:finite-expansion\endcsname{Lemma~5.5}
\expandafter\def\csname IIa@lem:levi-bound\endcsname{5.2}\expandafter\def\csname IIaN@lem:levi-bound\endcsname{Lemma~5.2}
\expandafter\def\csname IIa@lem:levi-count\endcsname{6.5}\expandafter\def\csname IIaN@lem:levi-count\endcsname{Lemma~6.5}
\expandafter\def\csname IIa@lem:no-weighted\endcsname{8.2}\expandafter\def\csname IIaN@lem:no-weighted\endcsname{Lemma~8.2}
\expandafter\def\csname IIa@lem:orthogonal\endcsname{9.5}\expandafter\def\csname IIaN@lem:orthogonal\endcsname{Lemma~9.5}
\expandafter\def\csname IIa@lem:pairs\endcsname{9.10}\expandafter\def\csname IIaN@lem:pairs\endcsname{Lemma~9.10}
\expandafter\def\csname IIa@lem:pencil\endcsname{10.10}\expandafter\def\csname IIaN@lem:pencil\endcsname{Lemma~10.10}
\expandafter\def\csname IIa@lem:pgl3-term\endcsname{8.3}\expandafter\def\csname IIaN@lem:pgl3-term\endcsname{Lemma~8.3}
\expandafter\def\csname IIa@lem:plane\endcsname{10.9}\expandafter\def\csname IIaN@lem:plane\endcsname{Lemma~10.9}
\expandafter\def\csname IIa@lem:pole-order\endcsname{2.6}\expandafter\def\csname IIaN@lem:pole-order\endcsname{Lemma~2.6}
\expandafter\def\csname IIa@lem:projection\endcsname{10.7}\expandafter\def\csname IIaN@lem:projection\endcsname{Lemma~10.7}
\expandafter\def\csname IIa@lem:quadratic\endcsname{10.8}\expandafter\def\csname IIaN@lem:quadratic\endcsname{Lemma~10.8}
\expandafter\def\csname IIa@lem:quadratic-summand\endcsname{6.2}\expandafter\def\csname IIaN@lem:quadratic-summand\endcsname{Lemma~6.2}
\expandafter\def\csname IIa@lem:release\endcsname{2.1}\expandafter\def\csname IIaN@lem:release\endcsname{Lemma~2.1}
\expandafter\def\csname IIa@lem:semisimple\endcsname{2.4}\expandafter\def\csname IIaN@lem:semisimple\endcsname{Lemma~2.4}
\expandafter\def\csname IIa@lem:shape-closed\endcsname{10.2}\expandafter\def\csname IIaN@lem:shape-closed\endcsname{Lemma~10.2}
\expandafter\def\csname IIa@lem:sieve\endcsname{A.1}\expandafter\def\csname IIaN@lem:sieve\endcsname{Lemma~A.1}
\expandafter\def\csname IIa@lem:std-semisimple\endcsname{2.4}\expandafter\def\csname IIaN@lem:std-semisimple\endcsname{Lemma~2.4}
\expandafter\def\csname IIa@lem:taibi\endcsname{B.1}\expandafter\def\csname IIaN@lem:taibi\endcsname{Lemma~B.1}
\expandafter\def\csname IIa@lem:twist-classes\endcsname{5.1}\expandafter\def\csname IIaN@lem:twist-classes\endcsname{Lemma~5.1}
\expandafter\def\csname IIa@lem:two-gl2\endcsname{9.13}\expandafter\def\csname IIaN@lem:two-gl2\endcsname{Lemma~9.13}
\expandafter\def\csname IIa@lem:type\endcsname{9.4}\expandafter\def\csname IIaN@lem:type\endcsname{Lemma~9.4}
\expandafter\def\csname IIa@prop:identities\endcsname{10.3}\expandafter\def\csname IIaN@prop:identities\endcsname{Proposition~10.3}
\expandafter\def\csname IIa@prop:irreducible\endcsname{10.4}\expandafter\def\csname IIaN@prop:irreducible\endcsname{Proposition~10.4}
\expandafter\def\csname IIa@prop:landing-cuspidal\endcsname{9.6}\expandafter\def\csname IIaN@prop:landing-cuspidal\endcsname{Proposition~9.6}
\expandafter\def\csname IIa@prop:landing-induced\endcsname{9.8}\expandafter\def\csname IIaN@prop:landing-induced\endcsname{Proposition~9.8}
\expandafter\def\csname IIa@prop:levi-parameter\endcsname{9.7}\expandafter\def\csname IIaN@prop:levi-parameter\endcsname{Proposition~9.7}
\expandafter\def\csname IIa@prop:semistable\endcsname{10.5}\expandafter\def\csname IIaN@prop:semistable\endcsname{Proposition~10.5}
\expandafter\def\csname IIa@prop:split-vanishes\endcsname{6.6}\expandafter\def\csname IIaN@prop:split-vanishes\endcsname{Proposition~6.6}
\expandafter\def\csname IIa@prop:trichotomy\endcsname{8.1}\expandafter\def\csname IIaN@prop:trichotomy\endcsname{Proposition~8.1}
\expandafter\def\csname IIa@prop:uniqueness\endcsname{9.11}\expandafter\def\csname IIaN@prop:uniqueness\endcsname{Proposition~9.11}
\expandafter\def\csname IIa@rem:closure-condition\endcsname{9.12}\expandafter\def\csname IIaN@rem:closure-condition\endcsname{Remark~9.12}
\expandafter\def\csname IIa@rem:infinitesimal-seven\endcsname{7.2}\expandafter\def\csname IIaN@rem:infinitesimal-seven\endcsname{Remark~7.2}
\expandafter\def\csname IIa@sec:assumed\endcsname{2}\expandafter\def\csname IIaN@sec:assumed\endcsname{Section~2}
\expandafter\def\csname IIa@sec:complements\endcsname{A}\expandafter\def\csname IIaN@sec:complements\endcsname{Appendix~A}
\expandafter\def\csname IIa@sec:declarations\endcsname{C}\expandafter\def\csname IIaN@sec:declarations\endcsname{Appendix~C}
\expandafter\def\csname IIa@sec:exclusion\endcsname{4}\expandafter\def\csname IIaN@sec:exclusion\endcsname{Section~4}
\expandafter\def\csname IIa@sec:forms\endcsname{8}\expandafter\def\csname IIaN@sec:forms\endcsname{Section~8}
\expandafter\def\csname IIa@sec:intro\endcsname{1}\expandafter\def\csname IIaN@sec:intro\endcsname{Section~1}
\expandafter\def\csname IIa@sec:landing\endcsname{9}\expandafter\def\csname IIaN@sec:landing\endcsname{Section~9}
\expandafter\def\csname IIa@sec:lean-lines\endcsname{C}\expandafter\def\csname IIaN@sec:lean-lines\endcsname{Appendix~C}
\expandafter\def\csname IIa@sec:proof\endcsname{7}\expandafter\def\csname IIaN@sec:proof\endcsname{Section~7}
\expandafter\def\csname IIa@sec:reducible\endcsname{6}\expandafter\def\csname IIaN@sec:reducible\endcsname{Section~6}
\expandafter\def\csname IIa@sec:shape\endcsname{10}\expandafter\def\csname IIaN@sec:shape\endcsname{Section~10}
\expandafter\def\csname IIa@sec:taibi\endcsname{B}\expandafter\def\csname IIaN@sec:taibi\endcsname{Appendix~B}
\expandafter\def\csname IIa@ss:chenevier\endcsname{9.1}\expandafter\def\csname IIaN@ss:chenevier\endcsname{Section~9.1}
\expandafter\def\csname IIa@ss:compact-removal\endcsname{6.4}\expandafter\def\csname IIaN@ss:compact-removal\endcsname{Section~6.4}
\expandafter\def\csname IIa@ss:comparison\endcsname{8.2}\expandafter\def\csname IIaN@ss:comparison\endcsname{Section~8.2}
\expandafter\def\csname IIa@ss:cyclic-cubic\endcsname{5}\expandafter\def\csname IIaN@ss:cyclic-cubic\endcsname{Section~5}
\expandafter\def\csname IIa@ss:elements\endcsname{10.1}\expandafter\def\csname IIaN@ss:elements\endcsname{Section~10.1}
\expandafter\def\csname IIa@ss:endoscopic\endcsname{8.1}\expandafter\def\csname IIaN@ss:endoscopic\endcsname{Section~8.1}
\expandafter\def\csname IIa@ss:four-lemmas\endcsname{10.5}\expandafter\def\csname IIaN@ss:four-lemmas\endcsname{Section~10.5}
\expandafter\def\csname IIa@ss:identities\endcsname{10.2}\expandafter\def\csname IIaN@ss:identities\endcsname{Section~10.2}
\expandafter\def\csname IIa@ss:identity\endcsname{3}\expandafter\def\csname IIaN@ss:identity\endcsname{Section~3}
\expandafter\def\csname IIa@ss:irreducible\endcsname{10.3}\expandafter\def\csname IIaN@ss:irreducible\endcsname{Section~10.3}
\expandafter\def\csname IIa@ss:landing-cuspidal\endcsname{9.3}\expandafter\def\csname IIaN@ss:landing-cuspidal\endcsname{Section~9.3}
\expandafter\def\csname IIa@ss:landing-forms\endcsname{9.5}\expandafter\def\csname IIaN@ss:landing-forms\endcsname{Section~9.5}
\expandafter\def\csname IIa@ss:landing-induced\endcsname{9.4}\expandafter\def\csname IIaN@ss:landing-induced\endcsname{Section~9.4}
\expandafter\def\csname IIa@ss:levi-count\endcsname{6.2}\expandafter\def\csname IIaN@ss:levi-count\endcsname{Section~6.2}
\expandafter\def\csname IIa@ss:levi-parameter\endcsname{9.4}\expandafter\def\csname IIaN@ss:levi-parameter\endcsname{Section~9.4}
\expandafter\def\csname IIa@ss:levis\endcsname{9.7}\expandafter\def\csname IIaN@ss:levis\endcsname{Section~9.7}
\expandafter\def\csname IIa@ss:lift\endcsname{2.3}\expandafter\def\csname IIaN@ss:lift\endcsname{Section~2.3}
\expandafter\def\csname IIa@ss:noncyclic\endcsname{4.2}\expandafter\def\csname IIaN@ss:noncyclic\endcsname{Section~4.2}
\expandafter\def\csname IIa@ss:orthogonal\endcsname{9.2}\expandafter\def\csname IIaN@ss:orthogonal\endcsname{Section~9.2}
\expandafter\def\csname IIa@ss:other-lifts\endcsname{8.3}\expandafter\def\csname IIaN@ss:other-lifts\endcsname{Section~8.3}
\expandafter\def\csname IIa@ss:proof-landing\endcsname{9.4}\expandafter\def\csname IIaN@ss:proof-landing\endcsname{Section~9.4}
\expandafter\def\csname IIa@ss:proof-landing-all\endcsname{9.7}\expandafter\def\csname IIaN@ss:proof-landing-all\endcsname{Section~9.7}
\expandafter\def\csname IIa@ss:proof-shape\endcsname{10.6}\expandafter\def\csname IIaN@ss:proof-shape\endcsname{Section~10.6}
\expandafter\def\csname IIa@ss:quoted\endcsname{4.1}\expandafter\def\csname IIaN@ss:quoted\endcsname{Section~4.1}
\expandafter\def\csname IIa@ss:release\endcsname{2.1}\expandafter\def\csname IIaN@ss:release\endcsname{Section~2.1}
\expandafter\def\csname IIa@ss:semistable\endcsname{10.4}\expandafter\def\csname IIaN@ss:semistable\endcsname{Section~10.4}
\expandafter\def\csname IIa@ss:shape-sums\endcsname{6.1}\expandafter\def\csname IIaN@ss:shape-sums\endcsname{Section~6.1}
\expandafter\def\csname IIa@ss:sources\endcsname{2.2}\expandafter\def\csname IIaN@ss:sources\endcsname{Section~2.2}
\expandafter\def\csname IIa@ss:split-lift\endcsname{6.5}\expandafter\def\csname IIaN@ss:split-lift\endcsname{Section~6.5}
\expandafter\def\csname IIa@ss:split-terms\endcsname{6.3}\expandafter\def\csname IIaN@ss:split-terms\endcsname{Section~6.3}
\expandafter\def\csname IIa@ss:uniqueness\endcsname{9.6}\expandafter\def\csname IIaN@ss:uniqueness\endcsname{Section~9.6}
\expandafter\def\csname IIa@thm:GST\endcsname{2.7}\expandafter\def\csname IIaN@thm:GST\endcsname{Theorem~2.7}
\expandafter\def\csname IIa@thm:chenevier\endcsname{9.1}\expandafter\def\csname IIaN@thm:chenevier\endcsname{Theorem~9.1}
\expandafter\def\csname IIa@thm:descent\endcsname{1.2}\expandafter\def\csname IIaN@thm:descent\endcsname{Theorem~1.2}
\expandafter\def\csname IIa@thm:exclusion\endcsname{1.1}\expandafter\def\csname IIaN@thm:exclusion\endcsname{Theorem~1.1}
\expandafter\def\csname IIa@thm:forms\endcsname{1.6}\expandafter\def\csname IIaN@thm:forms\endcsname{Theorem~1.6}
\expandafter\def\csname IIa@thm:intro-forms\endcsname{1.4}\expandafter\def\csname IIaN@thm:intro-forms\endcsname{Theorem~1.4}
\expandafter\def\csname IIa@thm:landing\endcsname{1.7}\expandafter\def\csname IIaN@thm:landing\endcsname{Theorem~1.7}
\expandafter\def\csname IIa@thm:main\endcsname{1.5}\expandafter\def\csname IIaN@thm:main\endcsname{Theorem~1.5}
\expandafter\def\csname IIa@thm:noncuspidal\endcsname{9.14}\expandafter\def\csname IIaN@thm:noncuspidal\endcsname{Theorem~9.14}
\expandafter\def\csname IIa@thm:reducible\endcsname{6.1}\expandafter\def\csname IIaN@thm:reducible\endcsname{Theorem~6.1}
\expandafter\def\csname IIa@thm:shape\endcsname{1.3}\expandafter\def\csname IIaN@thm:shape\endcsname{Theorem~1.3}
\expandafter\def\csname IIa@thm:takanashi\endcsname{4.2}\expandafter\def\csname IIaN@thm:takanashi\endcsname{Theorem~4.2}%
\newcommand{\IIa}[1]{\csname IIa@#1\endcsname}
\newcommand{\IIan}[1]{\csname IIaN@#1\endcsname}
\newcommand{\acref}[1]{\cite[\IIan{#1}]{Jas26b}}

\newcommand{\acrefs}[2]{\cite[#1]{Jas26b}}

\newcommand{\aeqref}[1]{\cite[\IIan{#1}]{Jas26b}}
\begin{document}

\title[The image of the functorial transfer from $G_2$ to $\mathrm{GL}_7$]{The image of the functorial transfer from $\texorpdfstring{\boldsymbol{G_2}}{G₂}$ to $\texorpdfstring{\boldsymbol{\mathrm{GL}_7}}{GL₇}$}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{January 1, 2027}
\hypersetup{pdftitle={The image of the functorial transfer from G₂ to GL₇},pdfauthor={Manvir Jaswal},pdfkeywords={Functoriality, exceptional group G₂, Langlands parameters, Galois representations, exterior cube L-function}}

\begin{abstract}
We determine the image of the functorial transfer from the group $G_2$ to $\mathrm{GL}_7$ over a number field $F$, using the correspondence for $\mathrm{GL}_n$ stated in the Lean~4 library constantterm/gln in terms of a locally compact group $L_F$; a companion paper constructs the transfer. Every continuous homomorphism $L_F\to G_2(\mathbb{C})$ whose image has reductive Zariski closure has, at almost all places, the Satake classes of an automorphic representation of $G_2$, which can be taken cuspidal when the image has finite centralizer. For one type of image this uses the theta lift from $\mathrm{PU}_3$ to $G_2$: the last part of the paper proves that the lift has a non-zero Whittaker coefficient and, under a condition at one split place, that it is cuspidal. With the library's correspondence with geometric Galois representations, the $L$-algebraic discrete automorphic representations of the forms of $G_2$ have Galois representations with values in $G_2(\overline{\mathbb{Q}}_\ell)$, and every Galois representation with values in $G_2(\overline{\mathbb{Q}}_\ell)$ whose composite with the seven-dimensional representation is semisimple and geometric comes from an automorphic representation of $G_2$. The partial exterior cube $L$-function of a unitary cuspidal representation of $\mathrm{GL}_7$ has a pole at $s=1$ exactly when its parameter is, up to a character of order dividing three, a homomorphism into $G_2(\mathbb{C})$; by a lemma of Hundley and Liu and a theorem of Leen, this is when a twist of the representation by a character of order dividing three is a weak transfer from $G_2$.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:introD}

This paper uses the Langlands correspondence for $\GL_n$ over a number field $F$ in the form stated in the Lean library \cite{gln}, in terms of the group $L_F$ that the library attaches to $F$ (\cite[\IIan{ss:release}]{Jas26b} and \cref{sec:hypD}). Let $\A$ be the ring of adeles of $F$, and let $G_2$ be the split group of type $G_2$ over $F$, whose dual group $G_2(\C)$ has the representation $\std$ of dimension seven. We write $c(\Pi_v)$ for the Satake class of an automorphic representation $\Pi$ at a place $v$ where it is unramified (the Satake parameter of $\Pi_v$), a semisimple conjugacy class of the dual group. An \emph{isobaric sum} of degree $n$ is a formal sum $\Pi=\isosum_i\tau_i|\det|^{s_i}$, where $\tau_i$ is a unitary cuspidal automorphic representation of $\GL_{n_i}(\A)$, $s_i$ is real and $\sum_in_i=n$; these are the isobaric automorphic representations of $\GL_n(\A)$. We call the $s_i$ the \emph{exponents} of $\Pi$, and $\Pi$ a \emph{unitary sum} when they all vanish; a sum with a non-zero exponent can be a unitary representation and is not a unitary sum. The Satake class of $\Pi$ at a place where all $\tau_i$ are unramified is the union of the classes $q_v^{-s_i}c(\tau_{i,v})$, and $\Pi$ is determined by its Satake classes at almost all places, by strong multiplicity one \cite[Theorem~4.4]{JS81}. An isobaric sum $\Pi_7$ of degree $7$ is a \emph{weak transfer} of an automorphic representation $\pi$ of $G_2(\A)$, or of a form of $G_2$ over $F$, if $c(\Pi_{7,v})=\std(c(\pi_v))$ for almost all places $v$; nothing is asked at the archimedean places.

Every discrete automorphic representation $\pi$ of a form of $G_2$ over $F$ has a weak transfer $\Pi_7$ to $\GL_7$, and to every automorphic representation $\pi$ of such a form belongs a continuous homomorphism $\varphi\colon L_F\to G_2(\C)$, whose image has reductive Zariski closure, such that at almost all places $v$ the semisimple part of $\varphi(\mathrm{Frob}_v)$ is conjugate to $c(\pi_v)$ \acrefs{Theorems~\IIa{thm:main}, \IIa{thm:forms} and~\IIa{thm:landing}}{thm:main,thm:forms,thm:landing}. It is unique up to conjugation in $G_2(\C)$, and when $\pi$ is discrete $\std\circ\varphi$ is the parameter of $\Pi_7$. This paper determines the image of the transfer, in three forms. We find the homomorphisms $L_F\to G_2(\C)$ that belong to automorphic representations, the Galois representations with values in $G_2(\bar{\Q}_\ell)$ that belong to automorphic representations of $G_2$, and the cuspidal automorphic representations of $\GL_7(\A)$ that are weak transfers.

\subsection*{What is used from the correspondence}
We use the Langlands correspondence for $\GL_n$ over $F$ as stated in \cite{gln}. The unitary sums of degree $n$ correspond bijectively to isomorphism classes of continuous unitary representations of $L_F$ of dimension $n$, with the unitary cuspidal representations corresponding to the irreducible ones. At almost all places the eigenvalues at geometric Frobenius are those of the Satake class. Unitary cuspidal representations are tempered at every place. A unitary Hecke character gives a character of $L_F$ through the quotient of $L_F$ onto the Weil group of $F$ and the inverse of the reciprocity isomorphism of that group. Sums, duals, twists and tensor products follow, and every isobaric sum, unitary or not, has a parameter (\cref{lem:D-sums}).

We also use three further statements of \cite{gln}. The first concerns the archimedean places: if the Satake classes of an isobaric sum $\Pi_R$ are, at almost all places, the images of those of $\Pi$ under an algebraic representation $R$ of $\GL_n(\C)$, then the same holds for the Langlands parameters at the archimedean places, and so for the infinitesimal characters. The second concerns Galois representations. For a prime $\ell$ and an isomorphism $\iota\colon\C\to\bar{\Q}_\ell$, the $L$-algebraic isobaric sums of degree $n$ correspond bijectively to isomorphism classes of semisimple geometric representations, of dimension $n$ over $\bar{\Q}_\ell$, of the Galois group of $\bar{\Q}$ over $F$. Here \emph{$L$-algebraic} is in the sense of Buzzard and Gee \cite[Definitions~2.3.1 and~3.1.1]{BG14}; for $\GL_n$ it means that the infinitesimal character at each embedding of $F$ in $\C$ is a multiset of $n$ integers. The third is that all these statements hold over every finite extension of $F$, for the subgroup of $L_F$ attached to it. Besides \cite{gln} and the results of \cite{Jas26b}, whose transfer rests on the preprints \cite{GST26} and \cite{Jas26a}, the theorems rest on results cited where they are used, some of them preprints.

\subsection*{The converse}
A continuous homomorphism $\varphi\colon L_F\to G_2(\C)$ is \emph{semisimple} if the Zariski closure of its image is reductive, and an automorphic representation $\pi$ of a form of $G_2$ over $F$ \emph{has the classes of $\varphi$} if $c(\pi_v)$ is the class of the semisimple part of $\varphi(\mathrm{Frob}_v)$ for almost all places $v$. Every $\pi$ has the classes of a semisimple $\varphi$ (\cref{thm:D-transfer}), and the converse asks for a $\pi$ with the classes of a given $\varphi$. We call $\varphi$ \emph{elliptic} if it is semisimple and its image has finite centralizer in $G_2(\C)$. In the classification of Mok the parameters with finite centralizer are called square-integrable, and elliptic has a wider sense there \cite[Section~5.1]{Mok15}. A cuspidal automorphic representation of $G_2(\A)$ is \emph{globally generic} if some function in it has a non-zero Whittaker coefficient.

\needspace{8\baselineskip}
\begin{theorem}\label{thm:converse}
Let $\varphi\colon L_F\to G_2(\C)$ be a continuous homomorphism whose image has reductive Zariski closure. Then there is an automorphic representation $\pi$ of $G_2(\A)$ such that $c(\pi_v)$ is the class of the semisimple part of $\varphi(\mathrm{Frob}_v)$ for almost all places $v$ of $F$. If $\varphi$ is elliptic, then $\pi$ can be taken cuspidal, and globally generic unless the image of $\varphi$ lies in a conjugate of $\SO_4(\C)$ and fixes no non-zero vector under $\std$, that is, unless $\varphi$ is of type \textup{(E3)} of \cref{ss:sorting}. If $\varphi$ is not elliptic, every constituent of a representation induced from a suitable cuspidal automorphic representation of a proper Levi subgroup is such a $\pi$.
\end{theorem}

For $\varphi$ not elliptic the theorem gives the constituents of an induced representation, and whether one of them occurs in the residual spectrum is not addressed. The semisimple homomorphisms that are not elliptic have image in a proper Levi subgroup (\cref{thm:nonelliptic}). The elliptic ones are sorted by the Zariski closure $H$ of their image into four types, (E1) to (E4) of \cref{ss:sorting}. In type (E1), $\std\circ\varphi$ is irreducible. By \cref{lem:bounded} and \cite[\texttt{Param.Bijection}]{gln} this gives a unitary cuspidal representation of $\GL_7(\A)$. Its partial exterior cube $L$-function has a pole at $s=1$ by \cref{lem:D-poles}\textup{(b)}, as shown in \cref{thm:E1}, and the theorem of Hundley and Liu \cite[Theorem~1.0.2]{HL23} gives a globally generic cuspidal $\pi$ with the classes of $\varphi$. One step of its proof is treated in \cref{ss:E1} (\cref{lem:HL}). In type (E2), $H$ fixes a non-zero vector; it lies in a conjugate of $\SL_3(\C)$, and $\pi$ is found in the theta lift from $\PGL_3$ of Gan and Savin (\cref{thm:theta-split}). In type (E3), $H$ lies in a conjugate of $\SO_4(\C)$ and fixes no non-zero vector; we lift $\varphi$ to a pair of cuspidal representations of $\GL_2(\A)$ with equal central characters and apply Takanashi's description of the corresponding packets of $G_2$ \cite[Theorem~33.1]{Tak26b} (\cref{thm:Tak33}). In the remaining type (E4), $\std\circ\varphi$ contains the quadratic character of a quadratic extension $K$ of $F$, and $H$ lies in the normalizer $\SL_3(\C)\rtimes\Z/2$ of $\SL_3(\C)$ but not in $\SL_3(\C)$. Here $\pi$ is found in the theta lift of a globally generic cuspidal representation of the quasi-split group $\mathrm{PU}_3$ of $K/F$, which exists by \cite{Mok15} (\cref{thm:mok}); by \cref{thm:intro-theta}, whose condition at one split place we check, the lift consists of cusp forms and has non-zero Whittaker coefficients.

Results of this kind are in three notes: by Barton \cite{Bar26}, under further statements of \cite{gln}, and by West \cite{Wes26} and Komorebi P. \cite{Kom26}, under inputs on descent, theta lifting or local compatibility, stated as hypotheses. Barton treats type (E1), for geometric Galois representations \cite[Proposition~6.1]{Bar26}. West treats the geometric Galois representations with finite centralizer in an integral range, with globally generic conclusions, type (E4) by the same lift from $\mathrm{PU}_3$. The note takes as one of its inputs, for irreducible summands of dimensions three and four, the descent of the specified globally generic cuspidal representations of $\mathrm{PGSp}_6$ to globally generic cuspidal representations of $G_2$ when the partial spin $L$-function has a simple pole at $s=1$. Komorebi P. treats the parameters with relatively compact image, called bounded in \cite[Section~2.2]{Mok15}, of a group assumed to play the role of $L_F$ \cite[Theorem~1.2]{Kom26}. In \cref{thm:converse} the parameter need not correspond to a Galois representation, and elliptic parameters have relatively compact image (\cref{lem:bounded}). In \cite[Theorem~1.2]{Kom26} the representation is cuspidal when the centralizer is finite and no non-zero vector is fixed, and otherwise an automorphic subquotient of an induced representation, while \cref{thm:converse} gives a cuspidal representation for every elliptic parameter, globally generic unless it is of type \textup{(E3)}.

\subsection*{The image}
With the homomorphism of \cref{thm:D-transfer}, \cref{thm:converse} describes the isobaric sums of degree $7$ that are weak transfers of an automorphic representation of $G_2(\A)$, discrete or not.

\needspace{4\baselineskip}
\begin{theorem}[The image of the transfer]\label{prop:image}
An isobaric sum $\Pi'$ of degree $7$ is the weak transfer of an automorphic representation of $G_2(\A)$ if and only if its parameter is conjugate in $\GL_7(\C)$ to $\std\circ\varphi'$ for a continuous homomorphism $\varphi'\colon L_F\to G_2(\C)$, and if $\varphi'$ is elliptic, $\Pi'$ is the weak transfer of a cuspidal automorphic representation.
\end{theorem}

For a form $J$ of $G_2$ that is not split we do not determine which isobaric sums are weak transfers of automorphic representations of $J(\A)$. At a real place where $J$ is compact, the infinitesimal character of such a transfer consists of seven distinct integers (\cref{lem:compact-place,prop:infinitesimal}), and \cref{thm:converse} has no analogue for $J$ in this paper. \Cref{sec:consequences} reads two things off the homomorphism $\varphi$ of a discrete automorphic representation $\pi$ of a form of $G_2$. For every algebraic representation $r$ of $G_2(\C)$ the $L$-function $L^S(s,\pi,r)$ is that of an isobaric sum $\Pi_r$, so it is meromorphic, and the completed $L$-function of $\Pi_r$ has a functional equation (\cref{prop:formal}). When the weak transfer of $\pi$ is a unitary sum, \cref{prop:equidistribution} gives the condition, necessary and sufficient, for the Satake classes of $\pi$ to be equidistributed in the closure of the image of $\varphi$; for the split group and a cuspidal weak transfer the equidistribution is \cite[Corollary~4(2)]{Pul26}, under the assumptions of \cite[Section~2]{Pul26}.

\subsection*{Galois representations}
Let $\ell$ be a prime, $\iota\colon\C\to\bar{\Q}_\ell$ an isomorphism, and $\Gamma_F$ the Galois group of $\bar{\Q}$ over $F$. A continuous representation of $\Gamma_F$ on a vector space of finite dimension over $\bar{\Q}_\ell$ is \emph{geometric} if it is unramified at almost all places and de Rham at the places above $\ell$. By \cite[\texttt{Model.AdicReciprocity}]{gln} every $L$-algebraic isobaric sum $\Pi$ has its semisimple geometric representation $\rho_\Pi$, and every semisimple geometric representation of $\Gamma_F$ is one of these.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:galois}
\begin{enumerate}
\item Let $J$ be a form of $G_2$ over $F$, let $\pi$ be a discrete automorphic representation of $J(\A)$ that is $L$-algebraic, and let $\Pi_7$ be its weak transfer (\cref{thm:D-transfer}). Then $\Pi_7$ is $L$-algebraic, and there is a continuous homomorphism $\rho_\pi\colon\Gamma_F\to G_2(\bar{\Q}_\ell)$ such that $\std\circ\rho_\pi$ is isomorphic to $\rho_{\Pi_7}$. For almost all $v$ it is unramified at $v$, and the semisimple part of $\rho_\pi(\mathrm{Frob}_v)$ is conjugate in $G_2(\bar{\Q}_\ell)$ to $\iota(c(\pi_v))$. For each embedding $\kappa$ of $F$ in $\C$, the Hodge--Tate weights of $\std\circ\rho_\pi$ at $\iota\circ\kappa$ are the image under $\std$ of the infinitesimal character of $\pi$ at $\kappa$. Every continuous homomorphism $\rho\colon\Gamma_F\to G_2(\bar{\Q}_\ell)$ such that $\std\circ\rho$ is semisimple and unramified at almost all places, and such that the semisimple part of $\rho(\mathrm{Frob}_v)$ is conjugate to $\iota(c(\pi_v))$ for almost all $v$, is conjugate to $\rho_\pi$ in $G_2(\bar{\Q}_\ell)$.
\item Let $\rho\colon\Gamma_F\to G_2(\bar{\Q}_\ell)$ be a continuous homomorphism such that $\std\circ\rho$ is semisimple and geometric. Then there is an $L$-algebraic automorphic representation $\pi$ of $G_2(\A)$ such that, for almost all $v$, the semisimple part of $\rho(\mathrm{Frob}_v)$ is conjugate in $G_2(\bar{\Q}_\ell)$ to $\iota(c(\pi_v))$. If the centralizer of the image of $\rho$ in $G_2(\bar{\Q}_\ell)$ is finite, then $\pi$ can be taken cuspidal. If it is infinite, then every constituent of the representation induced from a suitable cuspidal automorphic representation of a proper Levi subgroup is such a $\pi$.
\end{enumerate}
\end{theorem}

If $F$ is totally real, $J(F_v)$ is compact at every real place $v$ and $\Pi_7$ is cuspidal, then $\Pi_7$ is regular algebraic, and Chenevier's theorem \cite[Theorem~6.4]{Che19} gives $\rho_\pi$ from the Galois representation of $\Pi_7$ \cite[Section~6.2]{Che19}; in this case $\rho_\pi$ uses nothing from \cite{gln}, since the weak transfer $\Pi_7$ does not. Over $\Q$, for a form compact at infinity and $\pi$ with a cuspidal theta lift to $\mathrm{PGSp}_6$ and a Steinberg component, $\rho_\pi$ is constructed by Kret and Shin \cite[Theorem~11.1]{KS23b}, who complete an argument of Gross and Savin. \Cref{thm:galois}\textup{(a)} adds the representations that are not regular, the fields that are not totally real, the forms that are not compact at infinity and the weak transfers that are not cuspidal, and \cref{thm:galois}\textup{(b)} the converse; all of it rests on \cite{gln}.

\subsection*{The exterior cube}
For cuspidal representations of $\GL_7(\A)$ with trivial central character the image of the transfer can be read from one $L$-function, the exterior cube. The reason is that $G_2(\C)$ is, up to the group $\mu_3$ of scalar cube roots of unity, the stabilizer in $\GL_7(\C)$ of an alternating form of degree three whose orbit is open \cite[Section~3.9]{CH88}, and that a subgroup of $\GL_7(\C)$ that acts irreducibly and fixes a non-zero alternating form of degree three is conjugate to a subgroup of $\std(G_2(\C))\cdot\mu_3$ (\cref{prop:three-forms}), which we deduce from a theorem of Cohen and Helminck \cite[Corollary~2.3]{CH88}. By \cref{lem:D-poles}\textup{(b)} the order of the pole of $L^S(s,\Pi_7,\Lambda^3)$ at $s=1$ is the dimension of the space of such forms fixed by the parameter of $\Pi_7$.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:cube}
Let $\Pi_7$ be a unitary cuspidal automorphic representation of $\GL_7(\A)$, with central character $\omega$ and parameter $\varphi_7$, and let $S$ be a finite set of places containing the archimedean ones and those at which $\Pi_7$ is ramified. The following are equivalent.
\begin{enumerate}
\item The function $L^S(s,\Pi_7,\Lambda^3)$ has a pole at $s=1$.
\item The parameter $\varphi_7$ is conjugate in $\GL_7(\C)$ to $\chi\cdot(\std\circ\varphi)$ for a continuous homomorphism $\varphi\colon L_F\to G_2(\C)$ and a continuous character $\chi\colon L_F\to\mu_3$.
\item $\omega^3=1$, and $\Pi_7\otimes\omega^{-1}$ is the weak transfer of a globally generic cuspidal automorphic representation of $G_2(\A)$.
\item $\omega^3=1$, and $\Pi_7\otimes\omega^{-1}$ is the weak transfer of an automorphic representation of $G_2(\A)$.
\end{enumerate}
\end{theorem}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:cube}
Let $\Pi_7$, $\omega$, $\varphi_7$ and $S$ be as in \cref{thm:cube}.
\begin{enumerate}
\item When the conditions of \cref{thm:cube} hold, the pole is simple, $\chi=\det\varphi_7$ is the parameter of $\omega$, and the representation in \cref{thm:cube}\textup{(c)} can be chosen so that its Satake class at almost every place $v$ is the class of the semisimple part of $\varphi(\mathrm{Frob}_v)$.
\item If $\omega=1$, then $L^S(s,\Pi_7,\Lambda^3)$ has a pole at $s=1$ if and only if $\Pi_7$ is the weak transfer of a cuspidal automorphic representation of $G_2(\A)$, and if and only if $\varphi_7$ is conjugate to a homomorphism into $\std(G_2(\C))$. The same two equivalences hold when $\Pi_7$ is self-dual: then $\omega^2=1$, and each of the conditions of \cref{thm:cube} gives $\omega^3=1$, hence $\omega=1$.
\item The following are equivalent: $\Pi_7$ is the weak transfer of a cuspidal automorphic representation of $G_2(\A)$; the functions $L^S(s,\Pi_7,\Lambda^3)$ and $L^S(s,\Pi_7,\Sym^2)$ both have a pole at $s=1$.
\end{enumerate}
\end{corollary}

For a cuspidal automorphic representation $\Pi_7$ of $\GL_7(\A)$ with central character $\omega$, Leen \cite[Corollary~1.2]{Lee26a} proves that if $L^S(s,\Pi_7,\Lambda^3)$ has a pole at $s=1$, then $\omega^3=1$ and $\Pi_7\otimes\omega^{-1}$ is the weak transfer of a globally generic cuspidal automorphic representation of $G_2(\A)$; this is the implication from \textup{(a)} to \textup{(c)} of \cref{thm:cube}. The converse, from \textup{(d)} to \textup{(a)}, is \cite[Lemma~4.2.16]{HL23} when the representation of $G_2(\A)$ is cuspidal, and its proof, recalled in \cref{ss:cube-proof}, applies to every automorphic representation of $G_2(\A)$. So \textup{(a)}, \textup{(c)} and \textup{(d)} are equivalent without \cite{gln}, the pole being that of the function continued by the method of Langlands and Shahidi \cite[Section~4.2]{HL23}, and what \cref{thm:cube} adds is the description \textup{(b)} of the pole by the parameter. Hundley and Liu conjecture \cite[Conjecture~1.0.3]{HL23} that if $\Pi_7$ is a self-dual cuspidal automorphic representation of $\GL_7(\A)$ and $L^S(s,\Pi_7,\Lambda^3)$ has a pole at $s=1$, for a finite set $S$ containing the archimedean places and those at which $\Pi_7$ is ramified, then the Satake class of $\Pi_7$ meets $\std(G_2(\C))$ at almost all places. The conjecture is proved, at every unramified finite place, by Leen \cite[Theorem~1.1(1)]{Lee26a}. It is not used for \cref{thm:converse}: for the parameters of type \textup{(E1)} the condition of \cite[Theorem~1.0.2]{HL23} that the Satake classes of $\Pi_7$ meet $\std(G_2(\C))$ at almost all places holds because they are those of $\std\circ\varphi$.

The conditions of \cref{cor:cube}\textup{(b)} cannot be dropped, and \cref{ss:cube-examples} gives two examples over $\Q$, built from the symmetric powers of the representation $\pi_\Delta$ attached to the cusp form $\Delta$ of weight $12$. The isobaric sum $1\isosum\Sym^5\pi_\Delta$ has the pole, and its Satake classes do not meet $\std(G_2(\C))$ at any prime. The twist of $\Sym^6\pi_\Delta$ by a Dirichlet character of order $3$ is cuspidal and has the pole, and it is not a weak transfer, because its central character is not trivial.

\subsection*{The theta lifts}
For the parameters of types (E2) and (E4) the cuspidal representation is a theta lift to $G_2$, from $\PGL_3$ and from the quasi-split group $\mathrm{PU}_3$ of a quadratic extension $K$ of $F$, through the minimal representation of the quasi-split adjoint group of type $E_6$ attached to $F\times F$ and to $K$. For $\PGL_3$ the lift is that of Gan and Savin \cite{GS03,GS04}. For $\mathrm{PU}_3$ we use \cref{thm:intro-theta}, proved in the last part of this paper (\cref{sec:theta-open,sec:theta-inputs,sec:unitary,sec:residue-E6}): the lift of a globally generic cuspidal automorphic representation $\sigma$ of $\mathrm{PU}_3(\A)$ has a non-zero Whittaker coefficient, and it consists of cusp forms when there is a finite place $v$ of $F$, split in $K$, at which the Langlands parameter of $\sigma_v$ does not contain the trivial character. The condition at a split place is needed even though an automorphic representation with the classes of an elliptic parameter is cuspidal (\cref{cor:elliptic-cuspidal}), because the classes of a summand of the lift are known only once the lift is known to consist of cusp forms. \Cref{thm:theta-split,thm:theta-classes} state what is used, in terms of Satake classes.

\subsection*{Why the proof works}
Every automorphic representation of $G_2(\A)$ has the classes of a semisimple homomorphism $\varphi\colon L_F\to G_2(\C)$, so the image is determined once every such $\varphi$ is shown to have one. A reductive subgroup of $G_2(\C)$ acts irreducibly on $\std$ or lies in a subgroup $\SO_4(\C)$ or in the normalizer $\SL_3(\C)\rtimes\Z/2$ of a subgroup $\SL_3(\C)$ (\cref{prop:sorting}). This sorts the elliptic $\varphi$ into the four types, and each type has a group from which to lift to $G_2$: $\GL_7$ by descent, $\PGL_3$ and $\mathrm{PU}_3$ by theta lifts, and pairs of representations of $\GL_2(\A)$ by Takanashi's packets; for the $\varphi$ that are not elliptic it is a Levi subgroup, by Eisenstein series. The correspondence for $\GL_n$, over $F$ or over $K$ and with Mok's theorem for $\mathrm{PU}_3$, gives the representation to be lifted.

The step that carries the proof is type (E4). There $\std\circ\varphi$ contains the quadratic character of $K$, so it is not the parameter of a cuspidal representation of $\GL_7(\A)$, and the image of $\varphi$ lies in no conjugate of $\SL_3(\C)$ or $\SO_4(\C)$, so that the constructions of types (E2) and (E3) do not apply either. The theta lift from $\mathrm{PU}_3$ does, and both parts of \cref{thm:intro-theta} come from the minimal representation. The Whittaker coefficient of the lift unfolds, as in the proof of Gan and Savin for $\PGL_3$, into an integral of a Whittaker function of $\sigma$ against a Fourier coefficient of the minimal representation along the unipotent radical of the Heisenberg parabolic subgroup of the group of type $E_6$; as a function of a translate of the vector in the minimal representation, this integral is the Fourier transform of a non-zero finite measure, so it is not identically zero. The constant term along a maximal parabolic subgroup of $G_2$ factors, at a place $v$ split in $K$, through the coinvariants of $\sigma_v$ against a Jacquet module of the minimal representation, which vanish, by the theta correspondence for $(\GL_2,\GL_3)$, when the parameter of $\sigma_v$ does not contain the trivial character; such a place exists because the restriction of $\varphi$ to the subgroup $L_K$ of $L_F$ attached to $K$ acts on a summand of dimension three of $\std$ by a representation that is not self-dual (\cref{lem:E4-place}).

\subsection*{The plan}
\Cref{sec:hypD} lists the statements of \cite{gln} that we use, and \cref{sec:fromB} recalls the other inputs: those of \cite{Jas26b}, the lift of \cite{GST26} and the two theorems on theta lifts. \Cref{sec:levi,sec:elliptic} prove \cref{thm:converse,prop:image}, \cref{sec:galois} proves \cref{thm:galois}, \cref{sec:consequences} draws the consequences for $L$-functions and for the distribution of the Satake classes, and \cref{sec:cube} proves \cref{thm:cube,cor:cube}. The last part, \cref{sec:theta-open,sec:theta-inputs,sec:unitary,sec:residue-E6}, is on the theta lift from $\mathrm{PU}_3$ and has its own plan.
\section{The correspondence for \texorpdfstring{$\GL_n$}{GLₙ}}\label{sec:hypD}
The field $F$ is embedded in $\bar{\Q}$. As in \cite[\IIan{ss:release}]{Jas26b}, we use the following theorems of \cite{gln}, whose main file \texttt{Challenge.lean} states them for every number field in $\bar{\Q}$; the names are those of that file, and the declarations behind each item, with their lines, are in \cref{sec:lean-lines}. The file describes one topological group in two ways, \texttt{Langlands} and \texttt{LocalLanglandsTheory.Datum}, identified by \texttt{Param.Identifies} \cite[\texttt{Param.OneGroup}]{gln}; we write $\mathcal{L}$ for it and use the parameters of the second description, in which Frobenius elements are geometric. We use no property of $L_F$ beyond those stated here.

\needspace{8\baselineskip}
\begingroup\emergencystretch=14em
\begin{itemize}
\item \emph{The group} \cite{gln}. The group $\mathcal{L}$ is a Hausdorff topological group, the product of $\mathbb{R}$ and a compact group, with a continuous surjection $\mathrm{pr}$ onto the Galois group $\Gamma_{\Q}$ of $\bar{\Q}$ over $\Q$ whose kernel is the identity component of $\mathcal{L}$. For a number field $E\subset\bar{\Q}$ let $\Gamma_E$ be the Galois group of $\bar{\Q}$ over $E$ and $L_E=\mathrm{pr}^{-1}(\Gamma_E)$. Since the factor $\mathbb{R}$ and the identity component of $\mathcal{L}$ lie in $L_E$, the group $L_E$ is the product of $\mathbb{R}$ and a compact group, and $\mathrm{pr}$ maps it onto $\Gamma_E$ with kernel its identity component.
\item \emph{Frobenius elements} \cite{gln}. Let $v$ be a finite place of $E$ and $p$ the prime below it. Let $P_p$ be the place of $\bar{\Q}$ above $p$ fixed in \cite[\texttt{Datum.P}]{gln}, let the \emph{Weil group} at $P_p$ be the group of the $\tau\in\Gamma_{\Q}$ that act on the residue field of $P_p$ as an integral power of $y\mapsto y^p$, and let $w_p$ be the homomorphism from the Weil group at $P_p$ to $\mathcal{L}$ whose composite with $\mathrm{pr}$ is the inclusion of that Weil group in $\Gamma_{\Q}$ \cite[\texttt{Datum.w\_mul}, \texttt{Datum.w\_gal}]{gln}. A \emph{Frobenius element} of $L_E$ at $v$ is an element $x^{-1}w_p(\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1})x$ of $L_E$, where $x\in\mathcal{L}$ is such that the place $\mathrm{pr}(x)^{-1}(P_p)$ of $\bar{\Q}$ lies above $v$, and $\sigma\in\Gamma_E$ is a \emph{geometric Frobenius element} at that place, that is, an element of degree $-1$ in the sense of \cite[\texttt{Deg}]{gln}: it maps the place to itself and acts on its residue field as the inverse of $y\mapsto y^{q_v}$, where $q_v$ is the number of elements of the residue field of $v$. The \emph{image of inertia} at $v$ is the set of the elements $x^{-1}w_p(\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1})x$ with $x$ as above and $\sigma\in\Gamma_E$ acting trivially on the residue field of $\mathrm{pr}(x)^{-1}(P_p)$. We say that the Frobenius element above is \emph{taken at} $P=\mathrm{pr}(x)^{-1}(P_p)$. For each $P$ above $v$ choose any such $x$. Write $W_{E,P}$ for the subgroup of $\Gamma_E$ stabilizing $P$ and acting on its residue field by integral powers of $y\mapsto y^{q_v}$, with the exponent called the degree. For each such $x$ the map
\[
 (\sigma,c)\longmapsto \mathrm{loc}(p,x,\sigma,c)
 =x^{-1}w_p(\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1})s_p(c)x
\]
is a homomorphism $W_{E,P}\times\mathrm{SU}(2)\to L_E$ projecting to $\sigma$, where $s_p$ is the homomorphism of \cite[\texttt{Datum.s}]{gln}. The existence of $x$ and the assertion about this map are \cite[\texttt{Param.LocalMaps}]{gln}, with \cite[\texttt{WeilDeligneTheory.T.Weil}]{gln}.
\item \emph{The unitary correspondence} \cite{gln}. The unitary sums of degree $n$ correspond bijectively to the isomorphism classes of continuous unitary representations $\varphi\colon L_F\to\GL_n(\C)$. We write $\varphi_\Pi$ for the representation attached to $\Pi$ and call it the \emph{parameter} of $\Pi$. It is irreducible exactly when $\Pi$ is cuspidal. For almost all $v$, for every $x$ with $P=\mathrm{pr}(x)^{-1}(P_p)$ above $v$, the trace of $\varphi_\Pi(\mathrm{loc}(p,x,\sigma,c))$, for $c\in\mathrm{SU}(2)$ and $\sigma\in W_{F,P}$ of degree $-m$ with $m\ge0$, is the sum of the $m$-th powers of the eigenvalues of $c(\Pi_v)$.
\item \emph{The Weil group} \cite{gln}. There are a Hausdorff topological group $W$ with a continuous surjection onto $\Gamma_{\Q}$ and, for each number field $E\subset\bar{\Q}$, a map $\mathrm{artin}_E$ from $W$ to $C_E=E^\times\backslash\A_E^\times$, with the following properties, where $W_E$ is the inverse image of $\Gamma_E$ in $W$. The restriction of $\mathrm{artin}_E$ to $W_E$ is a proper homomorphism onto $C_E$ whose kernel is the closure of the commutator subgroup of $W_E$. If $N$ is a finite abelian extension of $E$, $Q$ a place of $N$ above a finite place $u$ of $E$, and $w\in W_E$ is such that $\mathrm{artin}_E(w)$ is the class of a uniformizer of $E_u$, then $w$ acts on the residue field of $Q$ as $y\mapsto y^{q_u}$. The maps $\mathrm{artin}_E$ are compatible with conjugation by elements of $W$ \cite[\texttt{Abelianises}]{gln} and with transfer \cite[\texttt{Weil2.Candidate.IsWeil}]{gln}, and $1$ is the only element of $W$ that lies in every $W_E$ and in the kernel of every $\mathrm{artin}_E$. There is a continuous proper surjection $q\colon\mathcal{L}\to W$ compatible with the maps to $\Gamma_{\Q}$, whose kernel is the intersection, over the number fields $E$, of the closures of the commutator subgroups of the groups $L_E$, and which maps $L_E$ onto $W_E$ for every $E$. For a finite place $v$ of $E$ and $\mathrm{loc}(p,x,\sigma,c)$ as in the item on Frobenius elements, $\mathrm{artin}_E(q(\mathrm{loc}(p,x,\sigma,c)))^{-1}$ is the class of $\mathrm{rec}_v(\sigma)\in E_v^\times$, where $\mathrm{rec}_v\colon W_{E,P}\to E_v^\times$ is the surjective reciprocity homomorphism of local class field theory that sends elements of degree $-1$ to uniformizers. The parameter $\varphi_\chi$ of a unitary Hecke character $\chi$ of $C_E$ is a character of $L_E$, and $\varphi_\chi(\mathrm{loc}(p,x,\sigma,c))=\chi_v(\mathrm{rec}_v(\sigma))$ for every finite place $v$ of $E$.
\item \emph{The Ramanujan property} \cite{gln}. A unitary cuspidal automorphic representation of $\GL_n(\A)$ is tempered at every place.
\item \emph{The archimedean places} \cite{gln}. Let $R\colon\GL_n(\C)\to\GL_m(\C)$ be an algebraic representation and $\Pi$ an isobaric sum of degree $n$. There is exactly one isobaric sum $\Pi_R$ of degree $m$, the \emph{lift} of $\Pi$ along $R$, such that for almost all $v$ and every $g\in\GL_n(\C)$ with the eigenvalues of $c(\Pi_v)$ the element $R(g)$ has the eigenvalues of $c(\Pi_{R,v})$. At each archimedean place the Langlands parameter of $\Pi_R$ is the composite of that of $\Pi$ with $R$. By \cref{lem:D-release}\textup{(b)}, only this last assertion goes beyond the statements above.
\item \emph{Galois representations} \cite{gln}. Let $\ell$ be a prime and $\iota\colon\C\to\bar{\Q}_\ell$ an isomorphism. A continuous representation of $\Gamma_F$ on a vector space of finite dimension over $\bar{\Q}_\ell$ is \emph{geometric} if it is unramified at almost all places and de Rham at the places above $\ell$. Every isobaric sum $\Pi$ of degree $n$ that is $L$-algebraic in the sense of \cite{BG14} has a continuous semisimple geometric representation $\rho_{\Pi}$ of $\Gamma_F$ on $\bar{\Q}_\ell^{\,n}$ such that $\rho_\Pi(\mathrm{Frob}_v)$ has the eigenvalues of $\iota(c(\Pi_v))$ for almost all $v$, where $\mathrm{Frob}_v$ is a geometric Frobenius element at $v$. Every semisimple geometric representation of dimension $n$ is isomorphic to $\rho_\Pi$ for exactly one $L$-algebraic isobaric sum $\Pi$ of degree $n$, and $\rho_\Pi$ is irreducible exactly when $\Pi$ is cuspidal. For each embedding $\kappa$ of $F$ in $\C$, the space of the archimedean Langlands parameter of $\Pi$ at $\kappa$ has a basis $(b_i)$ and integers $p_i,q_i$ such that $z\in\C^\times$ acts on $b_i$ by $z^{-p_i}\bar z^{-q_i}$, and for every such basis the Hodge--Tate weights of $\rho_\Pi$ at $\iota\circ\kappa$ are the $p_i$, the cyclotomic character having Hodge--Tate weight $-1$.
\item \emph{Extensions of the ground field} \cite{gln}. The statements above hold for every number field $E\subset\bar{\Q}$ in place of $F$, with the same group $\mathcal{L}$ and with $L_E$ in place of $L_F$.\end{itemize}
\endgroup
\needspace{4\baselineskip}
\begin{lemma}\label{lem:release}
Let $E\subset\bar{\Q}$ be a number field and $v$ a finite place of $E$.
\begin{enumerate}
\item If $u$ and $u'$ are Frobenius elements of $L_E$ at $v$, then $u'=i\,b\,u\,b^{-1}$ for some $b\in L_E$ and some $i$ in the image of inertia at $v$. So if a continuous homomorphism $\varphi$ of $L_E$ is trivial on the image of inertia at $v$, the conjugacy class of $\varphi(\mathrm{Frob}_v)$ under the image of $\varphi$ does not depend on the Frobenius element $\mathrm{Frob}_v$ at $v$.
\item Let $\Pi$ be a unitary sum of degree $n$. For almost all places $v$ of $F$, $\varphi_\Pi$ is trivial on the image of inertia at $v$, its eigenvalues at a Frobenius element at $v$ are those of $c(\Pi_v)$, and so its eigenvalues at the $k$-th power of a Frobenius element at $v$ are their $k$-th powers.
\item The group $W_E$, with its map onto $\Gamma_E$ and, for each finite extension $E'$ of $E$, the isomorphism $r_{E'}\colon C_{E'}\to W_{E'}^{\mathrm{ab}}$ inverse to the isomorphism induced by $w\mapsto\mathrm{artin}_{E'}(w)^{-1}$, is a Weil group of $E$ in the sense of Tate \cite[(1.1)]{Tat79}, with the normalization of \cite[(1.4.1)]{Tat79}. Thus $r_E^{-1}([w])=\mathrm{artin}_E(w)^{-1}$ for $w\in W_E$.
\item The parameter of a unitary Hecke character $\chi$ of $C_E$ is $z\mapsto\chi(r_E^{-1}([q(z)]))$ on $L_E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $u=\mathrm{loc}(p,x,\sigma,1)$ and $u'=\mathrm{loc}(p,y,\sigma',1)$ be taken at $P=\mathrm{pr}(x)^{-1}(P_p)$ and $P'=\mathrm{pr}(y)^{-1}(P_p)$. The group $\Gamma_E$ acts transitively on the places of $\bar{\Q}$ above $v$, so $P'=h(P)$ for some $h\in\Gamma_E$, and $g=\mathrm{pr}(y)h\,\mathrm{pr}(x)^{-1}$ fixes $P_p$. By \cite[\texttt{WeilDeligneTheory.T.Weil.dense}]{gln} there is $d\in W_{\Q,P_p}$ such that $d^{-1}g$ fixes the field $\mathrm{pr}(x)(E)$. Put $b=y^{-1}w_p(d)\,x$. By \cite[\texttt{Datum.w\_gal}]{gln}, $\mathrm{pr}(b)=\mathrm{pr}(y)^{-1}d\,\mathrm{pr}(x)=h\cdot\mathrm{pr}(x)^{-1}(g^{-1}d)\,\mathrm{pr}(x)$, which lies in $\Gamma_E$, so $b\in L_E$. The elements $d$ and $\tau=\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1}$ act on the residue field of $P_p$ as integral powers of $y\mapsto y^p$, so $w_p$ is multiplicative on the group they generate \cite[\texttt{Datum.w\_mul}]{gln}, and
\[
b\,u\,b^{-1}=y^{-1}w_p(d\tau d^{-1})\,y=\mathrm{loc}(p,y,\sigma'',1),\qquad \sigma''=\mathrm{pr}(b)\,\sigma\,\mathrm{pr}(b)^{-1}.
\]
The element $\sigma''$ lies in $\Gamma_E$ and acts on the residue field of $\mathrm{pr}(b)(P)=\mathrm{pr}(y)^{-1}d(P_p)=P'$ as $\sigma$ acts on that of $P$, so it is a geometric Frobenius element at $P'$. Then $\sigma'\sigma''^{-1}$ has degree $0$, and $u'=\mathrm{loc}(p,y,\sigma'\sigma''^{-1},1)\,b\,u\,b^{-1}$, because $\mathrm{loc}(p,y,\cdot,1)$ is a homomorphism on $W_{E,P'}$. For $\varphi$ as stated, $\varphi(u')=\varphi(b)\varphi(u)\varphi(b)^{-1}$.

(b) Let $v$ be a place as in the item on the unitary correspondence. An element $\mathrm{loc}(p,x,\sigma,c)$ with $\sigma$ of degree $0$ has trace $n$ under $\varphi_\Pi$, and a unitary matrix of size $n$ with trace $n$ is the identity. If $u=\mathrm{loc}(p,x,\sigma,1)$ is a Frobenius element at $v$, then $u^m=\mathrm{loc}(p,x,\sigma^m,1)$ with $\sigma^m$ of degree $-m$, so for every $m\ge1$ the trace of $\varphi_\Pi(u)^m$ is the sum of the $m$-th powers of the eigenvalues of $c(\Pi_v)$. These power sums determine the eigenvalues, by Newton's identities.

(c) The restriction of $\mathrm{artin}_E$ to $W_E$ is proper, hence continuous and closed, and it is a surjective homomorphism with kernel the closure $W_E^c$ of the commutator subgroup. So it induces an isomorphism of topological groups $W_E/W_E^c\to C_E$, and so does $w\mapsto\mathrm{artin}_E(w)^{-1}$. The map $W_E\to\Gamma_E$ is continuous and surjective. We check the conditions (W1)--(W4) of \cite[(1.1)]{Tat79}. Let $E'$ be a finite extension of $E$.
(W1) Let $N$ be a finite abelian extension of $E'$. If $\varpi$ is a uniformizer at a finite place $u$ of $E'$ and $\mathrm{artin}_{E'}(w)=[\varpi]$, then $r_{E'}([\varpi])$ is the class of $w^{-1}$, and $w$ acts on the residue fields of the places above $u$ as $y\mapsto y^{q_u}$, by the item on the Weil group. So at the places unramified in $N$, the composite of $r_{E'}$ with the map to $\mathrm{Gal}(N/E')$ sends uniformizers to geometric Frobenius elements, as the reciprocity homomorphism does in the normalization of \cite[(1.4.1)]{Tat79}. Two continuous homomorphisms from $C_{E'}$ that agree on the classes of the groups $E'^\times_u$ for $u$ outside a finite set $S$ agree everywhere: the ideles with finitely many components different from $1$, all outside $S$, are dense in the ideles with components $1$ in $S$, and $E'^\times$ is dense in $\prod_{u\in S}E'_u$.
(W2) Conjugation by $y\in W_E$ is compatible with $\mathrm{artin}$ by \cite[\texttt{Abelianises}]{gln}, which compares the maps $\mathrm{artin}$ of $E'$ for its embeddings $t$ and $\mathrm{pr}(y)\circ t$. The map $\mathrm{artin}$ for the embedding $\mathrm{pr}(y)\circ t$, followed by the isomorphism $C_{E'}\to C_{\mathrm{pr}(y)(E')}$ induced by $\mathrm{pr}(y)$, is $\mathrm{artin}_{\mathrm{pr}(y)(E')}$. This is \cite[\texttt{Weil2.Candidate.IsWeil}]{gln} for that isomorphism of fields, which has one embedding over the given one.
(W3) For $E'\subset E''$, \cite[\texttt{Weil2.Candidate.IsWeil}]{gln} says that $\mathrm{artin}_{E''}$ of the transfer of $w\in W_{E'}$ to $W_{E''}$, computed with coset representatives indexed by the embeddings of $E''$ over $E'$, is the image of $\mathrm{artin}_{E'}(w)$ under the map induced by the inclusion $\A_{E'}\to\A_{E''}$. Inversion commutes with both maps.
(W4) For finite Galois extensions $E'$ of $E$ the subgroups $W_{E'}^c$ decrease as $E'$ grows. They lie in the compact group $W_E^c$, the kernel of the proper map $\mathrm{artin}_E$ on $W_E$. Their intersection is $\{1\}$ by \cite[\texttt{Weil2.Candidate.IsWeil}]{gln}: every number field lies in such an $E'$, and $W_{E'}^c$ lies in the kernel of $\mathrm{artin}_{E''}$ for every $E''\subset E'$. By compactness, each compatible family of cosets of the $W_{E'}^c$ has exactly one common point, and each neighborhood of $1$ contains some $W_{E'}^c$. So $W_E$ is the inverse limit of the groups $W_E/W_{E'}^c$ as a topological group.
The last assertion is the definition of $r_E$.

(d) The map $z\mapsto\chi(r_E^{-1}([q(z)]))=\chi(\mathrm{artin}_E(q(z)))^{-1}$ is a continuous unitary character of $L_E$, since $q$ maps $L_E$ continuously to $W_E$. By the item on the Weil group, at $\mathrm{loc}(p,x,\sigma,c)$ it takes the value $\chi$ of the class of $\mathrm{rec}_v(\sigma)$, which is $\chi_v(\mathrm{rec}_v(\sigma))$, the value of $\varphi_\chi$ there. So the two characters satisfy the same identities of \cite[\texttt{Datum.Unr}]{gln} at every finite place, and they are equal by \cite[\texttt{Datum.Laws.unique}]{gln}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:D-release}
\begin{enumerate}
\item Let $E\subset E'$ be number fields in $\bar{\Q}$, $v$ a finite place of $E$ unramified in $E'$, and $w$ a place of $E'$ above $v$, of residue degree $f$. If $u$ is a Frobenius element of $L_E$ at $v$ taken at a place $P$ of $\bar{\Q}$ above $w$, then $u^f$ is a Frobenius element of $L_{E'}$ at $w$ taken at $P$. If $E'$ is a Galois extension of $E$ and $y\in L_E$, then conjugation by $y$ carries the Frobenius elements of $L_{E'}$ at $w$ taken at $P$ onto those at $\mathrm{pr}(y)(w)$ taken at $\mathrm{pr}(y)(P)$.
\item Let $R$ and $\Pi$ be as in the item on the archimedean places, and let $\Pi'$ be an isobaric sum of degree $m$ such that $c(\Pi'_v)$ has the eigenvalues of $R(c(\Pi_v))$ for almost all $v$. Then $\Pi'=\Pi_R$. So at each archimedean place the Langlands parameter of $\Pi'$ is the composite of that of $\Pi$ with $R$, and the infinitesimal character of $\Pi'$ at an embedding of $F$ in $\C$ consists of the values of the weights of $R$ on that of $\Pi$. The existence and uniqueness of $\Pi_R$ follow from \acref{lem:all-sums}\textup{(b)} and strong multiplicity one, without that item.
\item For each embedding $\kappa$ of $F$ in $\C$ and each $L$-algebraic isobaric sum $\Pi$, the Hodge--Tate weights of $\rho_\Pi$ at $\iota\circ\kappa$ are the negatives of the integers of the infinitesimal character of $\Pi$ at $\kappa$, in the convention in which the cyclotomic character has Hodge--Tate weight $-1$.
\item \acref{lem:all-sums}, recalled as \cref{lem:D-sums}, by which $\Pi\mapsto\varphi_\Pi$ is a bijection from the isobaric sums onto the semisimple continuous representations of $L_F$, compatible with sums, duals and twists and with tensor products of unitary sums, holds for every number field $E\subset\bar{\Q}$ in place of $F$, with $L_E$ in place of $L_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $u=\mathrm{loc}(p,x,\sigma,1)$ with $P=\mathrm{pr}(x)^{-1}(P_p)$. Then $u^f=\mathrm{loc}(p,x,\sigma^f,1)$, because $\mathrm{loc}(p,x,\cdot,1)$ is a homomorphism. Since $\sigma$ acts on the residue field of $P$ as the inverse of $y\mapsto y^{q_v}$, it maps $P$ to itself. Work in the completion of $\bar{\Q}$ at $P$, on which $\sigma$ acts continuously and fixes $E_v$. Since $w$ is unramified, $[E'_w:E_v]=f$, and by Hensel's lemma the group $\mu$ of roots of $X^{q_w-1}=1$ lies in $E'_w$ and is mapped bijectively onto the non-zero residues of $E'_w$. So the residue field of $E_v(\mu)\subset E'_w$ is that of $E'_w$, and $[E_v(\mu):E_v]\ge f$ gives $E_v(\mu)=E'_w$. For $\zeta\in\mu$, $\sigma^f(\zeta)$ lies in $\mu$ and has the residue of $\zeta$, since $\sigma^f$ acts on residues as the inverse of $y\mapsto y^{q_w}$, where $q_w=q_v^f$; so $\sigma^f(\zeta)=\zeta$, and $\sigma^f$ fixes $E_v(\mu)=E'_w$. So $\sigma^f$ fixes $E'$ and acts on the residue field of $P$ as the inverse of $y\mapsto y^{q_v^f}$, where $q_v^f=q_w$: it is a geometric Frobenius element of $E'$ at $P$.

For the second assertion let $u=\mathrm{loc}(p,x,\sigma,1)$ be a Frobenius element of $L_{E'}$ at $w$ taken at $P=\mathrm{pr}(x)^{-1}(P_p)$. By the formula for $\mathrm{loc}$,
\[
y\,u\,y^{-1}=\mathrm{loc}\bigl(p,\,xy^{-1},\,\mathrm{pr}(y)\sigma\mathrm{pr}(y)^{-1},\,1\bigr),
\]
taken at $\mathrm{pr}(xy^{-1})^{-1}(P_p)=\mathrm{pr}(y)(P)$, which lies above the place $\mathrm{pr}(y)(w)$ of $E'$. The element $\mathrm{pr}(y)\sigma\mathrm{pr}(y)^{-1}$ fixes $E'$, which is Galois over $E$, and it acts on the residue field of $\mathrm{pr}(y)(P)$ as $\sigma$ acts on that of $P$, so it is a geometric Frobenius element there. Applied to $y^{-1}$, this shows that conjugation by $y$ is onto.

(b) If $g,g'\in\GL_n(\C)$ have the same eigenvalues, so have $R(g)$ and $R(g')$: after a conjugation $g$ is upper triangular, with $d_t=\operatorname{diag}(t^{n-1},\dots,t,1)$ the matrices $d_tgd_t^{-1}$ tend to the diagonal part of $g$ as $t\to0$, and the characteristic polynomial of $R(h)$ is a continuous function of $h$, invariant under conjugation. So an isobaric sum of degree $m$ has the property that defines $\Pi_R$ exactly when its Satake class at almost all $v$ has the eigenvalues of $R(c(\Pi_v))$, and two such sums are equal by strong multiplicity one \cite[Theorem~4.4]{JS81}. This gives the uniqueness, and $\Pi'=\Pi_R$, with the stated archimedean parameters. For the existence, let $\psi$ be the semisimplification of $R\circ\varphi_\Pi$, a semisimple continuous representation of $L_F$ of dimension $m$ with the eigenvalues of $R\circ\varphi_\Pi$ at every element. By \acref{lem:all-sums}\textup{(b)}, $\psi\cong\varphi_{\Pi''}$ for an isobaric sum $\Pi''$, and for almost all $v$ and a Frobenius element $u$ at $v$ the eigenvalues of $\varphi_{\Pi''}(u)$ and of $\varphi_\Pi(u)$ are those of $c(\Pi''_v)$ and of $c(\Pi_v)$. So $c(\Pi''_v)$ has the eigenvalues of $R(\varphi_\Pi(u))$, which are those of $R(c(\Pi_v))$, and $\Pi''$ has the property that defines $\Pi_R$. At the given embedding write the restriction of the parameter of $\Pi$ to $\C^\times$ in diagonal form with entries $z^{a_i}\bar z^{b_i}$. The infinitesimal character consists of the $a_i$ \cite[\texttt{Cusp.inf} and \texttt{complexQuasiCharacter}]{gln}. A weight $(m_i)$ of $R$ gives the character $z^{\sum_i m_i a_i}\bar z^{\sum_i m_i b_i}$ in the composite. Counting each weight with its multiplicity gives the assertion.

(c) By the item on Galois representations, the Hodge--Tate weights at $\iota\circ\kappa$ are the integers $p_i$ of a basis on whose $i$-th vector $z\in\C^\times$ acts by $z^{-p_i}\bar z^{-q_i}$. The infinitesimal character of $\Pi$ at $\kappa$ consists of the exponents $-p_i$ of $z$. With the definition of weights in that item, the cyclotomic character has Hodge--Tate weight $-1$.

(d) The proof of \acref{lem:all-sums} uses the statements of the list over $F$ and strong multiplicity one \cite[Theorem~4.4]{JS81}, and all of them hold over $E$ by the item on extensions of the ground field.
\end{proof}

Where a statement is applied over an extension $E$ of $F$ we say so, and $\A_E$ is the ring of adeles of $E$. The Ramanujan property is used in \cref{lem:D-poles}\textup{(b)} to control the Euler factors at the omitted unramified places, and in \cref{thm:E3,lem:E4-place,thm:E4} and \cref{prop:formal}\textup{(a)}.
\section{The transfer and two theta lifts: the statements used}\label{sec:fromB}
The proofs of \cref{thm:converse,prop:image,thm:galois,thm:cube} rest on the results of \cite{Jas26b}, on the lift to $\GL_8$ of Gan, Shin and Takanashi from which the transfer is obtained there, and on two theorems on theta lifts. This section states all of them, and the sections that follow cite them by the numbers they have here. The parameters $\varphi_\Pi$ are those of \cref{sec:hypD}.

\subsection{Parameters}\label{ss:fromB-parameters}
The \emph{Hecke--Satake family} of an automorphic representation $\pi$, in the terminology of \cite[Section~1]{Tak26b}, is the collection $c(\pi)=(c(\pi_v))$ of its Satake classes at the places where it is unramified, and two families are identified when they agree at almost all places. Thus $\pi$ has the classes of $\varphi$ when its Hecke--Satake family is that of the semisimple parts of the elements $\varphi(\mathrm{Frob}_v)$.

Let $\|\cdot\|$ be the character of $L_F$ obtained from the Hecke character $|\cdot|$ of $F^\times\backslash\A^\times$ through the Weil group. It is positive, and $\|\mathrm{Frob}_v\|=q_v^{-1}$ for almost all finite places $v$. The parameter of an isobaric sum is
\begin{equation}\label{eq:parameterD}
\varphi_\Pi=\bigoplus_i\varphi_{\tau_i}\otimes\|\cdot\|^{s_i}\qquad\text{for}\quad\Pi=\isosum_i\tau_i|\det|^{s_i},
\end{equation}
which is \aeqref{eq:parameter}.

\needspace{4\baselineskip}
\begin{lemma}[{\acref{lem:all-sums}}]\label{lem:D-sums}
\begin{enumerate}
\item Every irreducible continuous representation of $L_F$ of finite dimension is $\varphi\otimes\|\cdot\|^s$ for a unitary $\varphi$ and a real $s$, both unique.
\item The map $\Pi\mapsto\varphi_\Pi$ is a bijection from the isobaric sums of degree $n$ onto the isomorphism classes of semisimple continuous representations of $L_F$ of dimension $n$, the representation $\varphi_\Pi$ is the sum of as many irreducible representations as $\Pi$ has summands, and a semisimple continuous representation of dimension $n$ is isomorphic to $\varphi_\Pi$ exactly when it has the Frobenius eigenvalues of $\Pi$ at almost all places.
\item We have $\varphi_{\Pi\isosum\Pi'}=\varphi_\Pi\oplus\varphi_{\Pi'}$, $\varphi_{\Pi^\vee}\cong\varphi_\Pi^\vee$ and $\varphi_{\Pi\otimes\chi}\cong\varphi_\Pi\otimes\varphi_\chi$ for a Hecke character $\chi$, whose parameter $\varphi_\chi$ is obtained from $\chi$ through the Weil group, and for unitary sums $\Pi$ and $\Pi'$ there is a unitary sum with parameter $\varphi_\Pi\otimes\varphi_{\Pi'}$.
\end{enumerate}
\end{lemma}

\Cref{lem:D-sums} is deduced from the statements of \cref{sec:hypD} on the group, Frobenius elements, the unitary correspondence and the Weil group, with strong multiplicity one \cite[Theorem~4.4]{JS81}. For isobaric sums $\Pi$ and $\Pi'$ we write $\Pi\boxtimes\Pi'$ for the isobaric sum with parameter $\varphi_\Pi\otimes\varphi_{\Pi'}$, which is semisimple; by \textup{(c)} it is a unitary sum when $\Pi$ and $\Pi'$ are. The determinant of the parameter of a cuspidal representation is the parameter of its central character \cite[\IIan{ss:release}]{Jas26b}.

\needspace{4\baselineskip}
\begin{lemma}[{\acref{lem:std-semisimple}, \acref{lem:closure-basic}}]\label{lem:D-closure}
\leavevmode
\begin{enumerate}
\item The Zariski closure of the image of a semisimple continuous representation of $L_F$ of finite dimension is reductive.
\item For a homomorphism $\varphi$ of a group to $G_2(\C)$, the Zariski closure of the image is reductive if and only if $\std\circ\varphi$ is semisimple.
\item For a unitary sum $\Pi$, the multiplicity of the trivial representation of $\GL_1(\A)$ among its summands is the dimension of the space of vectors fixed by $\varphi_\Pi(L_F)$.
\end{enumerate}
\end{lemma}

\needspace{4\baselineskip}
\begin{lemma}[{\acref{lem:pole-order}}]\label{lem:D-poles}
Let $S$ be a finite set of places containing the archimedean ones.
\begin{enumerate}
\item For a unitary sum $Y$ whose summands are unramified outside $S$, the function $L^S(s,Y)$ is meromorphic on $\C$, and the order of its pole at $s=1$ is the multiplicity of the trivial representation of $\GL_1(\A)$ in $Y$.
\item For a unitary cuspidal automorphic representation $\Pi$ of $\GL_n(\A)$, unramified outside $S$, and an algebraic representation $r$ of $\GL_n(\C)$ on a space $W$, the product $L^S(s,\Pi,r)=\prod_{v\notin S}\det(1-r(c(\Pi_v))q_v^{-s})^{-1}$ converges for $\Re s>1$ and extends to a meromorphic function on $\C$, and the order of its pole at $s=1$ is the dimension of the space of vectors of $W$ fixed by $\varphi_\Pi(L_F)$, which is also that of the fixed vectors in $W^\vee$.
\end{enumerate}
\end{lemma}
In \cite{Jas26b} part~(b) is proved when $S$ contains a finite set that depends on $\Pi$ and $r$; the proof below gives it for every $S$ as here, with the Ramanujan property (\cref{sec:hypD}).

In \cref{lem:D-closure}, \textup{(a)} and \textup{(b)} hold because a linear algebraic group over $\C$ is reductive exactly when it acts semisimply on a faithful representation, and \textup{(c)} follows from \cref{lem:D-sums}\textup{(b)}, the parameter of the trivial representation of $\GL_1(\A)$ being the trivial character \acref{lem:density}. In \cref{lem:D-poles}\textup{(b)}, the representation $r\circ\varphi_\Pi$ is unitary for a suitable inner product, so by the unitary correspondence it is the parameter of a unitary sum $Y$ with $c(Y_v)=r(c(\Pi_v))$ for almost all $v$; choose a finite $S'\supset S$ outside which all summands of $Y$ are unramified and these classes agree. Then $L^{S'}(s,\Pi,r)=L^{S'}(s,Y)$, so \textup{(a)} and \cref{lem:D-closure}\textup{(c)} give the order of the pole. By the Ramanujan property the factors of $L^S(s,\Pi,r)$ at $S'\smallsetminus S$ are finite and non-zero at $s=1$.

\subsection{The transfer and its homomorphism}\label{ss:fromB-transfer}
\begin{theorem}[{\acrefs{Theorems~\IIa{thm:main}, \IIa{thm:forms} and~\IIa{thm:landing}}{thm:main,thm:forms,thm:landing}}]\label{thm:D-transfer}
Let $J$ be a form of $G_2$ over $F$.
\begin{enumerate}
\item A discrete automorphic representation $\pi$ of $J(\A)$ has a weak transfer $\Pi_7$, an isobaric sum of degree $7$ with $c(\Pi_{7,v})=\std(c(\pi_v))$ for almost all $v$.
\item Every automorphic representation $\pi$ of $J(\A)$ has the classes of a semisimple continuous homomorphism $\varphi\colon L_F\to G_2(\C)$, and when $\pi$ is discrete, $\std\circ\varphi$ is the parameter of $\Pi_7$.
\end{enumerate}
\end{theorem}
Part \textup{(a)} of \cref{thm:D-transfer} uses nothing from \cite{gln}; part \textup{(b)} rests on it.

\needspace{4\baselineskip}
\begin{proposition}[{\acref{prop:uniqueness}}]\label{prop:D-unique}
\leavevmode
\begin{enumerate}
\item Let $\Gamma$ be a group, and let $\varphi,\varphi'$ be homomorphisms of $\Gamma$ to $G_2(\C)$ such that $\std\circ\varphi\cong\std\circ\varphi'$, with no condition of continuity or semisimplicity. Then $\varphi$ and $\varphi'$ are conjugate in $G_2(\C)$. The same holds over $\bar{\Q}_\ell$, for every prime $\ell$, by transport along a field isomorphism $\C\to\bar{\Q}_\ell$.
\item Two semisimple continuous homomorphisms $L_F\to G_2(\C)$ with the same classes are conjugate in $G_2(\C)$.
\end{enumerate}
\end{proposition}

Part \textup{(a)} rests on a theorem of Griess \cite[Theorem~1]{Gri95} on arbitrary subsets of $\std(G_2(\C))$, and the next lemma is its case $\Gamma=\Z$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:D-classes}
Two semisimple elements of $G_2(\C)$ with the same characteristic polynomial in $\std$ are conjugate in $G_2(\C)$.
\end{lemma}

\begin{proof}
For such $g$ and $g'$ the matrices $\std(g)$ and $\std(g')$ are semisimple with the same characteristic polynomial, hence conjugate in $\GL_7(\C)$. So the homomorphisms $n\mapsto g^n$ and $n\mapsto g'^n$ of $\Z$ have isomorphic composites with $\std$, and they are conjugate in $G_2(\C)$ by \cref{prop:D-unique}\textup{(a)}.
\end{proof}

As representations of $G_2(\C)$,
\begin{equation}\label{eq:L3ED}
\Lambda^3\std\cong\std\oplus\Sym^2\std,
\end{equation}
which is \aeqref{eq:L3E}.

\subsection{Levi subgroups}\label{ss:fromB-levis}
Let $T$ be a maximal split torus of $G_2$ and $B\supset T$ a Borel subgroup, with simple roots $\alpha$ (short) and $\beta$ (long). The proper standard parabolic subgroups are $B$ and $P_\gamma=M_\gamma U_\gamma$ for $\gamma\in\{\alpha,\beta\}$, where $M_\gamma$ is generated by $T$ and the root groups of $\pm\gamma$. The dual group $\hat G=G_2(\C)$ has the maximal torus $\hat T$ whose characters are the cocharacters of $T$, and $\hat M_\gamma$ is generated by $\hat T$ and the root groups of $\pm\gamma^\vee$. All inductions are normalized, and $I_P(\sigma)$ is the representation of $G_2(\A)$ induced from a representation $\sigma$ of the Levi subgroup of $P$. Let $(e_1,e_2)=(2\alpha+\beta,\alpha+\beta)$ for $\gamma=\alpha$, and $(e_1,e_2)=(\alpha+\beta,\alpha)$ for $\gamma=\beta$.

\needspace{4\baselineskip}
\begin{lemma}[{\acref{lem:two-gl2}}]\label{lem:D-gl2}
The pair $(e_1,e_2)$ is a basis of the characters of $T$, and there are isomorphisms $j_\gamma\colon M_\gamma\to\GL_2$ over $F$ and $\hat\jmath_\gamma\colon\GL_2(\C)\to\hat M_\gamma$ with $j_\gamma(t)=\operatorname{diag}(e_1(t),e_2(t))$ on $T$ and $\hat\jmath_\gamma(\operatorname{diag}(x_1,x_2))=e_1(x_1)e_2(x_2)$, where $e_1,e_2$ are read as cocharacters of $\hat T$, such that
\[
\std\circ\hat\jmath_\alpha\cong\std_2\oplus\std_2^\vee\oplus\det\oplus\det{}^{-1}\oplus1,\qquad
\std\circ\hat\jmath_\beta\cong\std_2\oplus\std_2^\vee\oplus(\Sym^2\std_2\otimes\det{}^{-1}),
\]
with $\std_2$ the standard representation of $\GL_2(\C)$.
\end{lemma}

If $\pi$ is a constituent of $I_P(\sigma)$, for a proper standard parabolic subgroup $P=MU$ and a cuspidal automorphic representation $\sigma$ of $M(\A)$, then $\pi$ is automorphic, and $c(\pi_v)$ is the image of the class of $\sigma_v$ for almost all $v$ \cite[Proposition~2 and Lemma~1]{Lan79}. There are two cases.
\begin{enumerate}
\item If $M=M_\gamma$, then $\tau=\sigma\circ j_\gamma^{-1}$ is a cuspidal automorphic representation of $\GL_2(\A)$, and $c(\pi_v)$ is the class of $\hat\jmath_\gamma(c(\tau_v))$ for almost all $v$.
\item If $M=T$, then $\sigma(t)=\eta_1(e_1(t))\eta_2(e_2(t))$ with characters $\eta_i$ of $F^\times\backslash\A^\times$, in the coordinates of $M_\alpha$, and $c(\pi_v)$ is the class of $e_1(c(\eta_{1,v}))e_2(c(\eta_{2,v}))$ for almost all $v$.
\end{enumerate}

\needspace{4\baselineskip}
\begin{theorem}[{\acref{thm:noncuspidal}}]\label{thm:D-noncuspidal}
An automorphic representation $\pi$ of $G_2(\A)$ that is not cuspidal has the classes of a semisimple continuous homomorphism $\varphi_\pi\colon L_F\to G_2(\C)$ with image in a proper Levi subgroup: one may take $\varphi_\pi=\hat\jmath_\gamma\circ\varphi_\tau$ in case \textup{(a)} and $\varphi_\pi=e_1(\varphi_{\eta_1})e_2(\varphi_{\eta_2})$ in case \textup{(b)}.
\end{theorem}

\subsection{The forms that are not split}\label{ss:fromB-forms}
This subsection also fixes the torus $T_E\times T_E$ and the element $n$ that case \textup{(c)} of \cref{prop:infinitesimal-forms} uses. The forms of $G_2$ over $F$ are inner, and a form $J$ that is not split is anisotropic over $F$, split at every finite place and compact at the real places of a non-empty set. Let $\SO_4(\C)=(\SL_2(\C)\times\SL_2(\C))/\mu_2$ be the centralizer in $G_2(\C)$ of an element of order $2$, with the first factor at a long root and the second at a short root, taken so that its diagonal torus is the maximal torus $\hat T$ of \cref{ss:fromB-levis}. We write $t_1$ and $t_2$ for the coordinates of the diagonal torus of $\SL_2(\C)\times\SL_2(\C)$, so that $t_1t_2$ and $t_1/t_2$ are characters of $\hat T$. For a quadratic extension $E$ of $F$ let $T_E$ be the torus of elements of norm one in $E$. The dual torus of $T_E\times T_E$ is identified with $\hat T$ through the characters $t_1t_2$ and $t_1/t_2$, and the group $T_E\times T_E$ is an elliptic endoscopic group of the split group $\SO_4$, with the embedding of $L$-groups that is the inclusion on $\hat T$, sends the Weil group of $E$ to $1$ and sends the other elements of the Weil group of $F$ to the image $n$ of $(j,j)$, for an element $j$ of $\SL_2(\C)$ that inverts the diagonal torus; $n$ has order $2$ and inverts $\hat T$ \acref{ss:endoscopic}.

At an embedding of $F$ in $\C$, an infinitesimal character of $J$ or of $G_2$ is an orbit of the Weyl group of $G_2(\C)$ in $X_*(\hat T)\otimes\C$, an infinitesimal character of $\SO_4$ is an orbit of the Weyl group of $\SO_4(\C)$, and one of $T_E\times T_E$ is an element.

\needspace{6\baselineskip}
\begin{proposition}[{\acref{prop:trichotomy}}]\label{prop:D-forms}
Let $J$ be a form of $G_2$ over $F$ that is not split, and let $\pi'$ be a discrete automorphic representation of $J(\A)$, with Hecke--Satake family $c$ in $G_2(\C)$ and infinitesimal character $\zeta$ at the archimedean places. One of the following holds.
\begin{enumerate}
\item There is a discrete automorphic representation of $G_2(\A)$ with Hecke--Satake family $c$ and infinitesimal character $\zeta$.
\item There is a discrete automorphic representation $\sigma$ of the split group $\SO_4(\A)$ whose Hecke--Satake family has image $c$ under the inclusion $\SO_4(\C)\subset G_2(\C)$ and whose infinitesimal character, at each embedding of $F$ in $\C$, has orbit $\zeta$ under the Weyl group of $G_2(\C)$.
\item There are a quadratic extension $E$ of $F$ and a character of $(T_E\times T_E)(F)\backslash(T_E\times T_E)(\A)$ whose Hecke--Satake family has image $c$ and whose infinitesimal character, at each embedding of $F$ in $\C$, lies in $\zeta$.
\end{enumerate}
\end{proposition}

\Cref{prop:D-forms} uses nothing from \cite{gln}. Its proof compares the stabilized discrete parts of the trace formulas of $J$, $G_2$ and $\SO_4$ \cite[(21.19) and Corollary~29.10]{Art05}, refined by infinitesimal characters and families as in \cite[Section~2.4]{Shi24}, and it needs only the standard fundamental lemma among the fundamental lemmas \acref{lem:no-weighted}.

The group $\GL_2(\C)^{(2)}$ of the pairs $(A,B)$ in $\GL_2(\C)^2$ with $\det A=\det B$ maps onto $\SO_4(\C)$ by the homomorphism
\[
p\colon\GL_2(\C)^{(2)}\to\SO_4(\C),\qquad p(A,B)=\text{the class of }(A/\delta,B/\delta),\quad\delta^2=\det A ,
\]
whose kernel is the group of pairs of equal scalars \acref{lem:GL7-transfers}.

\subsection{The lift to \texorpdfstring{$\GL_8$}{GL₈}}\label{ss:fromB-GST}
Let $\varsigma\colon G_2(\C)\to\Spin_8(\C)$ be the inclusion of the group of fixed points of the triality automorphism $\theta$, and let $\mathrm{Std}_8\colon\Spin_8(\C)\to\GL_8(\C)$ be the vector representation, so that $\mathrm{Std}_8\circ\varsigma=1\oplus\std$. The group $\Spin_8(\C)$ is the dual group of $\PGSO_8$. An automorphic representation $\Sigma'$ of a group $H'$ is a \emph{weak lift} of an automorphic representation $\Sigma$ of a group $H$, with respect to an embedding of $L$-groups, if at almost all places its Satake class is the image of that of $\Sigma$, and at each archimedean place its infinitesimal character is the image of that of $\Sigma$ \cite[Definition~3.1]{GST26}; a weak transfer, as in \cref{thm:D-transfer}, is defined by the first condition alone.

\needspace{4\baselineskip}
\begin{theorem}[Gan, Shin and Takanashi {\cite[Proposition~3.4, Theorem~3.8, Proposition~3.9 and Corollary~3.10]{GST26}}]\label{thm:D-GST}
\leavevmode
\begin{enumerate}
\item A discrete automorphic representation $\pi$ of $G_2(\A)$ has a weak lift to $\GL_8$ with respect to $\mathrm{Std}_8\circ\varsigma$, which is an isobaric sum $\Pi$ of degree $8$: we have $c(\Pi_v)=1\oplus\std(c(\pi_v))$ for almost all $v$, and at each embedding of $F$ in $\C$ the infinitesimal character of $\Pi$ is the image of that of $\pi$ under $1\oplus\std$.
\item The group $\SO_4$ is an elliptic endoscopic group of the twisted space $\PGSO_8\rtimes\theta$, with the embedding of $L$-groups that is, on $\SO_4(\C)$, the inclusion in $G_2(\C)$ followed by $\varsigma$, and is the identity on $W_F$ \cite[Section~3.1, (3.7), and Section~3.2]{GST26}. A discrete automorphic representation of $\SO_4(\A)$ has a weak lift to $\GL_8$ with respect to this embedding followed by $\mathrm{Std}_8$, which is an isobaric sum.
\item A character of $(T_E\times T_E)(F)\backslash(T_E\times T_E)(\A)$, for a quadratic extension $E$ of $F$, has a weak lift to the split group $\PGSO_8$ with respect to the embedding of the $L$-group of $T_E\times T_E$ in that of $\SO_4$ given in \cite[Section~3.1.3]{GST26} followed by the embedding of \textup{(b)}, and this lift has a weak lift to $\GL_8$ with respect to $\mathrm{Std}_8$, which is an isobaric sum.
\end{enumerate}
\end{theorem}

\subsection{The theta lifts}\label{ss:fromB-theta}
The cuspidal representations for the parameters of types \textup{(E2)} and \textup{(E4)} of \cref{ss:sorting} are theta lifts from $\PGL_3$ and from $\mathrm{PU}_3$. Let $K$ be a quadratic \'etale algebra over $F$, and let $G'$ be $\PGL_3$ when $K=F\times F$ and the quasi-split projective unitary group $\mathrm{PU}_3$ of $K/F$ when $K$ is a field. The group $G_2\times G'$ is a dual pair in the quasi-split adjoint group $\tilde G$ of type $E_6$ attached to $K$. Let $\Omega$ be the minimal representation of $\tilde G(\A)$, embedded by a map $\vartheta$ in the automorphic forms on $\tilde G(\A)$, and write $[D]=D(F)\backslash D(\A)$ for an algebraic group $D$ over $F$. For $\phi\in\Omega$ and a cusp form $f$ on $G'(\A)$, the function
\[
\vartheta(\phi,f)(g)=\int_{[G']}\vartheta(\phi)(gg')f(g')\,dg'
\]
is an automorphic form on $G_2(\A)$, and the \emph{theta lift} $\Theta(\sigma)$ of a cuspidal automorphic representation $\sigma$ of $G'(\A)$ is the span of the functions $\vartheta(\phi,f)$ with $\phi\in\Omega$ and $f\in\sigma$. For the split algebra we use the lift of \cite[(5.1)--(5.2)]{GS03}, and for a field the realization of $\Omega$ fixed in \cref{ss:hypothesis-C}. A cuspidal automorphic representation of $G'(\A)$ is \emph{globally generic} if some function in it has a non-zero Whittaker coefficient. We deduce \cref{thm:theta-split} below and prove \cref{thm:theta-classes} in \cref{ss:theta-proofs}. Neither proof uses \cite{gln}. In both, $\SL_3(\C)\subset G_2(\C)$ is a subgroup whose roots are the long roots; these subgroups are conjugate (\cref{lem:stabilizers}\textup{(a)}), and every semisimple element of $G_2(\C)$ is conjugate to its inverse.

\needspace{4\baselineskip}
\begin{theorem}[Gan and Savin {\cite[Theorem~5.1]{GS03}, \cite[Corollary~12]{GS04}}]\label{thm:theta-split}
Let $\tau$ be a cuspidal automorphic representation of $\PGL_3(\A)$. Then there is a globally generic cuspidal automorphic representation $\pi$ of $G_2(\A)$ such that, for almost all $v$, the class $c(\pi_v)$ is the image of $c(\tau_v)$ under the inclusion of $\SL_3(\C)$ in $G_2(\C)$.
\end{theorem}

\begin{proof}
By \cite[Theorem~5.1]{GS03}, the theta lift of $\tau$, formed with the automorphic realization of the minimal representation of the split adjoint group of type $E_6$ of \cite[(5.1)]{GS03}, consists of cusp forms, and its projection to the orthogonal complement of the cusp forms whose Whittaker coefficients vanish is not zero. Let $\pi$ be an irreducible summand of this complement to which the projection is not zero. It is globally generic, since it is orthogonal to the cusp forms whose Whittaker coefficients vanish, and $\pi_v\otimes\tau_v^\vee$ is a quotient of the minimal representation at every finite place $v$ \cite[Section~8, p.~2720]{GS03}; this step does not use the hypotheses of the main theorem of \cite{GS03}, that $F$ is totally real and that at each real place the component of $\tau$ is spherical or has integral infinitesimal character \cite[p.~2701]{GS03}, which enter there only through the real correspondence \cite[Theorem~2.2]{GS03}, to identify the components of the lift at the real places. At almost all $v$ the representation $\tau_v^\vee$ is unramified with class $c(\tau_v)^{-1}$, so $c(\pi_v)$ is the image of $c(\tau_v)^{-1}$ by \cite[Corollary~12]{GS04}, and this image is conjugate to that of $c(\tau_v)$.
\end{proof}

Takanashi \cite[Proposition~17.3, Definition~17.4 and Theorem~17.5]{Tak26b} gives a second construction, which we do not use: he extends a cuspidal representation of $\PGL_3(\A)$ to $(\PGL_3\rtimes\Z/2)(\A)$ by its generic extension, normalized on Whittaker functionals at the self-dual places and induced at the others, and shows that the theta lift of this extension is cuspidal with non-zero globally generic projection.

\needspace{6\baselineskip}
\begin{theorem}\label{thm:theta-classes}
Let $K$ be a quadratic extension of $F$, and let $\sigma$ be a globally generic cuspidal automorphic representation of $\mathrm{PU}_3(\A)$, for the quasi-split group $\mathrm{PU}_3$ of $K/F$. Suppose that there is a finite place $v_0$ of $F$, split in $K$, at which the Langlands parameter of $\sigma_{v_0}$, a representation of $\PGL_3(F_{v_0})$ through either place of $K$ above $v_0$, does not contain the trivial character, as in \cref{thm:intro-theta}\textup{(b)}; this holds in particular if $\sigma_{v_0}$ is supercuspidal, or unramified with $1$ not an eigenvalue of its Satake class. Then there is a globally generic cuspidal automorphic representation $\pi$ of $G_2(\A)$, in the closure of $\Theta(\sigma)$ in the space of cusp forms, with the following classes at almost all places $v$.
\begin{enumerate}
\item If $v$ splits in $K$, then $c(\pi_v)$ is the image of $c(\sigma_v)$ under the inclusion of $\SL_3(\C)$ in $G_2(\C)$. Here $\sigma_v$ is a representation of $\PGL_3(F_v)$ through one of the two places of $K$ above $v$, and the other place gives the inverse class.
\item If $v$ is inert in $K$ and $\sigma_v$ is the normalized induction $I(\chi_v)$, from a Borel subgroup with torus $K_v^\times$, of an unramified unitary character $\chi_v$, with value $z$ at a uniformizer of $F_v$, then $c(\pi_v)$ acts on the space of $\std$ with the eigenvalues $1,-1,-1,\pm z^{1/2},\pm z^{-1/2}$.
\end{enumerate}
\end{theorem}
\section{Parameters that are not elliptic}\label{sec:levi}

A semisimple homomorphism $\varphi\colon L_F\to G_2(\C)$ that is not elliptic has its image in a proper Levi subgroup of $G_2(\C)$, and \cite{gln} for $\GL_1$ and $\GL_2$ gives the automorphic representations with its classes. The notation is that of \cref{ss:fromB-levis}.

Every proper Levi subgroup of $\hat G$ is conjugate to $\hat T$, $\hat M_\alpha$ or $\hat M_\beta$, because parabolic subgroups are conjugate to standard ones and the Levi factors of a parabolic subgroup are conjugate. Let $\varphi$ be semisimple. Its image is completely reducible \cite[Proposition~8]{Sik12}: if it lies in a parabolic subgroup, it lies in a Levi subgroup of it. Since the center of $\hat G$ is trivial, the image lies in no proper parabolic subgroup exactly when its centralizer is finite \cite[Corollary~17]{Sik12}. So $\varphi$ is elliptic exactly when its image lies in no proper Levi subgroup.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:nonelliptic}
Let $\varphi\colon L_F\to G_2(\C)$ be semisimple and not elliptic. Then there are a proper standard parabolic subgroup $P=MU$ of $G_2$ and a cuspidal automorphic representation $\sigma$ of $M(\A)$ such that every constituent of $I_P(\sigma)$ is an automorphic representation of $G_2(\A)$ with the classes of $\varphi$. One may take $P=P_\gamma$ when $\varphi$ is conjugate to $\hat\jmath_\gamma\circ r$ with $r$ irreducible of dimension $2$, and $P=B$ otherwise.
\end{theorem}

\begin{proof}
The image of $\varphi$ lies in a proper Levi subgroup, so after a conjugation it lies in $\hat M_\gamma$ for some $\gamma$. Then $r=\hat\jmath_\gamma^{-1}\circ\varphi$ is a continuous representation of dimension $2$, semisimple because the Zariski closure of its image is reductive. If $r$ is irreducible, it is the parameter of a cuspidal automorphic representation $\tau$ of $\GL_2(\A)$, by \cref{lem:D-sums}\textup{(b)}, and we take $\sigma=\tau\circ j_\gamma$. If $r$ is reducible, we replace $\varphi$ by a conjugate with values in $\hat T$. Then $\varphi=e_1(\chi_1)e_2(\chi_2)$ with $\chi_i=e_i^*\circ\varphi$, where $(e_1^*,e_2^*)$ is the basis dual to $(e_1,e_2)$ for $M_\alpha$. By \cref{lem:D-sums}\textup{(b)} again, $\chi_i=\varphi_{\eta_i}$ for characters $\eta_i$ of $F^\times\backslash\A^\times$, and we take $\sigma=(\eta_1\circ e_1)(\eta_2\circ e_2)$. The representation $I_P(\sigma)$ has constituents, and each is automorphic. By \textup{(a)} and \textup{(b)} of \cref{ss:fromB-levis} its class at almost all $v$ is that of $\hat\jmath_\gamma(c(\tau_v))$, or of $e_1(c(\eta_{1,v}))e_2(c(\eta_{2,v}))$, which is the class of the semisimple part of $\varphi(\mathrm{Frob}_v)$ by \cite[\texttt{Param.Bijection}]{gln} and \eqref{eq:parameterD}. So each constituent has the classes of $\varphi$.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:elliptic-cuspidal}
Let $\varphi\colon L_F\to G_2(\C)$ be elliptic. Every automorphic representation of $G_2(\A)$ with the classes of $\varphi$ is cuspidal.
\end{corollary}

\begin{proof}
Let $\pi$ be an automorphic representation with the classes of $\varphi$ that is not cuspidal. By \cref{thm:D-noncuspidal} it has the classes of a semisimple homomorphism $\varphi_\pi$ with image in a proper Levi subgroup. Since $\varphi$ is semisimple too, $\varphi_\pi$ is conjugate to $\varphi$ by \cref{prop:D-unique}\textup{(b)}. But the centralizer of the image of $\varphi_\pi$ contains the center of a proper Levi subgroup, which is infinite, and that of the image of $\varphi$ is finite.
\end{proof}

\section{Elliptic parameters with values in \texorpdfstring{$G_2(\C)$}{G₂(C)}}\label{sec:elliptic}

This section proves \cref{thm:converse} for elliptic $\varphi$; the other case is \cref{thm:nonelliptic}. The elliptic homomorphisms are sorted into four types by the way the Zariski closure of the image acts on $\std$, and each type has its own source of cuspidal representations, as described after \cref{thm:converse}. Let $\varphi\colon L_F\to G_2(\C)$ be a continuous homomorphism, and let $H$ be the Zariski closure of its image. Semisimple homomorphisms and the classes of $\varphi$ are as in the introduction.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:bounded}
If $\varphi$ is elliptic, its image is relatively compact, and $r\circ\varphi$ is a continuous unitary representation of $L_F$, for a suitable inner product, for every algebraic representation $r$ of $G_2(\C)$.
\end{lemma}

\begin{proof}
By the item on the group in \cref{sec:hypD}, $L_F=\mathbb{R}\times L_F^1$ with $L_F^1$ compact. The image of the factor $\mathbb{R}$ is connected and commutes with the image of $\varphi$, so it lies in the centralizer of $H$, which is finite, and is trivial. So the image of $\varphi$ is that of the compact group $L_F^1$.
\end{proof}

So for elliptic $\varphi$ the representation $\std\circ\varphi$ is, by \cite[\texttt{Param.Bijection}]{gln}, the parameter of a unitary sum of degree $7$. A homomorphism with relatively compact image need not be elliptic: the trivial homomorphism is not.

\subsection{Reductive subgroups of \texorpdfstring{$G_2(\C)$}{G₂(C)}}\label{ss:sorting}
Let $\mathbb{O}$ be the algebra of complex octonions, with norm $N$ and bilinear form $\langle a,b\rangle$ such that $N(a)=\langle a,a\rangle$, and let $V$ be the space of octonions orthogonal to $1$, so that $G_2(\C)$ is the automorphism group of $\mathbb{O}$ and $\std$ is its action on $V$. For $a,b\in V$ we have $ab+ba=-2\langle a,b\rangle$, and we write $a\times b=ab+\langle a,b\rangle\in V$. The form $(a,b,c)\mapsto\langle a\times b,c\rangle$ is alternating. If $a\perp b$ then $a\times b=ab$ and $N(a\times b)=N(a)N(b)$.

We use Zorn's model of the octonions \cite[Section~1.8]{SV00}, with the sign convention in which one of the two cross products enters the product with a minus sign. The elements are the $(a,x,y,b)$ with $a,b\in\C$ and $x,y\in\C^3$, the product is
\[
(a,x,y,b)(a',x',y',b')=(aa'+x\cdot y',\ ax'+b'x-y\times y',\ a'y+by'+x\times x',\ bb'+y\cdot x'),
\]
and the norm is $ab-x\cdot y$.

In the next lemma the transitivity, the stabilizer of $u$ and the split extension for the line are in \cite[(9.8)(i)]{Gri95}, the action of that stabilizer on $u^\perp$ and its long roots in \cite[Section~2.2 and Theorem~2.2.6]{AHW19}, and the automorphisms preserving a quaternion subalgebra in \cite[Section~2.1]{SV00}. We deduce the assertions on $W_\pm$ and the normalizer and identify the stabilizer of each quaternion subalgebra with the involution centralizer $\SO_4(\C)$, specifying its long root factor as in the proof of \cite[(9.8)(i)]{Gri95}.

\needspace{4\baselineskip}
\begin{lemma}[{\cite[Corollary~1.7.3 and Section~2.1]{SV00}, \cite[Section~2.2 and Theorem~2.2.6]{AHW19}, \cite[(9.8)]{Gri95}}]\label{lem:stabilizers}
\leavevmode
\begin{enumerate}
\item For each $c\ne0$ the group $G_2(\C)$ is transitive on the vectors $u\in V$ with $N(u)=c$. The stabilizer of such a $u$ is isomorphic to $\SL_3(\C)$, and $V=\C u\oplus W_+\oplus W_-$, where $W_\pm$ are the eigenspaces of $a\mapsto a\times u$ on $u^\perp$, on which the stabilizer acts by its standard representation and the dual. The stabilizer of the line $\C u$ is the normalizer $\SL_3(\C)\rtimes\Z/2$ of this group, and its elements outside $\SL_3(\C)$ send $u$ to $-u$ and exchange $W_+$ and $W_-$. These are the subgroups $\SL_3(\C)$ whose roots are the long roots.
\item The stabilizer of a quaternion subalgebra $\mathbb{H}$ of $\mathbb{O}$ is isomorphic to $\SO_4(\C)=(\SL_2(\C)\times\SL_2(\C))/\mu_2$, the centralizer of an involution. With $\mathbb{O}=\mathbb{H}\oplus \mathbb{H}\ell$, the first factor, of a long root, acts trivially on $\mathbb{H}$ and by left multiplication on $\mathbb{H}\ell$, and the second, of a short root, acts on $\mathbb{H}$ by conjugation and on $\mathbb{H}\ell$ by right multiplication by the inverse. So $V=(\mathbb{H}\cap V)\oplus \mathbb{H}\ell$ is the sum of the adjoint representation of the second factor and of the tensor product of the two standard representations.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cite[(9.8)(i)]{Gri95} we may take $u=\operatorname{diag}(t,-t)$ in Zorn's model, with $t^2=-N(u)$. Its stabilizer fixes the diagonal algebra pointwise, so it is the group $\SL_3(\C)$ of \cite[Theorem~2.2.6]{AHW19}, acting by the standard representation and its dual on the upper and lower off-diagonal spaces, which sum to $u^\perp$ and on which $a\mapsto a\times u=au$ acts by $-t$ and $t$. The line stabilizer acts on $\C u$ by signs with kernel the stabilizer of $u$, which it normalizes, and the extension splits \cite[(9.8)(i)]{Gri95}; an element $g$ with $gu=-u$ anticommutes with $a\mapsto a\times u$ and so exchanges the two spaces, and the normalizer preserves the line $\C u$ of vectors fixed by $\SL_3(\C)$. The roots of $\SL_3(\C)$ are the weights $\epsilon_i-\epsilon_j$ of $\Lambda^2V$, where the short roots $\pm\epsilon_i$ have equal length and $\sum_i\epsilon_i=0$, so they are long, and every subgroup generated by the long root subgroups of a maximal torus is conjugate to this one.

(b) Write $\mathbb H=M_2(\C)$ and $\mathbb O=\mathbb H\oplus\mathbb H\ell$ with $\ell\in\mathbb H^\perp$ of norm $1$. The automorphisms preserving $\mathbb H$ are $x+y\ell\mapsto cxc^{-1}+(pyc^{-1})\ell$ with $p,c\in\SL_2(\C)$ \cite[Section~2.1, (2.2)]{SV00}, and $(p,c)$ is determined up to a common sign; so the stabilizer is $(\SL_2(\C)\times\SL_2(\C))/\mu_2$, whose action $y\mapsto pyc^{-1}$ on $\mathbb H\ell$ preserves $\det$ and is faithful, hence maps it onto $\SO_4(\C)$. It is the centralizer of the involution $(p,c)=(-1,1)$, whose fixed space is $\mathbb H$. With $\pm\nu_1$ and $\pm\nu_2$ the weights of $p$ and $c$, the weights of $V$ are $0$, $\pm2\nu_2$ and $\pm\nu_1\pm\nu_2$, so the short roots are $\pm2\nu_2$ and $\pm\nu_1\pm\nu_2$, and $\pm2\nu_1$ are long.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:sorting}
Let $H\subset G_2(\C)$ be a reductive subgroup. At least one of the following holds.
\begin{enumerate}
\item $V$ is irreducible under $H$.
\item $H$ preserves a line $\C u$ of $V$ with $N(u)\ne0$.
\item $H$ preserves a quaternion subalgebra of $\mathbb{O}$.
\end{enumerate}
Moreover the space $V^H$ of fixed vectors is non-degenerate, so $H$ fixes a non-zero vector exactly when it lies in a subgroup $\SL_3(\C)$ as in \cref{lem:stabilizers}\textup{(a)}.
\end{proposition}

\begin{proof}
The last assertion holds because the form pairs $V^H$ trivially with the other isotypic components of $V$. Suppose $V$ is reducible, and let $U_0$ be an irreducible proper submodule. Then $U_0\cap U_0^\perp$ is $U_0$ or $0$. In the first case $\dim U_0\le3$, and for an $H$-stable complement $N'$ of $U_0^\perp$ the form pairs $U_0$ and $N'$ perfectly, so $U_0\oplus N'$ is non-degenerate. So in all cases there is a non-degenerate $H$-stable subspace $U$ with $0\ne U\ne V$, and replacing it by $U^\perp$ we may assume $\dim U\le3$.

If $\dim U=1$ we have (b). If $\dim U=2$, let $x,y$ be an orthogonal basis of $U$ with $N(x)N(y)\ne0$. Then $h(x\times y)=\det(h|_U)\,x\times y$ for $h\in H$, and $N(x\times y)\ne0$, so (b) holds. Let $\dim U=3$, with orthonormal basis $x,y,z$, and put $\lambda=\langle x\times y,z\rangle$. The map $\mu\colon\Lambda^2U\to U^\perp$ that sends $a\wedge b$ to the component of $a\times b$ in $U^\perp$ commutes with $H$. The component of $x\times y$ in $U$ is $\lambda z$, so $N(\mu(x\wedge y))=1-\lambda^2$, and likewise for the two other pairs. Also $\langle\mu(x\wedge y),\mu(y\wedge z)\rangle=\langle x\times y,y\times z\rangle=-\langle x,z\rangle=0$, because $a\mapsto a\times y$ is an isometry of $y^\perp$. So the three vectors $\mu(x\wedge y)$, $\mu(y\wedge z)$, $\mu(z\wedge x)$ are orthogonal of norm $1-\lambda^2$.

If $\mu=0$, then $\C\oplus U$ is closed under multiplication, a quaternion subalgebra, and (c) holds. If $\lambda^2\ne1$, the image $I$ of $\mu$ is non-degenerate of dimension $3$, and the line $U^\perp\cap I^\perp$ gives (b). If $\lambda^2=1$ and $\mu\ne0$, then $I$ is totally isotropic in $U^\perp$, which has dimension $4$, so $\dim I\le2$ and the kernel of $\mu$ is a proper non-zero submodule of $\Lambda^2U\cong U\otimes\det U$. So $U$ has a proper non-zero submodule $U_1$. If $U_1$ is non-degenerate we are in a case already treated. If not, $U_1\cap U_1^\perp$ is an isotropic line in $U$, and the case $U_0\cap U_0^\perp=U_0$ of the first paragraph, applied to this line with orthogonals taken in $U$, gives a non-degenerate $H$-stable plane in $U$.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:types}
Let $\varphi$ be elliptic. Then exactly one of the following holds.
\begin{enumerate}
\item[(E1)] $\std\circ\varphi$ is irreducible.
\item[(E2)] $H$ fixes a non-zero vector of $V$. Then $H$ lies in a subgroup $\SL_3(\C)$ as in \cref{lem:stabilizers}\textup{(a)}, and $W_+\circ\varphi$ is irreducible.
\item[(E3)] $H$ lies in a subgroup $\SO_4(\C)$ as in \cref{lem:stabilizers}\textup{(b)} and fixes no non-zero vector of $V$. Then the two projective representations of $H$ of dimension $2$ are irreducible, and the two factors do not give isomorphic representations of the inverse image of $H$ in $\SL_2(\C)\times\SL_2(\C)$.
\item[(E4)] None of the above. Then $H$ preserves a line $\C u$ with $N(u)\ne0$, on which it acts by a character of order $2$.
\end{enumerate}
\end{corollary}

\begin{proof}
The four cases exclude one another: a non-zero fixed vector spans a stable line, and a subgroup $\SO_4(\C)$ as in \cref{lem:stabilizers}\textup{(b)} preserves the subspace $\mathbb{H}\cap V$ of dimension $3$. The four cases are exhaustive by \cref{prop:sorting}. In (E2), if $W_+=W'\oplus W''$ with non-zero $H$-stable summands, the torus of $\SL(W_+)$ that acts by scalars on $W'$ and on $W''$ centralizes $H$, which is excluded. In (E3), the Lie algebras of the two factors are stable under $H$ and contain no non-zero fixed vector, because such a vector lies in the Lie algebra of the centralizer of $H$. A reductive subgroup of $\PGL_2(\C)$ that fixes no non-zero vector of $\mathfrak{sl}_2$ lies in no torus and is irreducible. The fixed vectors in $\mathbb{H}\ell$ are the homomorphisms between the two representations of dimension $2$.
\end{proof}

The irreducibility in (E2) uses that $H$ is reductive: a Borel subgroup of $\SL_3(\C)$ has finite centralizer in $G_2(\C)$ and preserves a line of $W_+$. The four cases are treated in \cref{ss:E1,ss:E2,ss:E3,ss:E4}. Parameters of type (E4) exist over every number field, so the case of \cref{thm:converse} proved with the theta lift from $\mathrm{PU}_3$ (\cref{thm:E4}) is not empty. Let $H_{27}\subset\SL_3(\C)$ be the Heisenberg group of order $27$, generated by $\operatorname{diag}(1,\zeta_3,\zeta_3^2)$, with $\zeta_3$ a primitive cube root of unity, and by a cyclic permutation matrix. It is stable under $g\mapsto{}^tg^{-1}$, which is induced by an involution $g'$ of the normalizer $\SL_3(\C)\rtimes\Z/2$. The group $H_{27}\rtimes\langle g'\rangle$ has order $54$, it acts on $V$ by the sum of a character of order $2$ and an irreducible representation of dimension $6$, so it fixes no vector and preserves no quaternion subalgebra, and its centralizer is trivial. It is solvable, hence a Galois group over $F$ by Shafarevich's theorem \cite[Theorem~9.6.1]{NSW08}, and by the item on the group in \cref{sec:hypD} it is the image of an elliptic homomorphism $L_F\to G_2(\C)$.

\subsection{Parameters of type \textup{(E1)}}\label{ss:E1}
The proof of \cref{thm:E1} applies the theorem of Hundley and Liu \cite[Theorem~1.0.2]{HL23}, with \cref{lem:HL} for one step of the proof of \cite[Proposition~7.4.18]{HL23}.

\needspace{4\baselineskip}
\begin{theorem}[Hundley and Liu {\cite[Theorem~1.0.2]{HL23}}]\label{thm:HL-descent}
Let $\Pi$ be a cuspidal automorphic representation of $\GL_7(\A)$. Suppose that the following conditions hold.
\begin{enumerate}
\item[(1)] The partial $L$-function $L^S(s,\Pi,\Lambda^3)$ has a pole at $s=1$ for some finite set $S$ of places.
\item[(2)] For almost all places $v$ at which $\Pi_v$ is unramified, the Satake class of $\Pi_v$ meets $\std(G_2(\C))$.
\end{enumerate}
Then there is a globally generic cuspidal automorphic representation $\sigma$ of $G_2(\A)$ such that $\std(c(\sigma_v))$ is conjugate in $\GL_7(\C)$ to $c(\Pi_v)$ for almost all $v$.
\end{theorem}

\Cref{lem:HL} concerns the group $GE_7$ of similitudes of type $E_7$ of \cite[Section~7.3.2]{HL23}, with the simple roots $\alpha_1,\dots,\alpha_7$ numbered as in Bourbaki; we write a root by its coefficients at the simple roots, and $X_\gamma$ for a root vector of a root $\gamma$. For a set $I$ of simple roots, $P_I$ is the standard parabolic subgroup whose Levi subgroup contains the root groups of the $\alpha_i$ with $i\in I$, and $Q$ is the standard parabolic subgroup whose unipotent radical contains the root groups of $\alpha_4$ and $\alpha_6$ and of no other simple root. Let $R$ be the unipotent radical of $P_{\{2,3,5,6\}}$ and $\beta=0101000$. The group $U_4'$ is the product of the root groups of the roots of $R$ other than $\beta$. For $a\in F^\times$ the nilpotent element $f_2'(a)$ is a sum of root vectors for the negatives of the six roots
\[
1000000,\quad 0011000,\quad 0111100,\quad 0001110,\quad 0111110,\quad 0000001,
\]
and it defines a character $\psi'$ of $U_4'(\A)$, trivial on $U_4'(F)$; in \cite{HL23} these are $U_4'=wU_4w^{-1}$ and $f_2'(a)=\operatorname{Ad}(w)f_2(a)$. The \emph{period} $(U,\psi)$ of an automorphic form is its Fourier coefficient along a unipotent group $U$ and a character $\psi$. The root group of $\alpha_2$, which lies in every standard parabolic subgroup, carries the root group of $0001000$ into the product of that group and the root group of $\beta$.

In the proof of \cite[Proposition~7.4.18]{HL23}, for $a\ne0$, \cite[Corollary~3.2.7]{HL23} is applied to the period $(U_4',\psi')$. That corollary concerns a reductive group $G$ over a $p$-adic field, parabolic subgroups $P$ and $Q$, a subgroup $U$ of the unipotent radical $U_P$ of $P$ normalized by $P$, and a character $\psi_U$ of $U$ trivial on $(U,U_P)$: if no element of the orbit of the nilpotent element attached to $\psi_U$ lies in the Lie algebra of the unipotent radical of $Q$, then the twisted Jacquet module of $\operatorname{Ind}_Q^G(\chi)$ along $(U,\psi_U)$ vanishes for every character $\chi$ of $Q$. The condition that $U$ be normalized by $P$ holds for $R$ and not for $U_4'$, and \cref{lem:HL} writes the period along $U_4'$ as a sum of periods along $R$, to each of which the corollary applies. The theorem of Leen \cite[Corollary~1.2]{Lee26a} does not avoid this step: its proof obtains the representation of $G_2(\A)$ from \cite[Theorem~1.0.2]{HL23}.

\begin{lemma}[A period as a sum of periods along a unipotent radical]\label{lem:HL}
Let $a\ne0$, and let $\psi'$ be the character of $U_4'$ attached to $f_2'(a)$. Let $R$ be the unipotent radical of $P_{\{2,3,5,6\}}$. Then the period $(U_4',\psi')$ is a sum of periods $(R,\psi_\xi)$, $\xi\in F$, to each of which \cite[Corollary~3.2.7]{HL23} applies, with $P=P_{\{2,3,5,6\}}$.
\end{lemma}

\begin{proof}
Call $c_1+c_4+c_7$ the \emph{degree} of a root with coefficients $c_i$ at the simple roots. The roots of $R$ are those of positive degree, and the roots of $U_4'$ are those of $R$ other than $\beta=0101000$. The Levi subgroup of $P_{\{2,3,5,6\}}$ normalizes $R$ and not $U_4'$, as $0100000+0001000=\beta$, so \cite[Corollary~3.2.7]{HL23} is applied to $R$. The six roots in the support of $\psi'$ and $\beta$ have degree $1$, so $\psi'$ is trivial on $[R,R]\subset U_4'$, and the period $(U_4',\psi')$ is the sum over $\xi\in F$ of the periods $(R,\psi_\xi)$ of \cite[p.~4427]{HL23}, with $\psi_\xi$ attached to $X_\xi=f_2'(a)+\xi X_{-\beta}$. Now $\operatorname{ad}(Y)^{13}=0$ for $Y$ in the Lie algebra of the unipotent radical of $Q$, by the grading $c_4+c_6$ with values from $-6$ to $6$, while $\operatorname{ad}(X_\xi)^{13}\ne0$: the cocharacter $-\beta^\vee$ fixes $f_2'(a)$ and multiplies $X_{-\beta}$ by $t^2$, so $f_2'(a)$ lies in the closure of the orbit of $X_\xi$, and $\operatorname{ad}(f_2'(a))^{13}$ has rank $2$ by \cite[Lemma~7.4.17]{HL23} and the table in the proof of \cite[Lemma~7.4.5]{HL23}. So the corollary applies to each $(R,\psi_\xi)$, with $P=P_{\{2,3,5,6\}}$.
\end{proof}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:E1}
Let $\varphi$ be elliptic with $\std\circ\varphi$ irreducible. Then there is a globally generic cuspidal automorphic representation of $G_2(\A)$ with the classes of $\varphi$.
\end{theorem}

\begin{proof}
By \cref{lem:bounded} and \cite[\texttt{Param.Bijection}]{gln}, $\std\circ\varphi$ is the parameter of a unitary cuspidal automorphic representation $\Pi_7$ of $\GL_7(\A)$, and $c(\Pi_{7,v})$ is the class of $\std(\varphi(\mathrm{Frob}_v))$ for almost all $v$. By \cref{lem:D-poles}\textup{(b)} the order of the pole of $L^S(s,\Pi_7,\Lambda^3)$ at $s=1$ is the dimension of $(\Lambda^3V)^H$. Since $\Lambda^3V\cong V\oplus\Sym^2V$ as representations of $G_2(\C)$ by \eqref{eq:L3ED} and $V$ is irreducible under $H$ and orthogonal, this dimension is $1$. This verifies condition~(1) of \cref{thm:HL-descent}. The equality of Satake classes above verifies condition~(2) since $\varphi$ takes values in $G_2(\C)$. So there is a globally generic cuspidal automorphic representation $\pi$ of $G_2(\A)$ such that $\std(c(\pi_v))$ is conjugate to $c(\Pi_{7,v})$ for almost all $v$. By \cref{lem:D-classes}, $\pi$ has the classes of $\varphi$.
\end{proof}

\subsection{Parameters of type \textup{(E2)}}\label{ss:E2}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:E2}
Let $\varphi$ be elliptic of type \textup{(E2)}. Then there is a globally generic cuspidal automorphic representation of $G_2(\A)$ with the classes of $\varphi$.
\end{theorem}

\begin{proof}
After a conjugation $H$ lies in the stabilizer $\SL_3(\C)$ of a vector $u$. Let $\rho=W_+\circ\varphi\colon L_F\to\SL_3(\C)$. It is irreducible by \cref{cor:types} and unitary by \cref{lem:bounded}, so it is the parameter of a unitary cuspidal automorphic representation $\tau$ of $\GL_3(\A)$. The central character of $\tau$ has the parameter $\det\rho=1$, so it is trivial, and $\tau$ is a cuspidal automorphic representation of $\PGL_3(\A)$. By \cref{thm:theta-split} there is a globally generic cuspidal automorphic representation $\pi$ of $G_2(\A)$ such that $c(\pi_v)$ is the image of $c(\tau_v)$ under the inclusion of $\SL_3(\C)$ in $G_2(\C)$ for almost all $v$. All subgroups $\SL_3(\C)$ of $G_2(\C)$ that act on $V$ by $1\oplus3\oplus3^\vee$ are conjugate, by \cref{lem:stabilizers}(a), so $\pi$ has the classes of $\varphi$.
\end{proof}

\subsection{Lifting to \texorpdfstring{$\GL_2$}{GL₂} and to pairs with equal determinants}\label{ss:gspin}
Type \textup{(E3)} needs a lift of a homomorphism $L_F\to\SO_4(\C)$ to the group $\GL_2(\C)^{(2)}$ of \cref{ss:fromB-forms}, along the homomorphism $p$ defined there, whose kernel is the group of pairs of equal scalars.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:gspin}
\begin{enumerate}
\item Let $\bar\psi\colon L_F\to\PGL_2(\C)$ be a continuous homomorphism whose image has reductive Zariski closure. Then $\bar\psi$ lifts to a continuous homomorphism $L_F\to\GL_2(\C)$.
\item Let $\psi\colon L_F\to\SO_4(\C)$ be a continuous homomorphism whose image has reductive Zariski closure. Then there is a continuous homomorphism $(\rho_1,\rho_2)\colon L_F\to\GL_2(\C)^{(2)}$ with $\psi=p\circ(\rho_1,\rho_2)$. If the image of $\psi$ is relatively compact, the lift can be chosen with $\rho_1$ and $\rho_2$ unitary.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) No statement we use concerns the second cohomology of $L_F$ with coefficients in $\C^\times$, whose vanishing would lift $\bar\psi$ at once; for the Weil group this vanishing is \cite[Theorem~1]{Raj04}. So we lift through $W_F$ when $\bar\psi$ factors through it, and otherwise through the cuspidal representation of $\GL_3(\A)$ with parameter $\Ad\circ\bar\psi$. Let $\bar H$ be the Zariski closure of the image. Its identity component is a torus, possibly trivial, or $\PGL_2(\C)$. Let $\bar H^0$ be a torus. Its inverse image under $\bar\psi$ is an open subgroup of finite index of $L_F$ that contains the identity component, so by the item on the group in \cref{sec:hypD} it is $L_E$ for a finite extension $E$ of $F$, and $\bar\psi(L_E)$ is abelian. By the item on the Weil group in \cref{sec:hypD} the kernel of $L_F\to W_F$ lies in the closure of the commutator subgroup of $L_E$, so $\bar\psi$ is trivial on it. Thus $\bar\psi$ factors continuously through $W_F$. By \cite[Theorem~1 and Proposition~4]{Raj04} the pullback of $\GL_2(\C)\to\PGL_2(\C)$ along the resulting map splits continuously, giving a lift of $\bar\psi$ to $\GL_2(\C)$.

Let $\bar H=\PGL_2(\C)$. Its centralizer in $\PGL_2(\C)$ is trivial, so the image of $\bar\psi$ is relatively compact by the argument of \cref{lem:bounded}, and $r=\Ad\circ\bar\psi\colon L_F\to\SO_3(\C)$ is an irreducible unitary representation with real character. By \cite[\texttt{Param.Bijection}]{gln} and \cref{lem:D-sums}\textup{(c)} it is the parameter of a self-dual unitary cuspidal automorphic representation $\Pi_3$ of $\GL_3(\A)$. By a theorem of Ramakrishnan \cite[Theorem~A]{Ram14}, $\Pi_3\otimes\mu=\Ad^0\tau$ for a quadratic character $\mu$ and a cuspidal automorphic representation $\tau$ of $\GL_2(\A)$, which we may take unitary, where $\Ad^0$ is the lift of Gelbart and Jacquet. At almost all places $v$, where $c(\tau_v)$ has eigenvalues $a,b$, the class $c((\Ad^0\tau)_v)$ has eigenvalues $a/b,1,b/a$ \cite[Section~3.5]{GJ78}, and by the unitary correspondence these are the eigenvalues of $\Ad\circ\varphi_\tau$ at a Frobenius element at $v$. Since $\Ad\circ\varphi_\tau$ is unitary, it is the parameter of $\Ad^0\tau=\Pi_3\otimes\mu$ by \cref{lem:D-sums}\textup{(b)}, and that parameter is $r\otimes\varphi_\mu$ by \cref{lem:D-sums}\textup{(c)}. So $r\otimes\varphi_\mu\cong\Ad\circ\varphi_\tau$. Taking determinants gives $\varphi_\mu^3=1$, so $\mu=1$ and $r\cong\Ad\circ\varphi_\tau$. An element of $\GL_3(\C)$ that carries one of these representations to the other normalizes $\SO_3(\C)$, the Zariski closure of both images, so it is the product of a scalar and of $\Ad(h)$ for some $h\in\PGL_2(\C)$. Since $\Ad$ is injective on $\PGL_2(\C)$, the conjugate of $\varphi_\tau$ by a representative of $h^{-1}$ lifts $\bar\psi$.

(b) By (a) the two projective components of $\psi$ lift to $\rho_1,\rho_2\colon L_F\to\GL_2(\C)$. Let $T(x)$ be the operator $X\mapsto\rho_1(x)X\rho_2(x)^{-1}$ on the space of matrices of size $2$. The action $X\mapsto g_1Xg_2^{-1}$ of $\GL_2(\C)^{(2)}$ on this space is trivial on the pairs of equal scalars, so it descends to $\SO_4(\C)$ through $p$. For each $x$ the operators $\psi(x)$ and $T(x)$ differ by a scalar $c(x)$, and $c$ is a continuous character. Replacing $\rho_1$ by $c\rho_1$ we get $\psi(x)=T(x)$. Since $\psi(x)$ preserves the determinant, $\det\rho_1=\det\rho_2$. If the image of $\psi$ is relatively compact, we multiply both $\rho_i$ by $|\det\rho_1|^{-1/2}$. Then $|\det\rho_i|=1$ and the projective images are relatively compact, so the images of the $\rho_i$ are relatively compact.
\end{proof}

\subsection{Parameters of type \textup{(E3)}}\label{ss:E3}
Let $\varphi$ be of type (E3). By \cref{lem:bounded} and \cref{prop:gspin}(b), $\varphi$ lifts to a pair $(\rho_L,\rho_S)$ of unitary representations of $L_F$ of dimension $2$ with the same determinant $\omega$, where $\rho_L$ belongs to the factor of a long root and $\rho_S$ to that of a short root. In these terms
\begin{equation}\label{eq:E3-std}
\std\circ\varphi=\Ad\rho_S\oplus(\rho_S\otimes\rho_L^\vee),\qquad\fg_2\circ\varphi=\Ad\rho_S\oplus\Ad\rho_L\oplus C,\qquad C=\rho_L\otimes\Sym^3\rho_S\otimes\omega^{-2}.
\end{equation}
For the second identity, take the short root $\alpha$ and the long root $3\alpha+2\beta$, which are orthogonal: the other eight roots form two $\alpha$-strings of length $4$ and four $(3\alpha+2\beta)$-strings of length $2$, so they span $\mathrm{std}_l\otimes\Sym^3\mathrm{std}_s$.
The centralizer of $H$ is finite, so $\fg_2$ has no non-zero vector fixed by $H$, and neither has $C$. The next lemma shows that the constituents of $\std\circ\varphi$ are then pairwise non-isomorphic; the proof of \cref{thm:E3} uses this to apply the theorem of Takanashi to the pair of cuspidal representations with parameters $\rho_S$ and $\rho_L$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:mult-free}
Let $\Gamma$ be a group and $\rho_S,\rho_L\colon\Gamma\to\GL_2(\C)$ irreducible representations with the same determinant $\omega$, not isomorphic to each other. Let $A=\Sym^2\rho_S\otimes\omega^{-1}$, which is $\Ad\rho_S$, $B=\rho_S\otimes\rho_L^\vee$ and $C=\rho_L\otimes\Sym^3\rho_S\otimes\omega^{-2}$, and suppose that these are semisimple and that $C$ has no non-zero fixed vector. Then the irreducible constituents of $A\oplus B$ are pairwise non-isomorphic.
\end{lemma}

\begin{proof}
By Schur's lemma a character $\eta$ occurs at most once in $\rho_S\otimes\rho_S^\vee=1\oplus A$ and in $B$, and the trivial character does not occur in $A$ or in $B$. So $A$ is multiplicity free. If $B\cong U\oplus U$ with $U$ irreducible of dimension $2$, then the space of homomorphisms from $\rho_L\otimes\rho_L^\vee$ to $\rho_S\otimes\rho_S^\vee$ has dimension $4$, and that from $\Ad\rho_L$ to $\Ad\rho_S$ has dimension $3$. This excludes that $\Ad\rho_S$ is irreducible or the sum of a character and an irreducible plane, so $\Ad\rho_S\cong\Ad\rho_L$ is a sum of three distinct characters, quadratic and of product $1$. Then both projective representations have image a Klein four-group in $\PGL_2(\C)$ and the same kernel. Two such subgroups are conjugate, and the normalizer of one induces all its automorphisms. So $\rho_L\cong\rho_S\otimes\chi$ for a character $\chi$, and $B$ is a sum of four characters, a contradiction. So $B$ is multiplicity free.

A character $\eta$ common to $A$ and $B$ gives $\rho_S\otimes\eta\cong\rho_S$ and $\rho_L\otimes\eta\cong\rho_S$, and $\eta^2=1$ by the determinants, so $\rho_L\cong\rho_S$. If $A$ is irreducible and occurs in $B$, then $B=A\oplus\chi$, so $\rho_L\otimes\chi\cong\rho_S$ and $\chi^2=1$, and $B=\chi\oplus A\otimes\chi$. Then $A\cong A\otimes\chi$, so $\chi^3=1$ and $\chi=1$. Finally let $A=\epsilon\oplus U$ with $U$ irreducible of dimension $2$, occurring in $B$. From $\rho_S\otimes\Sym^2\rho_S\cong\Sym^3\rho_S\oplus\rho_S\otimes\omega$ and $\rho_S\otimes\epsilon\cong\rho_S$ we get $\Sym^3\rho_S\cong\rho_S\otimes U\otimes\omega$, hence $C\cong B\otimes U$, because $\rho_L\otimes\omega^{-1}\cong\rho_L^\vee$. Since $U$ is self-dual, $C$ has a non-zero fixed vector, a contradiction.
\end{proof}

\needspace{6\baselineskip}
\begin{theorem}[{Takanashi \cite[p.~2, Sections~20 and~33, Theorems~31.1(1) and~33.1]{Tak26b}}]\label{thm:Tak33}
Assume the twisted weighted fundamental lemma for the unramified twisted endoscopic Levi data of the twisted space $\PGSO_8\rtimes\theta$ \cite[p.~2]{Tak26b}, which the preprint \cite{HD26} proves outside a finite set of places; this suffices (\acref{ss:sources}). Let $\Pi_1$, $\Pi_2$ be cuspidal automorphic representations of $\GL_2(\A)$ with equal central characters, and write $\Pi_1\boxtimes\Pi_2^\vee=\boxplus_{i\in I}\tau_i$ with $\tau_i$ cuspidal on $\GL_{d_i}(\A)$. Assume that $\Pi_1\not\cong\Pi_2$, that the $\tau_i$ are of orthogonal type, and that $(\Pi_1\boxtimes\Pi_2^\vee)\boxplus\Ad(\Pi_1)$ has pairwise distinct summands. Let $c(\psi)$ be the family whose image under $\std$ is $\Ad(c(\Pi_{1,v}))\oplus c(\Pi_{1,v})\otimes c(\Pi_{2,v})^\vee$, and $S_\psi=\{(\varepsilon_i)\in\{\pm1\}^I:\prod_i\varepsilon_i^{d_i}=1\}$. Then a representation $\pi=\otimes_v\pi_v$ with $\pi_v$ in the packet of the local parameter \cite[Theorem~31.1(1)]{Tak26b} occurs in the part of the discrete spectrum of $G_2(\A)$ with family $c(\psi)$ with multiplicity $\dim\rho_\pi^{S_\psi}$, where $\rho_\pi$ is the tensor product of the representations $\rho_{\pi_v}$ of the local component groups pulled back to $S_\psi$.
\end{theorem}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:E3}
Let $\varphi$ be elliptic of type \textup{(E3)}. Then there is a cuspidal automorphic representation of $G_2(\A)$ with the classes of $\varphi$.
\end{theorem}

\begin{proof}
Let $\rho_L$, $\rho_S$, $\omega$ and $C$ be as in \eqref{eq:E3-std}; $C$ is the representation of \cref{lem:mult-free} and has no non-zero fixed vector. By \cref{cor:types}, $\rho_S$ and $\rho_L$ are irreducible and not isomorphic. Let $\Pi_S$ and $\Pi_L$ be the unitary cuspidal automorphic representations of $\GL_2(\A)$ with parameters $\rho_S$ and $\rho_L$. They have the same central character, with parameter $\omega$. Let $\Ad^0\Pi_S$ be the unitary sum with parameter $\Ad\rho_S$; it has the Satake classes of the lift of Gelbart and Jacquet. By \cref{lem:mult-free}, \cite[\texttt{Param.Bijection}]{gln} and \cref{lem:D-sums}\textup{(b)} and~\textup{(c)}, the unitary sum $(\Pi_S\boxtimes\Pi_L^\vee)\isosum\Ad^0\Pi_S$, whose parameter is $\std\circ\varphi$, has pairwise distinct summands.

Each summand is of orthogonal type. Indeed $\Ad\rho_S$ carries the trace form, and $\rho_S\otimes\rho_L^\vee\cong\rho_S\otimes\rho_L\otimes\omega^{-1}$ carries the product of the two alternating pairings $\rho_S\times\rho_S\to\omega$ and $\rho_L\times\rho_L\to\omega$, which is symmetric and non-degenerate. The dual of an irreducible constituent of one of these two representations is again a constituent of it. If it were a different constituent, the elements acting by a scalar $t$ on the first, by $t^{-1}$ on the second and trivially on the other constituents of that representation would form a torus of dimension $1$ in its special orthogonal group, commuting with the image of $L_F$. This torus is the image of a torus of dimension $1$ of $\SO_4(\C)$, contained in the factor attached to $\rho_S$ in the case of $\Ad\rho_S$. The commutators of its elements with the image of $\varphi$ lie in a finite group and depend continuously on the element, so they are trivial, and the torus centralizes the image of $\varphi$, against ellipticity. So each constituent is self-dual, the form is non-degenerate on it because it occurs once, and the corresponding cuspidal summand $\mu$ is of orthogonal type: by \cref{lem:D-poles}\textup{(b)} for $r=\Sym^2$, the order of the pole of $L^S(s,\mu,\Sym^2)$ at $s=1$ is the multiplicity of the trivial character in $\Sym^2\varphi_\mu$, which is $1$ because the invariant form of $\varphi_\mu$ is symmetric, and the local factors at the places of $S$ have no zeros, so the complete function has a pole there. This is the type of \cite[Theorem~1.5.3(a)]{Art13}.

So the pair $(\Pi_S,\Pi_L)$ defines a parameter $\psi$ of $\SO_4$ to which \cref{thm:Tak33} applies, with $\Pi_1=\Pi_S$ and $\Pi_2=\Pi_L$, and the Hecke--Satake family attached to $\psi$ there has the image $\Ad(c(\Pi_{S,v}))\oplus c(\Pi_{S,v})\otimes c(\Pi_{L,v})^\vee$ under $\std$, so it is the family of the classes of $\varphi$, by \cref{lem:D-classes}. The local parameters are tempered by the Ramanujan property (\cref{sec:hypD}). We choose $\pi_v$ with $\rho_{\pi_v}$ trivial at every place: at a finite place by the bijection of \cite[Theorem~31.1(1)]{Tak26b}, which at an unramified place, where the component group is trivial since centralizers of semisimple elements of $G_2(\C)$ are connected, gives the spherical representation with the prescribed Satake class \cite[Section~2 and proof of Theorem~30.7]{Tak26b}; at a real place the generic member, whose character is trivial for the Whittaker-normalized transfer factors of \cite[Section~1.3]{Tak26b} by \cite[Theorem~11.5 and Corollary~11.6]{She08}; at a complex place the component group is trivial, since the image of the parameter lies in a torus. So $\pi=\otimes_v\pi_v$ occurs in the discrete spectrum by \cref{thm:Tak33}, with the classes of $\varphi$. It is cuspidal by \cref{cor:elliptic-cuspidal}.
\end{proof}

\subsection{Parameters of type \textup{(E4)}}\label{ss:E4}
For a parameter of type (E4) we find a normal form and the cuspidal representation of $\mathrm{PU}_3$ that it defines, which \cref{thm:theta-classes} lifts to $G_2$. In Zorn's model of \cref{ss:sorting} let $u=(1,0,0,-1)$, and let $W_+$ and $W_-$ be the spaces of the $(0,x,0,0)$ and of the $(0,0,y,0)$. A matrix $A\in\SL_3(\C)$ acts by $(a,Ax,{}^tA^{-1}y,b)$, and $g_0\colon(a,x,y,b)\mapsto(b,-y,-x,a)$ is an automorphism of order $2$ with $g_0u=-u$ and $g_0Ag_0^{-1}={}^tA^{-1}$. The stabilizer of the line $\C u$ is $\mathcal N=\SL_3(\C)\sqcup\SL_3(\C)g_0$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:coset}
Let $n\in\mathcal N$, $n\notin\SL_3(\C)$. Then $n^2$ acts on $W_+$ with eigenvalues $1,w,w^{-1}$ for some $w\in\C^\times$, and $n$ acts on $V$ with the eigenvalues $1,-1,-1,\pm w^{1/2},\pm w^{-1/2}$.
\end{lemma}

\begin{proof}
Let $n=Ag_0$. Then $n$ exchanges $W_+$ and $W_-$, and $n^2$ acts on $W_+$ by $D=A\,{}^tA^{-1}$. We have $\det(D-1)=\det(A-{}^tA)\det A^{-1}=0$, because an antisymmetric matrix of size $3$ is singular, and ${}^tD=A^{-1}D^{-1}A$, so the eigenvalues of $D$ are $1,w,w^{-1}$. The characteristic polynomial of $n$ on $W_+\oplus W_-$ is $\det(x^2-D)$, and $nu=-u$.
\end{proof}

Let $\varphi$ be of type (E4). After a conjugation $H\subset\mathcal N$, and $H$ is not contained in $\SL_3(\C)$. The composite of $\varphi$ with $\mathcal N\to\Z/2$ is a character of order $2$ of $L_F$, and by the item on the group in \cref{sec:hypD} its kernel is $L_K$ for a quadratic extension $K$ of $F$. The unitary correspondence and the Ramanujan property hold over $K$ by the item on extensions of the ground field in \cref{sec:hypD}, as does \cref{lem:D-sums}; below we use them over $K$ as well as over $F$. Let $H_1=H\cap\SL_3(\C)$. The Zariski closure of $\varphi(L_K)$ has index at most $2$ in $H$ and lies in $H_1$, so it is $H_1$. Let $\rho$ be the representation of $L_K$ on $W_+$. It is unitary by \cref{lem:bounded}. Recall that $H$ fixes no non-zero vector of $V$ and preserves no quaternion subalgebra.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:E4}
\begin{enumerate}
\item The representation of $H_1$ on $W_+$ is irreducible.
\item It is not isomorphic to its dual, and the function $h\mapsto\det(1-h|W_+)$ is not identically zero on $H_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix $g\in H$, $g\notin H_1$. Suppose that $\C a\subset W_+$ is a line stable under $H_1$ with $\langle a,ga\rangle\ne0$. By the multiplication table, $\C\oplus\C u\oplus\C a\oplus\C ga$ is a subalgebra with non-degenerate norm, hence a quaternion subalgebra. It is stable under $H_1$, which is normal in $H$, and under $g$, because $g^2\in H_1$. This is excluded. Now suppose that $W_+$ is reducible under $H_1$. If $H_1$ acts by scalars, every line is stable, and the form $(a,a')\mapsto\langle a,ga'\rangle$ on $W_+$ is non-degenerate, so it is not alternating and $\langle a,ga\rangle\ne0$ for some $a$. If $W_+$ has an isotypic component $\C c$ of dimension $1$ and one of dimension $2$, then $g$ carries $\C c$ to the isotypic component of dimension $1$ of $W_-$, which is the one that pairs with $\C c$, so $\langle c,gc\rangle\ne0$. If $W_+$ is the sum of three lines $\C a_i$ on which $H_1$ acts by distinct characters, then $g$, which normalizes $H_1$, exchanges $W_+$ and $W_-$ and preserves the pairing between them, carries each $\C a_i$ to a line $\C a^*_{\sigma(i)}$ of the dual basis of $W_-$ and, by the pairing, each $\C a^*_i$ to $\C a_{\sigma(i)}$, for one permutation $\sigma$; since $g^2\in H_1$ fixes each $\C a_i$, we have $\sigma^2=1$. It has a fixed point $i$, and $\langle a_i,ga_i\rangle\ne0$.

(b) Suppose $W_+$ is self-dual under $H_1$. The invariant bilinear form is unique up to a scalar and is symmetric, the dimension being odd. After conjugation by an element of $\SL_3(\C)$ we have $H_1\subset\SO_3(\C)$. Let $Ag_0\in H$. For $h\in H_1$ the element $Ag_0h(Ag_0)^{-1}=AhA^{-1}$ lies in $H_1$, so $A\,{}^tA$ commutes with $H_1$ and is a scalar $c^{-1}$ with $c^3=1$. Then $A_0=c^{-1}A$ lies in $\SO_3(\C)$, and the conjugate of $Ag_0$ by the central element $c$ of $\SL_3(\C)$ is $A_0g_0$. So a conjugate of $H$ lies in $\SO_3(\C)\times\langle g_0\rangle$. This group preserves the quaternion subalgebra of the elements $(a,x,-x,a)$, which is excluded. Finally $\det(1-h)=\tr(h^{-1})-\tr(h)$ for $h\in\SL_3(\C)$, and a representation of the reductive group $H_1$ is determined by its character.
\end{proof}

By \cref{lem:E4}(a) and \cite[\texttt{Param.Bijection}]{gln}, $\rho$ is the parameter of a unitary cuspidal automorphic representation $\Pi_K$ of $\GL_3(\A_K)$. Its central character is trivial, since $\det\rho=1$.

The lift from $\mathrm{PU}_3$ is applied to the representations given by the following theorem. The map from the unitary group in three variables of $K/F$ to its quotient $\mathrm{PU}_3$ by the center is surjective on the points over $F$ and over each $F_v$, and the cuspidal automorphic representations of $\mathrm{PU}_3(\A)$ are those of the unitary group with trivial central character \cite[Lemma~3.1]{BHLS24}.

The results of \cite{Mok15} assume the stabilization of the twisted trace formula \cite[Hypothesis~4.2.1]{Mok15}, which M{\oe}glin and Waldspurger prove \cite{MW16} assuming the twisted weighted fundamental lemma outside a finite set of places \cite[II.4.4, VII.2.1 and X.8.1]{MW16}; there that lemma is proved in the preprint \cite{HD26} (Theorems~1.1 and~1.4, Section~1.14), and the other unproved assertions on which \cite{Mok15} relies are proved in the preprint \cite{AGIKMS}. The globally generic member is \cite[Corollary~9.2.4(b)]{Mok15}, which Mok obtains from his classification and the descent of Ginzburg, Rallis and Soudry for unitary groups \cite{GRS11} by the argument of \cite[Proposition~8.3.2]{Art13}.

\needspace{4\baselineskip}
\begin{theorem}[Consequence of {\cite[Corollaries~9.2.3 and~9.2.4(b)]{Mok15}}]\label{thm:mok}
Let $K$ be a quadratic extension of $F$, and let $\Pi$ be a unitary cuspidal automorphic representation of $\GL_3(\A_K)$ with trivial central character that is conjugate self-dual, that is, isomorphic to the contragredient of its conjugate under $\mathrm{Gal}(K/F)$, and whose Asai $L$-function $L^S(s,\Pi,\mathrm{As}^+)$ has a pole at $s=1$. Then there is a globally generic cuspidal automorphic representation $\sigma$ of the quasi-split unitary group in three variables of $K/F$, with trivial central character, whose base change is $\Pi$ at almost all places. That is, at almost all finite places $v$, if $v$ splits in $K$, then $\sigma_v\cong\Pi_w$ for a place $w$ above $v$, and if $v$ is inert and $\Pi_w$ is tempered, then, viewed on the projective unitary group by \cite[Lemma~3.1]{BHLS24}, $\sigma_v$ is the normalized induction $I(\chi_v)$, from a Borel subgroup with torus $K_v^\times$, of an unramified unitary character $\chi_v$ with $c(\Pi_w)=\{\chi_v(\varpi_v),1,\chi_v(\varpi_v)^{-1}\}$ for a uniformizer $\varpi_v$ of $F_v$.
\end{theorem}

\begin{proof}
We take the sign $+1$ and the trivial character for the embedding of $L$-groups in \cite[Section~2.5]{Mok15}. The complete Asai $L$-function has a pole at $s=1$, since the local factors left out of $L^S$ have no zeros. As $(-1)^{3-1}\cdot(+1)=+1$, \cite[Corollaries~9.2.3 and~9.2.4(b)]{Mok15} give a globally generic cuspidal member $\sigma$ of the packet of $\Pi$. At the split places the base change is the identification of \cite[Sections~2.4 and~2.5]{Mok15}, with the projection to $w$. The central character of $\sigma$ is a character of $T_K(F)\backslash T_K(\A)$, for the torus $T_K$ of elements of norm one. It is trivial at almost all places: at the split places because that of $\Pi$ is, and at the inert places because $\sigma_v$ is spherical and $T_K(F_v)$ lies in the hyperspecial subgroup. Hence it is trivial, since $T_K(F)$ is dense in the product of the $T_K(F_v)$ over a finite set of places, by the map $x\mapsto x/\bar x$ and weak approximation for $K^\times$. At an unramified inert place where the parameter is tempered, the spherical member of the packet is a constituent of the normalized induction of a unitary unramified character of the torus \cite[Section~7.1, before and at~(7.1.1)]{Mok15}. The central character is trivial, so this character descends to the torus of the projective group, where it is a character $\chi_v$ of $K_v^\times$. Its base change has the characters $\chi_v$, $1$ and $(\chi_v^c)^{-1}$, with $c$ the conjugation of $K_v$ over $F_v$, and $\chi_v^c=\chi_v$ because $\chi_v$ is unramified. The induction $I(\chi_v)$ is irreducible \cite[Section~5.1 and Proposition~5.1]{BS24}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:E4-place}
There are infinitely many places $v$ of $F$, split in $K$, such that for some place $w$ of $K$ above $v$ the representation $\Pi_{K,w}$ is unramified and $1$ is not an eigenvalue of $c(\Pi_{K,w})$.
\end{lemma}

\begin{proof}
We use no density statement for the Frobenius elements of $L_K$ at the places of degree one over $F$ alone, so we argue with $L$-functions over $K$, to which the other places contribute a factor holomorphic and without zeros on $\Re s>\tfrac12$. Suppose not. Then $c(\Pi_{K,w})$ contains $1$ and has determinant $1$, hence equals its inverse, for almost all places $w$ of $K$ of degree $1$ over $F$. So the partial $L$-functions $L^S(s,\Pi_K\times\Pi_K)$ and $L^S(s,\Pi_K\times\Pi_K^\vee)$ have the same Euler factors at these places. At the other places $w$ the norm of $w$ is the square of the norm of a place of $F$, and the Satake eigenvalues have absolute value $1$ by the Ramanujan property over $K$ (\cref{sec:hypD}), so the product of the Euler factors over these places converges absolutely to a holomorphic function without zeros on $\Re s>\tfrac12$, for each of the two functions. Since $(s-1)L^S(s,\Pi_K\times\Pi_K^\vee)$ has a non-zero limit as $s\to1$ from the right, so has $(s-1)L^S(s,\Pi_K\times\Pi_K)$, and therefore $\Pi_K\cong\Pi_K^\vee$ \cite[Propositions~(3.3) and~(3.6)]{JS81}. By \cref{lem:D-sums}\textup{(c)} over $K$, $\rho\cong\rho^\vee$, so $\tr(h^{-1})=\tr(h)$ on $\varphi(L_K)$ and on $H_1$, against \cref{lem:E4}(b).
\end{proof}

\needspace{3\baselineskip}
\begin{lemma}\label{lem:asai}
The representation $\Pi_K$ satisfies the hypotheses of \cref{thm:mok}.
\end{lemma}

\begin{proof}
Fix $w_c\in L_F$ outside $L_K$ and let $n=\varphi(w_c)$. The form $B(x,y)=\langle nx,y\rangle$ on $W_+$ is non-degenerate. For $\gamma\in L_K$ it satisfies $B(\rho(w_c^{-1}\gamma w_c)x,\rho(\gamma)y)=B(x,y)$, and $B(y,\rho(w_c^2)x)=\langle ny,n^2x\rangle=\langle y,nx\rangle=B(x,y)$, because $n$ preserves the symmetric form $\langle\ ,\ \rangle$. So $\rho$ is conjugate self-dual, and conjugate orthogonal in the sense of \cite[Section~2.2]{Mok15}. Conjugation by $w_c$ carries the Frobenius elements of $L_K$ at a place $w$ above a place of $F$ unramified in $K$ to those at the conjugate place, by \cref{lem:D-release}\textup{(a)}. So by \cite[\texttt{Param.Bijection}]{gln} and \cref{lem:D-sums} over $K$ the first property shows that $\Pi_K$ is conjugate self-dual. Let $\mathrm{As}^+(\rho)$ be the representation of $L_F$ on $W_+\otimes W_+$ in which $\gamma\in L_K$ acts by $\rho(\gamma)\otimes\rho(w_c^{-1}\gamma w_c)$ and $w_c$ by $x\otimes y\mapsto\rho(w_c^2)y\otimes x$. It is unitary. By \cref{lem:D-release}\textup{(a)}, a Frobenius element of $L_F$ at a place $v$ split in $K$ is one of $L_K$ at a place $w$ above $v$ and its conjugate by $w_c$ is one at the other place, and at an inert $v$ its square is a Frobenius element of $L_K$ at $w$. So the Frobenius eigenvalues of $\mathrm{As}^+(\rho)$ at the unramified places are those that define the Asai $L$-function, so $L^S(s,\Pi_K,\mathrm{As}^+)=L^S(s,\Sigma)$ for the unitary sum $\Sigma$ of degree $9$ with this parameter. The invariants of $L_K$ in $W_+\otimes W_+$ form a line, since $\rho$ is irreducible, and $w_c$ acts on it trivially because $\rho$ is conjugate orthogonal \cite[Section~2.2]{Mok15}. So $\Sigma$ contains the trivial representation once, and $L^S(s,\Sigma)$ has a simple pole at $s=1$ by \cref{lem:D-poles}\textup{(a)}.
\end{proof}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:E4}
Let $\varphi$ be elliptic of type \textup{(E4)}. Then there is a globally generic cuspidal automorphic representation of $G_2(\A)$ with the classes of $\varphi$.
\end{theorem}

The proof uses the condition of \cref{thm:intro-theta}\textup{(b)} at one split place, which \cref{lem:E4-place} provides. \Cref{cor:elliptic-cuspidal} shows that an automorphic representation with the classes of $\varphi$ is cuspidal, but it does not replace this condition, because the classes of a summand of the lift are known only once the lift is known to consist of cusp forms (\cref{prop:summand}), and it is to such a summand that the Whittaker coefficient of \cref{thm:intro-theta}\textup{(a)} passes.

\begin{proof}
Let $K$, $\rho$ and $\Pi_K$ be as above. By \cref{lem:asai,thm:mok} there is a globally generic cuspidal $\sigma$ with trivial central character whose base change is $\Pi_K$ at almost all places. The components of $\Pi_K$ are tempered by the Ramanujan property over $K$ (\cref{sec:hypD}), so the description of $\sigma_v$ in \cref{thm:mok} holds at almost all inert places. By \cite[Lemma~3.1 and the paragraph after its proof]{BHLS24} we regard $\sigma$ as a globally generic cuspidal automorphic representation of $\mathrm{PU}_3(\A)$. By \cref{lem:E4-place} there is a place $v$, split in $K$, where $\sigma_v$ is unramified and $1$ is not an eigenvalue of its class. Here we use that the classes of $\Pi_K$ at the two places above $v$ are inverse to each other, because $\Pi_K$ is conjugate self-dual, so that it does not matter which of the two places \cref{thm:mok} provides. So \cref{thm:theta-classes} applies to $\sigma$. Let $\pi$ be the globally generic cuspidal automorphic representation of $G_2(\A)$ that it gives. At almost all places $v$ split in $K$, the class of $\sigma_v$ is that of $\rho(\mathrm{Frob}_w)^{\pm1}$, where $\rho(\mathrm{Frob}_w)$ is the restriction of $\varphi(\mathrm{Frob}_v)\in\SL_3(\C)$ to $W_+$ by \cref{lem:D-release}\textup{(a)}, and \cref{thm:theta-classes}\textup{(a)} shows that $c(\pi_v)$ is the class of $\varphi(\mathrm{Frob}_v)$. At almost all inert places, $\varphi(\mathrm{Frob}_v)$ lies outside $\SL_3(\C)$ and its square acts on $W_+$ as $\rho(\mathrm{Frob}_w)$ by \cref{lem:D-release}\textup{(a)}, with eigenvalues $1,z,z^{-1}$, where $z$ or $z^{-1}$ is the value of $\chi_v$ at a uniformizer of $F_v$. By \cref{lem:coset} and \cref{thm:theta-classes}\textup{(b)}, $\varphi(\mathrm{Frob}_v)$ and $c(\pi_v)$ have the same eigenvalues on $V$, and they are conjugate by \cref{lem:D-classes}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:converse}}{the converse theorem}}\label{ss:proof-both}
Let $\varphi$ be semisimple. If $\varphi$ is not elliptic, the representation is given by \cref{thm:nonelliptic}. If it is elliptic, it is of one of the types (E1) to (E4) by \cref{cor:types}, and \cref{thm:E1,thm:E2,thm:E3,thm:E4} give a cuspidal representation in each case. \Cref{thm:E1,thm:E2,thm:E4} give a globally generic representation, so the representation is globally generic unless $\varphi$ is of type \textup{(E3)}. We do not know whether $\pi$ can be taken globally generic in type \textup{(E3)}.

\begin{proof}[Proof of \cref{prop:image}]
If the parameter is conjugate to $\std\circ\varphi'$, then $\varphi'$ is semisimple by \cref{lem:D-closure}\textup{(b)}, \cref{thm:converse} gives an automorphic representation $\pi'$ with the classes of $\varphi'$, cuspidal if $\varphi'$ is elliptic, and $\std(c(\pi'_v))$ has the eigenvalues of $c(\Pi'_v)$ for almost all $v$. Conversely, if $\Pi'$ is the weak transfer of $\pi'$, the homomorphism $\varphi'$ of \cref{thm:D-transfer}\textup{(b)} is semisimple, and $\std\circ\varphi'$ has the eigenvalues of $c(\Pi'_v)$ at the Frobenius elements of almost all places, so it is the parameter of $\Pi'$ by \cref{lem:D-sums}\textup{(b)}.
\end{proof}
\section{Galois representations}\label{sec:galois}

This section proves \cref{thm:galois}, with $\ell$, $\iota$ and $\Gamma_F$ as fixed before its statement. The parameter $\varphi_\Pi$ and the Galois representation $\rho_\Pi$ of an $L$-algebraic isobaric sum are representations of different groups, and here we compare them through their Frobenius eigenvalues at almost all places. What passes from one to the other is the list of irreducible constituents with their multiplicities, duals and tensor products (\cref{lem:dictionary}), and \cref{prop:both-sides} carries the conclusion of \cref{thm:D-transfer}\textup{(b)} from one side to the other. The groups $G_2$ and $\GL_n$, the representation $\std$ and the algebraic representations of $\GL_n$ are taken over $\Q$, so they are defined on the points with values in $\bar{\Q}_\ell$, and they commute with $\iota$.

\subsection{Infinitesimal characters}\label{ss:infinitesimal}
\begin{proposition}\label{prop:infinitesimal}\label{prop:infinitesimal-forms}
Let $J$ be a form of $G_2$ over $F$, let $\pi$ be a discrete automorphic representation of $J(\A)$, and let $\Pi_7$ be a weak transfer of $\pi$. At every embedding of $F$ in $\C$ the infinitesimal character of $\Pi_7$ is the image under $\std$ of that of $\pi$. In particular $\Pi_7$ is $L$-algebraic if and only if $\pi$ is.
\end{proposition}

\begin{proof}
Suppose first that $J$ is split. The lift $\Pi$ of $\pi$ to $\GL_8$ has at each embedding the infinitesimal character that is the image of that of $\pi$ under $1\oplus\std$ (\cref{thm:D-GST}\textup{(a)}). The infinitesimal character of an isobaric sum is the union of those of its summands, and that of the trivial representation of $\GL_1$ is $0$. Since $\Pi=1\isosum\Pi_7$, by the equality of the Satake classes at almost all places and strong multiplicity one, the first assertion follows on removing one zero.

Now suppose that $J$ is not split, and write $\pi'$ for the given representation, with Hecke--Satake family $c$ and infinitesimal character $\zeta$. By \cref{prop:D-forms}, one of its cases holds, with the infinitesimal characters stated there, in the notation of \cref{ss:fromB-forms}. In case (a), $\Pi_7$ is also a weak transfer of the discrete automorphic representation of the split group found there, which has the infinitesimal character $\zeta$, and the split case gives the assertion.

In cases (b) and (c) let $\zeta'$ be the infinitesimal character of $\sigma$, or of the character of $T_E\times T_E$. We find an isobaric sum $\Pi$ of degree $8$ with $c(\Pi_v)=1\oplus\std(c_v)$ for almost all $v$, whose infinitesimal character at each embedding is the image of $\zeta'$ under $1\oplus\std$, that is, the union of $\{0\}$ and the image of $\zeta$ under $\std$. Then $\Pi=1\isosum\Pi_7$ by strong multiplicity one, and removing one zero gives the assertion.

In case (b), the weak lift $\Pi$ of $\sigma$ to $\GL_8$ of \cref{thm:D-GST}\textup{(b)} is an isobaric sum. As a weak lift, $\Pi$ has the images of the Satake classes of $\sigma$ at almost all places and the image of its infinitesimal character. Since $\mathrm{Std}_8\circ\varsigma=1\oplus\std$, this is the sum we want.

In case (c), the character of $(T_E\times T_E)(\A)$ has a weak lift to the split group $\PGSO_8$, and this lift has a weak lift $\Pi$ to $\GL_8$, which is an isobaric sum (\cref{thm:D-GST}\textup{(c)}). The embedding of \cite[Section~3.1.3]{GST26} used there is conjugate in $\SO_4(\C)$ to the one of \cref{ss:fromB-forms}, so it gives the same images of Satake classes and of infinitesimal characters: each identifies the dual torus of $T_E\times T_E$ with $\hat T$ through the characters $t_1t_2$ and $t_1/t_2$, in one order or the other, which conjugation by the image of $(1,j)$ exchanges while fixing $n$; each sends $W_E$ to $1$ and a lift of the non-trivial element of $\mathrm{Gal}(E/F)$ to an element that inverts $\hat T$; and two embeddings with these properties and the same order are conjugate under $\hat T$, since every element of $\hat T$ is a square. So $\Pi$ is the sum we want.

For the last assertion, the infinitesimal character of $\pi$ at an embedding is the orbit under the Weyl group of an element $\lambda$ of the complexified character group of $T$, which is the complexified cocharacter group of $\hat T$, and its image under $\std$ consists of $0$ and the six values of $\lambda$ on the short roots of $G_2(\C)$. These six values are integers exactly when $\lambda$ is a character, because the short roots of $G_2(\C)$ span the character group of $\hat T$.
\end{proof}

\subsection{The constituents on the two sides}\label{ss:two-sides}
A continuous semisimple representation of $\Gamma_F$ on a vector space of finite dimension over $\bar{\Q}_\ell$ that is unramified at almost all places is determined up to isomorphism by the eigenvalues of the Frobenius elements at almost all places: these elements are dense in the quotient of $\Gamma_F$ through which the representation factors, by the Chebotarev density theorem \cite[Chapter~I, Section~2.2]{Ser68}, and a semisimple representation is determined by its character. For an $L$-algebraic isobaric sum $\Pi$ we write $\rho_\Pi$ for the representation of \cite[\texttt{Model.AdicReciprocity}]{gln}.

\begin{lemma}\label{lem:dictionary}
Let $\Pi$ and $\Pi'$ be $L$-algebraic isobaric sums, of degrees $n$ and $n'$.
\begin{enumerate}
\item Every summand of $\Pi$ is $L$-algebraic, and so are $\Pi\isosum\Pi'$ and $\Pi^\vee$. We have $\varphi_{\Pi\isosum\Pi'}\cong\varphi_\Pi\oplus\varphi_{\Pi'}$ and $\rho_{\Pi\isosum\Pi'}\cong\rho_\Pi\oplus\rho_{\Pi'}$, and $\varphi_{\Pi^\vee}\cong\varphi_\Pi^\vee$ and $\rho_{\Pi^\vee}\cong\rho_\Pi^\vee$.
\item If $n=n'$, then $\varphi_\Pi\cong\varphi_{\Pi'}$ if and only if $\Pi=\Pi'$, and if and only if $\rho_\Pi\cong\rho_{\Pi'}$. The representation $\varphi_\Pi$ is irreducible if and only if $\Pi$ is cuspidal, and if and only if $\rho_\Pi$ is irreducible. It is the trivial character if and only if $\Pi$ is the trivial representation of $\GL_1(\A)$, and if and only if $\rho_\Pi$ is the trivial character.
\item For every algebraic representation $R\colon\GL_n\to\GL_m$ there is an $L$-algebraic isobaric sum $\Pi_R$ of degree $m$ such that $\varphi_{\Pi_R}\cong R\circ\varphi_\Pi$ and $\rho_{\Pi_R}\cong R\circ\rho_\Pi$. The isobaric sum $\Pi\boxtimes\Pi'$ of degree $nn'$, whose parameter is $\varphi_\Pi\otimes\varphi_{\Pi'}$ (\cref{ss:fromB-parameters}), is $L$-algebraic, and $\rho_{\Pi\boxtimes\Pi'}\cong\rho_\Pi\otimes\rho_{\Pi'}$.
\item Let $\Pi$ be cuspidal and self-dual. Then $\varphi_\Pi$ preserves a non-degenerate symmetric bilinear form if and only if $\rho_\Pi$ does.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The infinitesimal character of an isobaric sum is the union of those of its summands, and that of $\Pi^\vee$ is the negative of that of $\Pi$. This gives the first sentence. The statements on $\varphi$ are \eqref{eq:parameterD} and \cref{lem:D-sums}\textup{(c)}. In each of the two statements on $\rho$ both sides are continuous and semisimple, and at almost all places they are unramified with the same Frobenius eigenvalues, so they are isomorphic.

(b) The first assertion is the bijection of \cref{lem:D-sums}\textup{(b)} and the uniqueness in \cite[\texttt{Model.AdicReciprocity}]{gln}. By \eqref{eq:parameterD} and \cite[\texttt{Param.Bijection}]{gln}, the representation $\varphi_\Pi$ is the sum of as many irreducible representations as $\Pi$ has summands, and $\rho_\Pi$ is irreducible exactly when $\Pi$ is cuspidal by \cite[\texttt{Model.AdicReciprocity}]{gln}. The parameter of the trivial representation of $\GL_1(\A)$ is trivial by \cite[\texttt{Param.Characters}]{gln}, and its Galois representation has the eigenvalue $1$ at almost all Frobenius elements, so it is trivial. The converse follows from the first assertion.

(c) The Zariski closure of the image of $\varphi_\Pi$ is reductive (\cref{lem:D-closure}\textup{(a)}), so $R\circ\varphi_\Pi$ is semisimple. By \cref{lem:D-sums}\textup{(b)} it is the parameter of an isobaric sum $\Pi_R$ of degree $m$, and $c(\Pi_{R,v})$ has the eigenvalues of $R(c(\Pi_v))$ for almost all $v$. By \cref{lem:D-release}\textup{(b)}, $\Pi_R$ is the lift of $\Pi$ along $R$, and its infinitesimal character at an embedding of $F$ in $\C$ consists of the values of the weights of $R$ on that of $\Pi$, which are integers. So $\Pi_R$ is $L$-algebraic. The representation $R\circ\rho_\Pi$ is continuous, it is semisimple because the Zariski closure of the image of $\rho_\Pi$ is reductive, and for almost all $v$ it is unramified at $v$ with the Frobenius eigenvalues $R(\iota(c(\Pi_v)))=\iota(R(c(\Pi_v)))$, which are those of $\rho_{\Pi_R}$. So $R\circ\rho_\Pi\cong\rho_{\Pi_R}$.

The tensor product is not an algebraic representation of one group $\GL_n$, and we reach it through the exterior square of $\GL_{n+n'}$. Let $\Sigma=\Pi\boxtimes\Pi'$, and let $\Sigma_0$ be the isobaric sum with parameter $\Lambda^2\varphi_\Pi\oplus\Lambda^2\varphi_{\Pi'}$. For representations $A$ and $B$ of a group we have $\Lambda^2(A\oplus B)\cong\Lambda^2A\oplus\Lambda^2B\oplus(A\otimes B)$. So the first assertion, applied to $\Pi\isosum\Pi'$ and to the exterior square of $\GL_{n+n'}$, shows that $\Sigma\isosum\Sigma_0$ is $L$-algebraic with Galois representation $\Lambda^2\rho_\Pi\oplus\Lambda^2\rho_{\Pi'}\oplus(\rho_\Pi\otimes\rho_{\Pi'})$. By (a) the sums $\Sigma$ and $\Sigma_0$ are $L$-algebraic, and $\rho_{\Sigma_0}\cong\Lambda^2\rho_\Pi\oplus\Lambda^2\rho_{\Pi'}$ by the first assertion applied to $\Pi$ and to $\Pi'$. All these representations are semisimple, so $\rho_\Sigma\cong\rho_\Pi\otimes\rho_{\Pi'}$.

(d) An irreducible self-dual representation preserves a non-degenerate bilinear form, unique up to a scalar, and this form is symmetric exactly when the symmetric square of the representation contains the trivial character. By (a), (b) and (c), applied to the symmetric square of $\GL_n$, the trivial character has the same multiplicity in $\Sym^2\varphi_\Pi$ and in $\Sym^2\rho_\Pi$, namely the multiplicity of the trivial representation of $\GL_1(\A)$ among the summands of $\Pi_{\Sym^2}$.
\end{proof}

By (a) and (b) the irreducible constituents of $\varphi_\Pi$ and those of $\rho_\Pi$ are both indexed by the summands of $\Pi$, with the same multiplicities.

\subsection{Finite images and a dihedral group}\label{ss:two-lemmas}
The comparison of \cref{prop:both-sides} rests on Chenevier's description of the subgroups of $\SO_7(\C)$ all of whose elements have the eigenvalues of elements of $G_2(\C)$. Let $V_7$ be a complex quadratic space of dimension $7$. A \emph{$G_2$-subgroup} of $\SO(V_7)$, or of $\GL_7(\C)$, is a conjugate of $\std(G_2(\C))$. An element of $\GL_7(\C)$ \emph{has $G_2$ shape} if its eigenvalues, with multiplicity, are $1,a,a^{-1},b,b^{-1},ab,(ab)^{-1}$ for some $a,b\in\C^\times$.

\needspace{4\baselineskip}
\begin{theorem}[Chenevier {\cite[Theorem~4.18]{Che19}}, in the form of {\acref{thm:chenevier}}]\label{thm:D-chenevier}
Let $\Gamma\subset\SO(V_7)$ be a subgroup that acts semisimply on $V_7$ and all of whose elements have $G_2$ shape. Then exactly one of the following holds.
\begin{enumerate}
\item $\Gamma$ lies in a $G_2$-subgroup of $\SO(V_7)$.
\item $\Gamma$ is isomorphic to $\GL_2(\Z/3)$ or to $\SL_2(\Z/3)$. In the first case $V_7\cong\nu\oplus h\oplus p\oplus p^\vee$, where $\nu$ is the character of order $2$, $h$ is the irreducible representation of dimension $2$ of the quotient $S_3$, and $p$ is faithful of dimension $2$, with determinant $\nu$. In the second case $V_7\cong1\oplus\eta\oplus\eta^{-1}\oplus u\oplus u$, where $\eta$ is a character of order $3$ and $u$ is the irreducible representation of dimension $2$ and determinant $1$.
\item $\Gamma\cong\Z/2\times\Z/4$, and $V_7$ is the sum of the seven non-trivial characters of $\Gamma$.
\item $\Gamma$ is the image of a non-abelian subgroup $\Gamma'$, not dihedral of order $8$, of the group of similitudes of a quadratic plane $P$ with similitude factor $\mu=\pm1$, on which $\mu$ is not trivial, and $V_7\cong P\oplus P^\vee\oplus\epsilon\oplus\mu\oplus\epsilon\mu$ with $\epsilon=\det P$.
\end{enumerate}
\end{theorem}

The form \acref{thm:chenevier} differs from \cite[Theorem~4.18]{Che19} in three points. Semisimplicity on $V_7$ replaces the assumption (S) of \cite[Definition~4.15]{Che19}, which it implies over $\C$ \cite[Proposition~4.16(ii)]{Che19}; the cases (b) and (d) are described by the representation on $V_7$, where \cite{Che19} names the embeddings of \cite[Propositions~4.12 and~4.7]{Che19}; and in the proof of \cite[Lemma~4.36]{Che19}, that the two constituents of dimension $3$ there are not both self-dual, which is drawn from \cite[Lemma~4.31]{Che19}, a statement on constituents of non-trivial determinant, is supplied for trivial determinant by \acref{lem:dual-constituents}. The two lemmas of this subsection serve the proof of \cref{prop:both-sides}. The first compares the two sides when an image is finite, as in cases (b) and (c) of \cref{thm:D-chenevier}, and the second recognizes case (d) on the constituents.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:finite-comparison}
Let $\Pi$ be an $L$-algebraic isobaric sum. Write $\mathrm{pr}\colon L_F\to\Gamma_F$ for the map of the item on the group in \cref{sec:hypD}. If either $\varphi_\Pi$ or $\rho_\Pi$ has finite image, both do and
\[
 \varphi_\Pi\cong(\iota^{-1}\circ\rho_\Pi)\circ\mathrm{pr} .
\]
\end{lemma}

\begin{proof}
At a prime above $v$, a Frobenius element of $L_F$ is $x^{-1}w_p(\mathrm{pr}(x)\sigma\mathrm{pr}(x)^{-1})x$ with $\sigma$ a geometric Frobenius element. Its image under $\mathrm{pr}$ is $\sigma$, since $\mathrm{pr}\circ w_p$ is the inclusion of the Weil group at $P_p$. Thus in every finite Galois quotient it maps to geometric Frobenius at every place unramified in that quotient.

If $\varphi_\Pi$ has finite image, it kills the identity component $\ker\mathrm{pr}$ of $L_F$ by the item on the group in \cref{sec:hypD}, so $\varphi_\Pi=r\circ\mathrm{pr}$ with $r$ continuous, since the compact factor of $L_F$ maps onto $\Gamma_F$. Then $\iota\circ r$ is continuous with finite image and semisimple. By the preceding paragraph, \cref{lem:D-sums}\textup{(b)} and \cite[\texttt{Model.AdicReciprocity}]{gln} it has the same Frobenius eigenvalues as $\rho_\Pi$ almost everywhere, so they are isomorphic by \cref{ss:two-sides}. If $\rho_\Pi$ has finite image, $(\iota^{-1}\circ\rho_\Pi)\circ\mathrm{pr}$ is continuous and unitarizable, with the Frobenius eigenvalues of $\Pi$ almost everywhere by \cite[\texttt{Model.AdicReciprocity}]{gln} and the same compatibility. Now apply \cref{lem:D-sums}\textup{(b)}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:dihedral}
Let $P$ be a quadratic plane over $\C$, and let $\Gamma'$ be a non-abelian subgroup of its group of similitudes on which the similitude factor $\mu$ takes the values $1$ and $-1$ and no other. Then $\Gamma'$ is dihedral of order $8$ if and only if $P$ is isomorphic to $P^\vee$ as a representation of $\Gamma'$ and the determinant is not trivial on $\Gamma'$.
\end{lemma}

\begin{proof}
A similitude preserves the pair of isotropic lines of $P$, and on those that fix both lines the similitude factor is the determinant. Write $\epsilon$ for the determinant on $\Gamma'$. The elements of $\Gamma'$ that fix both lines form the subgroup $A$ on which $\epsilon=\mu$. It is abelian, hence proper, of index $2$, and not contained in the scalars. So the two isotropic lines are the only lines stable under $A$, and $P$ is irreducible under $\Gamma'$.

If $\Gamma'$ is dihedral of order $8$, then $P$ is its irreducible representation of dimension $2$, which is self-dual and in which the reflections have determinant $-1$. Conversely, if $P\cong P^\vee$ and $\epsilon$ is not trivial, then $\mu$ and $\epsilon$ are both non-trivial on $\Gamma'$ and $P$ is irreducible and self-dual, so $\Gamma'$ is dihedral of order $8$ by \cite[Lemma~4.23]{Che19}.
\end{proof}

\subsection{The comparison}\label{ss:both-sides}
\begin{proposition}\label{prop:both-sides}
Let $\Pi$ be an $L$-algebraic isobaric sum of degree $7$. Then $\varphi_\Pi$ is conjugate in $\GL_7(\C)$ to a homomorphism into $\std(G_2(\C))$ if and only if $\rho_\Pi$ is conjugate in $\GL_7(\bar{\Q}_\ell)$ to a homomorphism into $\std(G_2(\bar{\Q}_\ell))$.
\end{proposition}

\begin{proof}
For an $L$-algebraic isobaric sum $\Sigma$ of degree $n$ let $\rho^\C_\Sigma=\iota^{-1}\circ\rho_\Sigma$, a semisimple representation of the group $\Gamma_F$ on $\C^n$. Since $\iota$ maps $\std(G_2(\C))$ onto $\std(G_2(\bar{\Q}_\ell))$, the second condition holds if and only if $\rho^\C_\Pi$ is conjugate in $\GL_7(\C)$ to a homomorphism into $\std(G_2(\C))$. The assertions of \cref{lem:dictionary} hold with $\rho^\C$ in place of $\rho$, and they are symmetric in the two families $(\varphi_\Sigma)$ and $(\rho^\C_\Sigma)$. So we write $(X_\Sigma,Y_\Sigma)$ for one of the pairs $(\varphi_\Sigma,\rho^\C_\Sigma)$ and $(\rho^\C_\Sigma,\varphi_\Sigma)$, we suppose that $Y_\Pi$ lies in a $G_2$-subgroup, and we show that $X_\Pi$ lies in a $G_2$-subgroup. For each summand $\tau$ of $\Pi$ the representations $X_\tau$ and $Y_\tau$ are irreducible, and $X_\Pi$ and $Y_\Pi$ are the sums of these.

\emph{The quadratic form.} The representation $Y_\Pi$ is self-dual, so $\Pi=\Pi^\vee$. It preserves a non-degenerate symmetric bilinear form $B$ and has determinant $1$. Two isotypic components of $Y_\Pi$ are orthogonal for $B$ unless their constituents are dual to each other. So for a self-dual summand $\tau$ of $\Pi$, of multiplicity $m$, the form $B$ is non-degenerate on the isotypic component of $Y_\tau$, where it is the tensor product of the invariant form of $Y_\tau$ and a non-degenerate form on the multiplicity space, symmetric if the first is symmetric and alternating if not. Hence $m$ is even when the invariant form of $Y_\tau$ is alternating. By \cref{lem:dictionary}(d) the invariant form of $X_\tau$ is alternating exactly when that of $Y_\tau$ is. So $X_\Pi$ preserves a non-degenerate symmetric bilinear form: on the isotypic component of each self-dual $X_\tau$ we take the tensor product of its invariant form and a non-degenerate form of the same sign on the multiplicity space, and on the sum of the isotypic components of $X_\tau$ and $X_\tau^\vee$, for $X_\tau$ not self-dual, the hyperbolic form. By \cref{lem:dictionary}(b) and (c), applied to the determinant, $\det X_\Pi=1$. Let $V_7$ be the space of $X_\Pi$ with this form and $\Gamma_X\subset\SO(V_7)$ the image of $X_\Pi$.

\emph{The type.} By \eqref{eq:L3ED} we have $\Lambda^3Y_\Pi\cong Y_\Pi\oplus\Sym^2Y_\Pi$. By \cref{lem:dictionary}(b) and (c) the same holds for $X_\Pi$, so $\Lambda^3V_7\cong V_7\oplus\Sym^2V_7$ as representations of $\Gamma_X$, and every element of $\Gamma_X$ has $G_2$ shape \cite[Proposition~4.4]{Che19}. The group $\Gamma_X$ acts semisimply on $V_7$, so one of the four cases of \cref{thm:D-chenevier} holds for it. In case (a), $X_\Pi$ lies in a $G_2$-subgroup. We suppose that $\Gamma_X$ is in one of the cases (b), (c) and (d), and obtain a contradiction in each. Let $\Gamma_Y$ be the image of $Y_\Pi$. After a conjugation it is a subgroup of $\std(G_2(\C))$, acting on the space $V$ of \cref{ss:sorting}. It acts semisimply, it lies in $\SO(V)$, and it is in case (a) of \cref{thm:D-chenevier}, so it is in none of the other three.

\emph{Cases \textup{(b)} and \textup{(c)}.} Since $\Gamma_X$ is finite, \cref{lem:finite-comparison} and the surjectivity of $\mathrm{pr}$ give a conjugacy of $\Gamma_X$ and $\Gamma_Y$ in $\GL_7(\C)$. It identifies their seven-dimensional modules. Thus $\Gamma_Y$ satisfies the same description in \cref{thm:D-chenevier}\textup{(b)} or (c) as $\Gamma_X$, contrary to (a) for $\Gamma_Y$.

\emph{Case \textup{(d)}.} Let $\sigma$ be the representation of dimension $2$ on $P$, with image $\Gamma'$, and $\epsilon=\det\sigma$. It is irreducible, because it is semisimple and $\Gamma'$ is not abelian. We have $\mu^2=1$ and $\mu\ne1$, the quadratic form of $P$, which $\Gamma'$ multiplies by $\mu$, gives $\sigma^\vee\cong\sigma\otimes\mu$, and $\epsilon\mu\ne1$, since the elements of $\Gamma'$ with $\epsilon=\mu$ form an abelian subgroup, as in the proof of \cref{lem:dihedral}. So $\Pi=\tau_\sigma\isosum\tau_\sigma^\vee\isosum\chi_\epsilon\isosum\chi_\mu\isosum\chi_\epsilon\chi_\mu$ with $X_{\tau_\sigma}=\sigma$, $X_{\chi_\epsilon}=\epsilon$ and $X_{\chi_\mu}=\mu$. The exception of the dihedral group of order $8$ in \cref{thm:D-chenevier}\textup{(d)} has to hold on the other side as well; it goes with the plane, and \cref{lem:dihedral} reads it from the self-duality of the plane and its determinant, which \cref{lem:dictionary} compares. Put $\sigma'=Y_{\tau_\sigma}$, $\epsilon'=Y_{\chi_\epsilon}$ and $\mu'=Y_{\chi_\mu}$. By \cref{lem:dictionary}, $\sigma'$ is irreducible of dimension $2$ with determinant $\epsilon'$, and $\mu'^2=1$, $\mu'\ne1$, $\epsilon'\mu'\ne1$ and $\sigma'^\vee\cong\sigma'\otimes\mu'$, and
\[
V\cong\sigma'\oplus\sigma'^\vee\oplus\epsilon'\oplus\mu'\oplus\epsilon'\mu' .
\]
The bilinear forms $b$ on the space of $\sigma'$ with $b(gx,gy)=\mu'(g)b(x,y)$ form a space of dimension $1$, because $\sigma'\otimes\sigma'\otimes\mu'\cong\sigma'\otimes\sigma'^\vee$ contains the trivial character once. Since $\Lambda^2\sigma'=\epsilon'$ is not $\mu'$, a non-zero such form is symmetric, and it is non-degenerate because $\sigma'$ is irreducible. So the image $\Gamma''$ of $\sigma'$ is a subgroup of the group of similitudes of a quadratic plane, with similitude factor $\mu'=\pm1$, which is not trivial on it, and $\Gamma''$ is not abelian because $\sigma'$ is irreducible of dimension $2$. The other constituents of $V$ are $\sigma'^\vee$, the determinant of $\sigma'$, the similitude factor and their product, so $\Gamma_Y$ is the image of $\Gamma''$ in the representation displayed. By \cref{lem:dihedral}, applied to $\Gamma'$ and to $\Gamma''$, and by \cref{lem:dictionary}, the group $\Gamma''$ is dihedral of order $8$ if and only if $\sigma'\cong\sigma'^\vee$ and $\epsilon'\ne1$, if and only if $\sigma\cong\sigma^\vee$ and $\epsilon\ne1$, and if and only if $\Gamma'$ is dihedral of order $8$. So $\Gamma''$ is not dihedral of order $8$, and $\Gamma_Y$ is in case (d).
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:centralizer}
Let $k$ be $\C$ or $\bar{\Q}_\ell$, let $\Delta$ be a subgroup of $G_2(k)$, and let $V_k$ be the space of $\std$ over $k$. The centralizer of $\Delta$ in $G_2(k)$ is an algebraic group of dimension $\dim(\Lambda^2V_k)^\Delta-\dim V_k^\Delta$. In particular it is finite or not according to the isomorphism class of the representation of $\Delta$ on $V_k$.
\end{lemma}

\begin{proof}
The Lie algebra of the centralizer is the space of vectors fixed by $\Delta$ in the Lie algebra of $G_2$, and $\Lambda^2\std$ is the sum of the adjoint representation and $\std$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:galois}}{the theorem on Galois representations}}\label{ss:proof-galois}
(a) The form $J$ may be split or not. By \cref{prop:infinitesimal}, $\Pi_7$ is $L$-algebraic, so $\rho_{\Pi_7}$ is defined. By \cref{thm:D-transfer}\textup{(b)} its parameter is conjugate to $\std\circ\varphi$ for a continuous homomorphism $\varphi\colon L_F\to G_2(\C)$. By \cref{prop:both-sides}, $\rho_{\Pi_7}$ is conjugate to a homomorphism with values in $\std(G_2(\bar{\Q}_\ell))$, which we write $\std\circ\rho_\pi$. The homomorphism $\rho_\pi\colon\Gamma_F\to G_2(\bar{\Q}_\ell)$ is continuous, because $\std$ is a closed embedding, and it is unramified where $\rho_{\Pi_7}$ is. For almost all $v$ the element $\std(\rho_\pi(\mathrm{Frob}_v))$ has the eigenvalues of $\iota(c(\Pi_{7,v}))=\std(\iota(c(\pi_v)))$. So the semisimple part of $\rho_\pi(\mathrm{Frob}_v)$ and the elements of $\iota(c(\pi_v))$ are semisimple elements of $G_2(\bar{\Q}_\ell)$ with the same characteristic polynomial in $\std$, and they are conjugate by \cref{lem:D-classes}, which holds over $\bar{\Q}_\ell$ by transport along $\iota$.
By \cite[\texttt{Place.Compatibility}]{gln} the Hodge--Tate weights of $\rho_{\Pi_7}$ at $\iota\circ\kappa$, for an embedding $\kappa$ of $F$ in $\C$, are the negatives of the integers of the infinitesimal character of $\Pi_7$ at $\kappa$, which is the image under $\std$ of that of $\pi$ by \cref{prop:infinitesimal}, a multiset stable under negation.

Let $\rho\colon\Gamma_F\to G_2(\bar{\Q}_\ell)$ be a continuous homomorphism such that $\std\circ\rho$ is semisimple and unramified at almost all places, with the semisimple part of $\rho(\mathrm{Frob}_v)$ conjugate to $\iota(c(\pi_v))$ for almost all $v$. Then $\std\circ\rho$ and $\std\circ\rho_\pi$ have the same Frobenius eigenvalues at almost all places, so they are isomorphic. By \cref{prop:D-unique}\textup{(a)}, applied to $\iota^{-1}\circ\rho$ and $\iota^{-1}\circ\rho_\pi$, the homomorphisms $\rho$ and $\rho_\pi$ are conjugate in $G_2(\bar{\Q}_\ell)$.

(b) By \cite[\texttt{Model.AdicReciprocity}]{gln} the representation $\std\circ\rho$ is isomorphic to $\rho_\Pi$ for an $L$-algebraic isobaric sum $\Pi$ of degree $7$. By \cref{prop:both-sides} the parameter of $\Pi$ is conjugate to $\std\circ\varphi$ for a homomorphism $\varphi\colon L_F\to G_2(\C)$, which is continuous because $\std$ is a closed embedding. It is semisimple by \cref{lem:D-closure}\textup{(b)}. By \cref{thm:converse} there is an automorphic representation $\pi$ of $G_2(\A)$ with the classes of $\varphi$. For almost all $v$ the elements of $\std(c(\pi_v))$ have the eigenvalues of $c(\Pi_v)$, and as in (a) the semisimple part of $\rho(\mathrm{Frob}_v)$ is conjugate to $\iota(c(\pi_v))$.

By \cref{lem:dictionary}(b) and (c), the trivial character has the same multiplicity in $\Lambda^2\rho_\Pi$ and in $\Lambda^2\varphi_\Pi$, and the same multiplicity in $\rho_\Pi$ and in $\varphi_\Pi$. By \cref{lem:centralizer} the centralizers of the images of $\rho$ and of $\varphi$ have the same dimension. So $\varphi$ is elliptic if and only if the centralizer of the image of $\rho$ is finite.

Suppose that $\varphi$ is elliptic. Then $\pi$ is cuspidal by \cref{cor:elliptic-cuspidal}, hence discrete. The weak transfer $\Pi_7$ of $\pi$ (\cref{thm:D-transfer}\textup{(a)}) has the Satake classes of $\Pi$ at almost all places, so $\Pi_7=\Pi$, and $\pi$ is $L$-algebraic by \cref{prop:infinitesimal}.

Suppose that $\varphi$ is not elliptic. By \cref{thm:nonelliptic} there are a proper standard parabolic subgroup $P=MU$ and a cuspidal automorphic representation $\sigma$ of $M(\A)$ such that every constituent of $I_P(\sigma)$ is automorphic with the classes of $\varphi$. At an archimedean place $v$ the component at $v$ of a constituent of $I_P(\sigma)$ is a constituent of $I_P(\sigma_v)$, since $I_P(\sigma)$ is a restricted tensor product.
The twist that makes $\sigma$ unitary affects only the split component of the center at infinity. Thus by \cite[Theorem~4(ii)]{Del97} the infinitesimal character of every constituent of the normalized induction $I_P(\sigma_v)$ at a real place is obtained from that of $\sigma_v$ by passing from the orbit of the Weyl group of $M$ to that of the Weyl group of $G_2$. At a complex place this holds in each of the two factors of the complexified Lie algebra, since $\delta_P^{1/2}$ has differential $(\rho_P,\rho_P)$, where $\rho_P$ is half the sum of the roots in $U$. The two Weyl groups preserve the character group of $T$, so a constituent of $I_P(\sigma)$ is $L$-algebraic exactly when $\sigma$ is, and it suffices to show that $\sigma$ is $L$-algebraic. If $P=P_\gamma$, then $\sigma=\tau\circ j_\gamma$ with $\varphi=\hat\jmath_\gamma\circ\varphi_\tau$, as in the proof of \cref{thm:nonelliptic}, in the notation of \cref{ss:fromB-levis}. By \cref{lem:D-gl2} the representation $\varphi_\tau$ is a constituent of $\std\circ\varphi$, so $\tau$ is a summand of $\Pi$, and it is $L$-algebraic by \cref{lem:dictionary}(a). Then $\sigma$ is $L$-algebraic, because $j_\gamma$ identifies the characters of $T$ with those of the diagonal torus of $\GL_2$. If $P=B$, then $\varphi=e_1(\varphi_{\eta_1})e_2(\varphi_{\eta_2})$ and $\sigma=(\eta_1\circ e_1)(\eta_2\circ e_2)$. For a weight $w$ of $\std$ the character $w\circ\varphi=\varphi_{\eta_1}^{\langle w,e_1\rangle}\varphi_{\eta_2}^{\langle w,e_2\rangle}$ is a constituent of $\std\circ\varphi$, so the Hecke character $\eta_1^{\langle w,e_1\rangle}\eta_2^{\langle w,e_2\rangle}$ is $L$-algebraic. The weights of $\std$ span the character group of $\hat T$, of which $e_1$ and $e_2$ are cocharacters forming a basis. So $\eta_1$ and $\eta_2$ are $L$-algebraic, and so is $\sigma$. This proves \cref{thm:galois}.

\subsection{Forms that are compact at a real place}\label{ss:infinitesimal-forms}
At a real place where the form $J$ is compact the Hodge--Tate weights of \cref{thm:galois}\textup{(a)} are given by the highest weight.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:compact-place}
Let $J$ be a form of $G_2$ over $F$ and $\pi'$ an automorphic representation of $J(\A)$. Let $v_0$ be a real place of $F$ at which $J(F_{v_0})$ is compact, and let $a\varpi_1+b\varpi_2$ be the highest weight of $\pi'_{v_0}$, where $\varpi_1$ and $\varpi_2$ are the fundamental weights attached to the short and to the long simple root and $a$, $b$ are non-negative integers. Then the image under $\std$ of the infinitesimal character of $\pi'$ at $v_0$ is
\[
\{0,\ \pm(b+1),\ \pm(a+b+2),\ \pm(a+2b+3)\},
\]
which consists of seven distinct integers.
\end{lemma}

\begin{proof}
The infinitesimal character of $\pi'_{v_0}$ is the orbit of $\lambda+\rho$, where $\lambda$ is the highest weight and $\rho=\varpi_1+\varpi_2$ is the half-sum of the positive roots. The weights of $\std$ are $0$ and the short roots of $G_2(\C)$, which are the coroots of the long roots of $J$ over $\C$. Let $\alpha$ be the short simple root and $\beta$ the long one. The positive long roots are $\beta$, $3\alpha+\beta$ and $3\alpha+2\beta$, with coroots $\beta^\vee$, $\alpha^\vee+\beta^\vee$ and $\alpha^\vee+2\beta^\vee$, and $\lambda+\rho$ takes the value $a+1$ on $\alpha^\vee$ and $b+1$ on $\beta^\vee$.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:compact-weights}
Let $\pi$ be an $L$-algebraic discrete automorphic representation of $J(\A)$, and let $v_0$, $a$ and $b$ be as in \cref{lem:compact-place} for $\pi$. Then the Hodge--Tate weights of $\std\circ\rho_\pi$ at the embedding of $v_0$ are the seven distinct integers $0$, $\pm(b+1)$, $\pm(a+b+2)$ and $\pm(a+2b+3)$. If every archimedean place of $F$ is real and $J$ is compact at each of them, then every automorphic representation of $J(\A)$ is $L$-algebraic.
\end{corollary}

\begin{proof}
The first assertion is \cref{lem:compact-place} with \cref{thm:galois}\textup{(a)}. For the second, the infinitesimal character at each place is integral by \cref{lem:compact-place}, and \cref{prop:infinitesimal} applies.
\end{proof}

\needspace{4\baselineskip}
\begin{remark}\label{rem:kummer}
In the uniqueness of \cref{thm:galois}(a) the condition that $\std\circ\rho$ be semisimple cannot be dropped. For $F=\Q$ and $\pi$ trivial, $\rho_\pi$ is conjugate to $\lambda\circ\varepsilon$, with $\varepsilon$ the $\ell$-adic cyclotomic character and $\lambda$ the cocharacter of $G_2$ on which both simple roots take the value $1$, and twisting it by the Kummer cocycle $z$ of a prime $q\ne\ell$ along the root group of a simple root, $\rho'(g)=\exp(z(g)X)\lambda(\varepsilon(g))$ with $X$ a root vector, gives a homomorphism with the same Frobenius classes that is ramified at $q$.
\end{remark}

\needspace{4\baselineskip}
\begin{remark}\label{rem:levi-galois}\label{thm:levi-galois}
For an $L$-algebraic automorphic representation $\pi$ of $G_2(\A)$ that is not cuspidal, \cite[\texttt{Model.AdicReciprocity}]{gln} gives a continuous homomorphism $\rho_\pi\colon\Gamma_F\to G_2(\bar{\Q}_\ell)$ that is unramified at almost all $v$, with the semisimple part of $\rho_\pi(\mathrm{Frob}_v)$ conjugate to $\iota(c(\pi_v))$. Let $\pi$ be a constituent of $I_P(\sigma)$ as in \cref{ss:fromB-levis}. As in the proof of \cref{thm:galois}(b), $\sigma$ is $L$-algebraic. If $M=M_\gamma$, then $\tau=\sigma\circ j_\gamma^{-1}$ is an $L$-algebraic cuspidal automorphic representation of $\GL_2(\A)$, and $\rho_\pi=\hat\jmath_\gamma\circ\rho_\tau$, with $\rho_\tau$ as in \cite[\texttt{Model.AdicReciprocity}]{gln} and $\hat\jmath_\gamma$ taken over $\bar{\Q}_\ell$. If $M=T$, then $\eta_1$ and $\eta_2$ are $L$-algebraic and $\rho_\pi=e_1(\rho_{\eta_1})e_2(\rho_{\eta_2})$. The image of $\rho_\pi$ lies in the Levi subgroup dual to $M$, and $\std\circ\rho_\pi$ is semisimple, because $\rho_\tau$ is irreducible and a homomorphism into a torus is a sum of characters. So if $\pi$ is discrete, $\rho_\pi$ is conjugate to the homomorphism of \cref{thm:galois}(a).
\end{remark}
\section{Consequences}\label{sec:consequences}

This section reads three things off the homomorphism $\varphi$ of \cref{thm:D-transfer}\textup{(b)}, for a discrete automorphic representation of a form of $G_2$: the temperedness of its components, its $L$-functions, and the distribution of its Satake classes. \Cref{prop:formal} gives the first two, and \cref{prop:equidistribution} is the Sato--Tate statement: it gives the condition, necessary and sufficient, under which the Satake classes are equidistributed in the Sato--Tate group, the closure of the image of $\varphi$.

Throughout this section $J$ is a form of $G_2$ over $F$, split or not, and $\pi$ is a discrete automorphic representation of $J(\A)$. Let $\Pi_7=\isosum_i\tau_i|\det|^{s_i}$ be its weak transfer (\cref{thm:D-transfer}\textup{(a)}), with $\tau_i$ unitary cuspidal and $s_i$ real, let $\varphi_7$ be its parameter, and let $\varphi\colon L_F\to G_2(\C)$ be a homomorphism as in \cref{thm:D-transfer}\textup{(b)}, so that $\std\circ\varphi\cong\varphi_7$. We fix a finite set $S$ of places, containing the archimedean ones, outside which $J$ is split, $\pi$ and the $\tau_i$ are unramified and $c(\Pi_{7,v})=\std(c(\pi_v))$. For an algebraic representation $r$ of $G_2(\C)$ we put
\[
L^S(s,\pi,r)=\prod_{v\notin S}\det\bigl(1-r(c(\pi_v))q_v^{-s}\bigr)^{-1},
\]
a product that converges for $\Re s$ large.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:formal}\label{rem:formal}
\begin{enumerate}
\item \emph{Tempered components.} The following are equivalent: $\pi_v$ is tempered for one finite place $v\notin S$; $\pi_v$ is tempered for every finite place $v\notin S$; the sum $\Pi_7$ is a unitary sum; the image of $\varphi_7$ is relatively compact; the image of $\varphi$ is relatively compact.
\item \emph{The standard $L$-function.} The function $L^S(s,\pi,\std)$ is equal to $L^S(s,\Pi_7)=\prod_iL^S(s+s_i,\tau_i)$. It is meromorphic on $\C$, and its poles lie among the points $1-s_i-\sqrt{-1}\,t_i$ for the indices $i$ with $\tau_i=|\cdot|^{\sqrt{-1}\,t_i}$. Suppose that $\Pi_7$ is a unitary sum. Then the order of the pole of $L^S(s,\pi,\std)$ at $s=1$ is the dimension of the space of vectors fixed by $\varphi(L_F)$ in $\std$, and the function has a pole at $s=1$ exactly when $\varphi$ is conjugate to a homomorphism into the subgroup $\SL_3(\C)$ generated by the long root subgroups.
\item \emph{Other representations of $G_2(\C)$.} Let $r\colon G_2(\C)\to\GL_N(\C)$ be an algebraic representation. There is an isobaric sum $\Pi_r$ of degree $N$ with parameter $r\circ\varphi$ and with $c(\Pi_{r,v})=r(c(\pi_v))$ for almost all $v$. It is determined by $\pi$ and $r$, and for $r=\std$ it is $\Pi_7$. After $S$ is enlarged, $L^S(s,\pi,r)=L^S(s,\Pi_r)$, which extends to a meromorphic function on $\C$. The completed function satisfies $L(s,\Pi_r)=\varepsilon(s,\Pi_r)L(1-s,\Pi_r^\vee)$, and if $\Pi_7$ is a unitary sum, then so is $\Pi_r$. If moreover the image of $\varphi$ is Zariski dense in $G_2(\C)$ and $r$ is the adjoint representation, then $\Pi_r$ is a cuspidal automorphic representation of $\GL_{14}(\A)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For a finite $v\notin S$ the unramified representation $\pi_v$ of the split group $J(F_v)$ is tempered exactly when $c(\pi_v)$ meets a compact subgroup of $G_2(\C)$ \cite[Lemmas~3.1 and~3.2]{ST16}, that is, when the eigenvalues of $\std(c(\pi_v))=c(\Pi_{7,v})$ have absolute value $1$, since the weights of $\std$ span the character group of a maximal torus, and by the Ramanujan property (\cref{sec:hypD}) these eigenvalues have the absolute values $q_v^{-s_i}$. A continuous representation of $L_F$ with relatively compact image is unitary for a suitable inner product, which gives the fourth condition by \cite[\texttt{Param.Bijection}]{gln} and \cref{lem:D-sums}, and $\std$ is a closed embedding.

(b) The equalities hold by the choice of $S$, and the function is meromorphic on $\C$ \cite[Theorem~13.8 and Corollary~13.8]{GJ72}. For a unitary cuspidal $\tau$ the function $L^S(s,\tau)$ is entire unless $\tau$ is a character $|\cdot|^{\sqrt{-1}\,t}$, when it is $\zeta_F^S(s+\sqrt{-1}\,t)$. If $\Pi_7$ is a unitary sum, the order of the pole at $s=1$ is the multiplicity of the trivial character in $\Pi_7$ by \cref{lem:D-poles}\textup{(a)}, which is the dimension of the space of fixed vectors by \cref{lem:D-closure}\textup{(c)}, since $\varphi_7\cong\std\circ\varphi$. The last assertion follows by \cref{prop:sorting} and \cref{lem:stabilizers}(a), the image of $\varphi$ being relatively compact by (a).

(c) The homomorphism $\varphi$ is semisimple, so $r\circ\varphi$ is a semisimple representation, and by \cref{lem:D-sums}\textup{(b)} it is the parameter of an isobaric sum $\Pi_r$ of degree $N$ with $c(\Pi_{r,v})=r(c(\pi_v))$ for almost all $v$. By strong multiplicity one, $\Pi_r$ is determined by $\pi$ and $r$. After $S$ is enlarged, $L^S(s,\pi,r)=L^S(s,\Pi_r)$, and for $\Pi_r=\isosum_j\sigma_j|\det|^{t_j}$, with $L(s,\Pi_r)=\prod_jL(s+t_j,\sigma_j)$ and $\varepsilon(s,\Pi_r)=\prod_j\varepsilon(s+t_j,\sigma_j)$, the functional equation is the product of those of the $\sigma_j$ at $s+t_j$ \cite[Corollary~13.8]{GJ72}, since $\Pi_r^\vee=\isosum_j\sigma_j^\vee|\det|^{-t_j}$. If $\Pi_7$ is a unitary sum, the image of $\varphi$ is relatively compact by (a), and $\Pi_r$ is a unitary sum by \cite[\texttt{Param.Bijection}]{gln}. If the image of $\varphi$ is Zariski dense in $G_2(\C)$ and $r$ is the adjoint representation, then $r\circ\varphi$ is irreducible, because the Lie algebra of $G_2$ is simple.
\end{proof}

In \textup{(b)} the condition that $\Pi_7$ be a unitary sum cannot be dropped. For $F=\Q$, $S=\{\infty\}$ and the trivial representation $\pi$ of $G_2(\A)$, where $\Pi_7=\isosum_{j=-3}^{3}|\cdot|^{j}$ has non-zero exponents, the function $L^S(s,\pi,\std)=\prod_{j=-3}^{3}\zeta(s+j)$ has no pole at $s=1$, because of the zero of $\zeta$ at $-2$, although $\varphi$ fixes a line of $\std$. For split $J$ and cuspidal $\Pi_7$, and under the assumptions of \cite[Section~2]{Pul26}, the sums $\Pi_r$ of \textup{(c)} are in \cite[Corollary~4(1)]{Pul26}.

Under the same assumptions the equidistribution of the Satake classes is \cite[Corollary~4(2)]{Pul26}. The next corollary gives the criterion for it, necessary and sufficient, for every form $J$ and every unitary sum $\Pi_7$. When $\Pi_7$ is a unitary sum the closure of $\varphi(L_F)$ is a compact group, the \emph{Sato--Tate group} $\mathrm{ST}$ of $\pi$, and the corollary concerns the classes of the Frobenius elements in it.

\needspace{4\baselineskip}
\begin{corollary}[The Sato--Tate statement]\label{prop:equidistribution}
Let $\Pi_7$ be a unitary sum, with Sato--Tate group $\mathrm{ST}$, and enlarge $S$ so that $\varphi$ is trivial on inertia at every $v\notin S$.
\begin{enumerate}
\item The conjugacy classes in $\mathrm{ST}$ of the elements $\varphi(\mathrm{Frob}_v)$, for $v\notin S$ ordered by the norm of $v$, are equidistributed for the image of the Haar measure of $\mathrm{ST}$ if and only if there is no continuous character $\chi$ of $\mathrm{ST}$ with $\chi\circ\varphi=\|\cdot\|^{\sqrt{-1}\,t}$ for a real number $t\ne0$, and if and only if $\varphi$ maps the kernel $L_F^1$ of $\|\cdot\|$ onto $\mathrm{ST}$.
\item These conditions hold when $\varphi$ is elliptic. If the image of $\varphi$ is Zariski dense in $G_2(\C)$, then $\varphi$ is elliptic, $\mathrm{ST}$ is a maximal compact subgroup of $G_2(\C)$, and each class $c(\pi_v)$ with $v\notin S$ meets $\mathrm{ST}$ in one conjugacy class of $\mathrm{ST}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Suppose that there is no such $\chi$. By a theorem of Serre \cite[Chapter~I, Appendix, Section~A.2, Theorem~2 and its Corollary]{Ser68}, it suffices that for every non-trivial irreducible continuous representation $\xi$ of $\mathrm{ST}$ the product $\prod_{v\notin S}\det(1-\xi(\varphi(\mathrm{Frob}_v))q_v^{-s})^{-1}$ extends to a holomorphic function without zeros on $\Re s\ge1$. By \cite[\texttt{Param.Bijection}]{gln}, $\xi\circ\varphi$ is the parameter of a unitary cuspidal automorphic representation $\Pi_\xi$, which is not the trivial representation of $\GL_1(\A)$ and, by \cite[\texttt{Param.Characters}]{gln} and the assumption, not a character $|\cdot|^{\sqrt{-1}\,t}$. Let $S_\xi\supset S$ be a finite set outside which $\Pi_\xi$ is unramified and its factors are those of the product. For each real $t$ the twist $\Pi_\xi|\det|^{\sqrt{-1}\,t}$ is not trivial, so $L^{S_\xi}(s,\Pi_\xi)$ is holomorphic and not zero at $1+\sqrt{-1}\,t$ by \cref{lem:D-poles}\textup{(a)}. The product converges absolutely for $\Re s>1$, and its factors at the places of $S_\xi\smallsetminus S$ are holomorphic and without zeros on $\Re s\ge1$, since $\xi$ is unitary. Conversely, for a character $\chi$ with $\chi\circ\varphi=\|\cdot\|^{\sqrt{-1}\,t}$ and $t\ne0$, the integral of $\chi$ over $\mathrm{ST}$ is $0$, while by the prime ideal theorem the mean of $\chi(\varphi(\mathrm{Frob}_v))=q_v^{-\sqrt{-1}\,t}$ over the $v$ with $q_v\le x$ has absolute value tending to $(1+t^2)^{-1/2}$. For the last condition, $L_F^1$ is compact and $L_F/L_F^1\cong\mathbb{R}$ by the item on the group in \cref{sec:hypD}, so $\mathrm{ST}/\varphi(L_F^1)$ is a compact abelian group in which the image of $L_F$ is dense. A character of $\mathrm{ST}$ is trivial on $\varphi(L_F^1)$ exactly when its composite with $\varphi$ is $\|\cdot\|^{\sqrt{-1}\,t}$ for a real $t$, so the non-trivial characters of this group are the characters $\chi$ above.

(b) If $\varphi$ is elliptic, then $\varphi(L_F^1)=\varphi(L_F)$ by the proof of \cref{lem:bounded}. If the image of $\varphi$ is Zariski dense in $G_2(\C)$, then its centralizer is the center of $G_2(\C)$, which is trivial, so $\varphi$ is elliptic. The compact group $\mathrm{ST}$ is Zariski dense, so it is a maximal compact subgroup of $G_2(\C)$. The class $c(\pi_v)$ meets a compact subgroup by \cref{rem:formal}(a), every compact subgroup is conjugate to a subgroup of $\mathrm{ST}$, and two elements of $\mathrm{ST}$ that are conjugate in $G_2(\C)$ are conjugate in $\mathrm{ST}$.
\end{proof}
\section{The exterior cube}\label{sec:cube}

We prove \cref{thm:cube,cor:cube}. A pole of $L^S(s,\Pi_7,\Lambda^3)$ at $s=1$ gives a non-zero alternating tensor of degree three fixed by the image of $\varphi_7$ (\cref{lem:D-poles}\textup{(b)}), and an irreducible subgroup of $\GL_7(\C)$ that fixes one is conjugate into $\std(G_2(\C))\cdot\mu_3$. So the first subsection concerns alternating forms of degree three.

\subsection{Alternating forms of degree three in seven variables}\label{ss:three-forms}
In this subsection $V=\C^7$ is the space of $\std$, as in \cref{ss:sorting}. The group $\GL(V)$ acts on the alternating forms on $V$ by $(g\cdot f)(x_1,\dots,x_p)=f(g^{-1}x_1,\dots,g^{-1}x_p)$. A scalar $\lambda$ acts on $\Lambda^3V^\vee$ by $\lambda^{-3}$, and $\mu_3$ is the group of the scalars $\lambda$ with $\lambda^3=1$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:three-forms}
Let $H$ be a subgroup of $\GL(V)$ that acts irreducibly on $V$ and fixes a non-zero element of $\Lambda^3V^\vee$ or of $\Lambda^3V$. Then there is $g\in\GL(V)$ with $gHg^{-1}\subset\std(G_2(\C))\cdot\mu_3$, and $gHg^{-1}\subset\std(G_2(\C))$ if and only if every element of $H$ has determinant $1$. If $H$ is the image of a continuous irreducible representation $\rho$ of a topological group $\Gamma$, then after a conjugation $\rho=\chi\cdot(\std\circ\varphi)$, with a continuous homomorphism $\varphi\colon\Gamma\to G_2(\C)$ and the continuous character $\chi=\det\rho\colon\Gamma\to\mu_3$.
\end{proposition}

\begin{proof}
Let $H$ fix $f\ne0$ in $\Lambda^3V^\vee$. By a theorem of Cohen and Helminck \cite[Corollary~2.3 and its proof, and Section~3.9]{CH88}, a conjugate of $H$ lies in $G\cdot\mu_3$, where $G\subset\GL(V)$ is a Chevalley group of type $G_2$ acting irreducibly on $V$. Behind \cite[Corollary~2.3]{CH88} is the classification of the non-zero forms into nine orbits \cite[Theorem~2.1 and Table~1]{CH88}: a form $f$ outside the open orbit either has a non-zero kernel $\{x\in V: f(x,\cdot,\cdot)=0\}$, or the vectors $x$ for which the alternating form $f(x,\cdot,\cdot)$ has rank at most $2$ span a proper non-zero subspace of $V$. Both subspaces are preserved by every element of $\GL(V)$ that fixes $f$ \cite[Lemma~2.5(ii)]{CH88}, so a group that fixes $f$ does not act irreducibly. By Weyl's dimension formula $G_2(\C)$ has only one irreducible representation of dimension $7$ up to isomorphism, so $G$ is conjugate to $\std(G_2(\C))$, and a conjugate of $H$ lies in $\std(G_2(\C))\cdot\mu_3$. An element $\lambda\,\std(s)$ of this group has determinant $\lambda^7=\lambda$, which is $1$ exactly when $\lambda=1$. If $H$ fixes a non-zero element of $\Lambda^3V$, the group of the inverse transposes of its elements acts irreducibly on $V^\vee$ and fixes an alternating form of degree three on $V^\vee$. So it is conjugate to a subgroup of $\std(G_2(\C))\cdot\mu_3$, and so is $H$, because $\std$ is self-dual. The map $(s,\lambda)\mapsto\lambda\,\std(s)$ is an injective morphism of algebraic groups from $G_2(\C)\times\mu_3$ to $\GL(V)$, hence an isomorphism onto a closed subgroup, with continuous inverse. Composing $\rho$ with this inverse gives $\varphi$ and $\chi$, and $\det(\lambda\,\std(s))=\lambda$.
\end{proof}

The group $\std(G_2(\C))\cdot\mu_3$ itself acts irreducibly and fixes the form $(a,b,c)\mapsto\langle a\times b,c\rangle$ of \cref{ss:sorting}, so the condition on the determinant separates the two cases.

\subsection{Proof of \texorpdfstring{\cref{thm:cube,cor:cube}}{the theorem on the exterior cube and its corollary}}\label{ss:cube-proof}
Here $S$ is any finite set of places containing the archimedean ones and those at which $\Pi_7$ is ramified. By \cref{lem:D-poles}\textup{(b)} the order of the pole at $s=1$ does not depend on $S$. Let $V$ be the space of $\varphi_7$, which is irreducible and unitary by \cite[\texttt{Param.Bijection}]{gln}.

\emph{From \textup{(a)} to \textup{(b)}.} By \cref{lem:D-poles}\textup{(b)}, $\varphi_7(L_F)$ fixes a non-zero element of $\Lambda^3V$, and \cref{prop:three-forms} gives $\varphi$ and $\chi=\det\varphi_7$.

\emph{From \textup{(b)} to \textup{(c)}.} We have $\det\varphi_7=\chi^7=\chi$, and $\det\varphi_7$ is the parameter of $\omega$. So the parameter of $\omega^3$ is trivial and $\omega^3=1$. The representation $\Pi'=\Pi_7\otimes\omega^{-1}$ is unitary and cuspidal, with parameter $\chi^{-1}\varphi_7=\std\circ\varphi$ by \cite[\texttt{Param.Characters}]{gln} and \cref{lem:D-sums}\textup{(c)}. Since $\std\circ\varphi$ is irreducible, the Zariski closure $H$ of the image of $\varphi$ is reductive (\cref{lem:D-closure}\textup{(b)}), and its centralizer in $G_2(\C)$ acts on $V$ by scalars, so it is trivial. Thus $\varphi$ is elliptic, and by \cref{thm:E1} there is a globally generic cuspidal automorphic representation $\sigma$ of $G_2(\A)$ with the classes of $\varphi$. Then $c(\Pi'_v)=\std(c(\sigma_v))$ for almost all $v$.

\emph{From \textup{(c)} to \textup{(d)}} there is nothing to prove.

\emph{From \textup{(d)} to \textup{(a)}.} We use the argument of \cite[Lemma~4.2.16]{HL23}, stated there for cuspidal $\pi$, and the identity \eqref{eq:L3ED} of \cref{ss:fromB-transfer}, as in the proof of \cite[Lemma~4.2.15]{HL23}. Let $\Pi'=\Pi_7\otimes\omega^{-1}$ be the weak transfer of $\pi$, and let $S'\supset S$ be a finite set outside which $c(\Pi'_v)=\std(c(\pi_v))$. These classes preserve a non-degenerate symmetric bilinear form, so they have the eigenvalues of their inverses, and $\Pi'\cong\Pi'^\vee$ by strong multiplicity one \cite[Theorem~4.4]{JS81}. By \eqref{eq:L3ED}, $L^{S'}(s,\Pi',\Lambda^3)=L^{S'}(s,\Pi')\,L^{S'}(s,\Pi',\Sym^2)$. The first factor is entire and not zero at $s=1$ \cite[Theorem~13.8]{GJ72}, \cite[Proposition~(3.3) and Theorem~(3.7)]{JS81}, and the second has a simple pole at $s=1$, since $\Pi'$ is self-dual of odd degree \cite[Remark~4.2.8]{HL23}. The factors of $L^S(s,\Pi',\Lambda^3)$ at the places of $S'\smallsetminus S$ are inverses of polynomials in $q_v^{-s}$ and have no zeros, so $L^S(s,\Pi',\Lambda^3)$ has a pole at $s=1$. For $v\notin S$ the class $c(\Pi_{7,v})$ is the product of $c(\Pi'_v)$ and a cube root of unity, which acts trivially on the exterior cube. Hence $L^S(s,\Pi_7,\Lambda^3)=L^S(s,\Pi',\Lambda^3)$. This proves \cref{thm:cube}.

\emph{Proof of \cref{cor:cube}\textup{(a)}.} By \cref{lem:D-poles}\textup{(b)} the order of the pole is the dimension of the space of vectors of $\Lambda^3V$ fixed by $\varphi_7(L_F)$. The scalars in $\mu_3$ act trivially on $\Lambda^3V$, so by \textup{(b)} of \cref{thm:cube} and \eqref{eq:L3ED} it is the sum of the dimensions of the spaces of vectors of $V$ and of $\Sym^2V$ fixed by $\varphi(L_F)$. The first is $0$, since $\std\circ\varphi$ is irreducible, and the second is $1$ by Schur's lemma, since $\std\circ\varphi$ is irreducible and preserves a non-degenerate symmetric bilinear form. So the pole is simple. That $\chi$ is the parameter of $\omega$ and that $\sigma$ has the classes of $\varphi$ was shown above.

\emph{Proof of \cref{cor:cube}\textup{(b)}.} If an isobaric sum $\Pi'$ of degree $7$ is the weak transfer of an automorphic representation of $G_2(\A)$, $c(\Pi'_v)$ has determinant $1$ for almost all $v$, so the product of the central characters of its summands is trivial. Thus a unitary cuspidal $\Pi_7$ is the weak transfer of a cuspidal automorphic representation of $G_2(\A)$ if and only if $\omega=1$ and (d) of \cref{thm:cube} holds, and by (c) of the theorem the representation can then be taken globally generic. In the same way $\varphi_7$ is conjugate to a homomorphism into $\std(G_2(\C))$ if and only if $\omega=1$ and (b) of the theorem holds. For $\omega=1$ this gives the two equivalences of the corollary. If $\Pi_7$ is self-dual, then $\omega^2=1$. Each of the conditions of \cref{thm:cube} gives $\omega^3=1$, hence $\omega=1$, and the two equivalences hold for self-dual $\Pi_7$ as well. A self-dual cuspidal automorphic representation $\Pi$ of $\GL_7(\A)$, self-contragredient in the words of \cite[Conjecture~1.0.3]{HL23}, is of this kind, because it is unitary: writing $\Pi=\Pi_u\otimes|\det|^t$ with $\Pi_u$ unitary and $t$ real, an isomorphism $\Pi\cong\Pi^\vee$ forces $t=0$.

\emph{Proof of \cref{cor:cube}\textup{(c)}.} Let $\Pi_7$ be the weak transfer of a cuspidal automorphic representation of $G_2(\A)$. Then $\omega=1$ and $L^S(s,\Pi_7,\Lambda^3)$ has a pole at $s=1$, and $\varphi_7$ is conjugate to $\std\circ\varphi$ by \textup{(b)} of \cref{thm:cube} with $\chi=\det\varphi_7=1$. It preserves a non-degenerate symmetric bilinear form, so $L^S(s,\Pi_7,\Sym^2)$ has a pole at $s=1$ by \cref{lem:D-poles}\textup{(b)}. Conversely suppose that both functions have a pole at $s=1$. Then $\varphi_7$ fixes a non-zero symmetric bilinear form, which is non-degenerate because $\varphi_7$ is irreducible. So $(\det\varphi_7)^2=1$ and $\omega^2=1$. With $\omega^3=1$ this gives $\omega=1$, and $\Pi_7$ is a weak transfer by \cref{thm:cube}(c).

\subsection{Examples for the conditions of \texorpdfstring{\cref{cor:cube}\textup{(b)}}{the corollary on the exterior cube}}\label{ss:cube-examples}
Let $F=\Q$, and let $\pi_\Delta$ be the cuspidal automorphic representation of $\GL_2(\A)$ attached to the cusp form $\Delta=\sum_n\tau(n)q^n$ of weight $12$ and level one, normalized to be unitary. It has trivial central character and is unramified at every prime $p$, where its Satake class is that of $\operatorname{diag}(\alpha_p,\alpha_p^{-1})$ with $\alpha_p+\alpha_p^{-1}=\tau(p)p^{-11/2}$, and $|\alpha_p|=1$ by Deligne's theorem \cite[Th\'eor\`eme~8.2]{Del74}. By the theorem of Newton and Thorne \cite[Theorem~A]{NT21}, applied to the twist of $\pi_\Delta$ by a power of the absolute value that is regular algebraic, there is for every $k\ge1$ a cuspidal automorphic representation $\Sym^k\pi_\Delta$ of $\GL_{k+1}(\A)$, unitary and unramified at every prime, whose Satake class at $p$ is $\Sym^k\operatorname{diag}(\alpha_p,\alpha_p^{-1})$.

\needspace{4\baselineskip}
\begin{remark}\label{rem:isobaric-example}
In \cref{cor:cube}(b) the cuspidality of $\Pi_7$ cannot be dropped. The isobaric sum $Y=1\isosum\Sym^5\pi_\Delta$ of degree $7$ is self-dual, and the product of the central characters of its summands is trivial. As representations of $\SL_2(\C)$ we have $\Lambda^3(1\oplus\Sym^5)\cong\Sym^9\oplus\Sym^8\oplus\Sym^5\oplus\Sym^4\oplus\Sym^3\oplus1$, so $L^S(s,Y,\Lambda^3)=\zeta^S(s)\prod_{k\in\{3,4,5,8,9\}}L^S(s,\Sym^k\pi_\Delta)$ has a simple pole at $s=1$, for $S=\{\infty\}$. But $Y$ is not the weak transfer of an automorphic representation of any form of $G_2$, and this needs no hypothesis. Otherwise \eqref{eq:L3ED} would give $L^{S}(s,Y,\Lambda^3)=L^{S}(s,Y)L^{S}(s,Y,\Sym^2)$ for a finite set $S$. The left side has a simple pole at $s=1$, and the right side a pole of order $2$, because $(1\oplus\Sym^5)\oplus\Sym^2(1\oplus\Sym^5)\cong1\oplus1\oplus\Sym^2\oplus\Sym^5\oplus\Sym^5\oplus\Sym^6\oplus\Sym^{10}$ contains the trivial representation twice. Here the functions $L^S(s,\Sym^k\pi_\Delta)$ with $k\ge1$ are holomorphic and non-zero at $s=1$ \cite[Proposition~(3.3) and Theorem~(3.7)]{JS81}, and since $|\alpha_p|=1$ the orders of the poles do not depend on $S$. In fact $c(Y_p)$ meets $\std(G_2(\C))$ at no prime. Eigenvalues $1,a^{\pm1},b^{\pm1},(ab)^{\pm1}$ would make an odd power of $\alpha_p$ equal to $1$: there are at least three eigenvalues $1$ if one of $a,b,ab$ is $1$, and otherwise $ab$ is an odd and an even power of $\alpha_p$. Then $\alpha_p$ is a root of unity, so $(\alpha_p+\alpha_p^{-1})^2=\tau(p)^2p^{-11}$ is a rational algebraic integer, and $p^6$ divides $\tau(p)$. For $p\ge5$ this gives $\tau(p)=0$ by Deligne's bound $|\tau(p)|\le2p^{11/2}$, since $p^6>2p^{11/2}$; but then $\alpha_p^2=-1$, and no odd power of $\alpha_p$ is $1$. For $p=2$ and $p=3$ the divisibility already fails, since $\tau(2)=-24$ and $\tau(3)=252$.
\end{remark}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:twist-example}
Let $\chi$ be a Dirichlet character modulo $7$ of order exactly $3$, regarded as a Hecke character, let $\Pi_7=\Sym^6\pi_\Delta\otimes\chi$, and let $S=\{\infty,7\}$. Then $\Pi_7$ is a unitary cuspidal automorphic representation of $\GL_7(\A)$ with central character $\chi$, the function $L^S(s,\Pi_7,\Lambda^3)$ has a simple pole at $s=1$, and $\Pi_7$ is not the weak transfer of an automorphic representation of a form of $G_2$ over $\Q$.
\end{proposition}

\begin{proof}
As representations of $\SL_2(\C)$ we have $\Lambda^3\Sym^6\cong\Sym^{12}\oplus\Sym^8\oplus\Sym^6\oplus\Sym^4\oplus1$, where $\Sym^k$ is the symmetric power of the standard representation, since the weights $12$, $10$, $8$, $6$, $4$, $2$, $0$ of $\Lambda^3\Sym^6$ have multiplicities $1$, $1$, $2$, $3$, $4$, $4$, $5$. So
\[
L^S(s,\Sym^6\pi_\Delta,\Lambda^3)=\zeta^S(s)\prod_{k\in\{4,6,8,12\}}L^S(s,\Sym^k\pi_\Delta).
\]
The first factor has a simple pole at $s=1$, and the others are holomorphic and non-zero there \cite[Propositions~(3.3) and~(3.6) and Theorem~(3.7)]{JS81}. The twist by $\chi$ multiplies the Satake class at $p\ne7$ by $\chi(p)$, a cube root of unity, and does not change the exterior cube. The central character of $\Sym^6\pi_\Delta$ is trivial, so that of $\Pi_7$ is $\chi^7=\chi$. The weak transfer of an automorphic representation of a form of $G_2$ has Satake classes that meet $\std(G_2(\C))$, hence of determinant $1$, at almost all primes, while the determinant of $c(\Pi_{7,p})$ is $\chi(p)$, which is not $1$ for infinitely many $p$.
\end{proof}

The representation $\Sym^6\pi_\Delta$ itself is the weak transfer of a globally generic cuspidal automorphic representation of $G_2(\A)$, without \cite{gln}. Indeed $L^S(s,\Sym^6\pi_\Delta,\Lambda^3)$ has a simple pole at $s=1$, by the decomposition of $\Lambda^3\Sym^6$ in the proof of \cref{prop:twist-example}, and the Satake class of $\Sym^6\pi_\Delta$ at $p$ is $\std(\xi(\operatorname{diag}(\alpha_p,\alpha_p^{-1})))$ for a principal homomorphism $\xi\colon\SL_2(\C)\to G_2(\C)$, since $\std\circ\xi\cong\Sym^6$; so \cite[Theorem~1.0.2]{HL23} applies, as does \cite[Corollary~1.2]{Lee26a}.

\part*{The theta lift from \texorpdfstring{$\mathrm{PU}_3$}{PU₃} to \texorpdfstring{$G_2$}{G₂}}

\section{The theta lift: the theorem and the method}\label{sec:theta-open}

Let $K$ be a quadratic extension of $F$. The split group $G_2$ and the quasi-split projective unitary group $\mathrm{PU}_3$ of $K/F$ form a dual pair in the quasi-split adjoint group $\tilde G$ of type $E_6$ attached to $K$, and the minimal representation of $\tilde G(\A)$ gives the theta lift from $\mathrm{PU}_3$ to $G_2$ of Baki\'c, Horawa, Li-Huerta and Sweeting \cite{BHLS24}. This part proves that the lift of a globally generic cuspidal automorphic representation of $\mathrm{PU}_3(\A)$ has a non-zero Whittaker coefficient, and that it consists of cusp forms under a condition at one finite place split in $K$ (\cref{thm:intro-theta}); from this it deduces \cref{thm:theta-classes}. The lift uses the minimal representation as a space of automorphic forms on $\tilde G(\A)$, the residues of an Eisenstein series induced from the Heisenberg parabolic subgroup. For the simply connected group of this type the construction is \cite[Proposition~12.8 and Theorem~12.9]{GS05}, where the proof of \cite[Proposition~12.8]{GS05} for the quasi-split group of type $E_6$ is not included \cite[p.~90]{GS05}. \Cref{sec:residue-E6} computes the residue on the adjoint group $\tilde G$ and proves the properties of it that the lift uses (\cref{lem:GS-quasi-split}). Of the sections before this part, only the notation for $G_2$ of \cref{ss:fromB-levis} and the definition of the lift in \cref{ss:fromB-theta} are used.

\subsection*{The lift}
The group $G'=\mathrm{PU}_3$, the minimal representation $\Omega$ of $\tilde G(\A)$ with its embedding $\vartheta$ in the automorphic forms, the functions $\vartheta(\phi,f)$ and the theta lift $\Theta(\sigma)$ of a cuspidal automorphic representation $\sigma$ of $G'(\A)$ are those of \cref{ss:fromB-theta}, with the realization of $\Omega$ fixed in \cref{ss:hypothesis-C}.

Let $T$, $B$, the simple roots $\alpha$ (short) and $\beta$ (long) and the parabolic subgroups $P_\gamma=M_\gamma U_\gamma$ of $G_2$ be as in \cref{ss:fromB-levis}. We write $N_0$ for the unipotent radical of $B$ and $N_\gamma$ for the root group of a root $\gamma$.

For $K=F\times F$, with $\PGL_3$ in place of $\mathrm{PU}_3$ in the split group of type $E_6$, the lift is that of Gan and Savin. They prove that the lift of a cuspidal automorphic representation of $\PGL_3(\A)$ consists of cusp forms and has a non-zero projection to the globally generic cusp forms \cite[Theorem~5.1]{GS03}, and they determine it at the unramified places \cite[Corollary~12]{GS04}. For $K$ a field the lift is that of Baki\'c, Horawa, Li-Huerta and Sweeting \cite{BHLS24}, up to replacing a representation by its contragredient, and they apply it to the packets of Howe and Piatetski-Shapiro. They unfold the Fourier coefficients of the lift along $N_0$, for the characters of $N_0$ that are trivial on $N_\alpha$, and find that these coefficients vanish \cite[Proposition~5.13]{BHLS24}. From this they deduce that $\Theta(\sigma)$ consists of cusp forms as soon as its constant term along the unipotent radical of one maximal parabolic subgroup vanishes \cite[Theorem~5.8]{BHLS24}, and they prove the vanishing under a condition on the Satake classes of $\sigma$ at infinitely many places that split in $K$ \cite[Proposition~5.7]{BHLS24}.

A character of $[N_0]$ is \emph{generic} if it is non-trivial on the root groups of both simple roots; globally generic representations of $G'(\A)$ are defined in \cref{ss:fromB-theta}.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:intro-theta}
Let $K$ be a quadratic extension of $F$ and let $\sigma$ be a globally generic cuspidal automorphic representation of $G'(\A)=\mathrm{PU}_3(\A)$.
\begin{enumerate}
\item Some function in $\Theta(\sigma)$ has a non-zero Whittaker coefficient, that is, a non-zero Fourier coefficient along $N_0$ for a generic character of $[N_0]$, and there is such a function for every generic character.
\item If there is a finite place $v$ of $F$, split in $K$, at which the Langlands parameter of $\sigma_v$, a representation of $\PGL_3(F_v)$ through either place of $K$ above $v$, does not contain the trivial character, then $\Theta(\sigma)$ consists of cusp forms. This holds in particular if $\sigma_v$ is supercuspidal, or unramified with $1$ not an eigenvalue of its Satake class.
\end{enumerate}
\end{theorem}

For part (a) we follow Gan and Savin's proof of the same statement for $\PGL_3$ \cite[Section~7]{GS03}: we keep the character on $N_\alpha$ and unfold the Fourier coefficient of $\vartheta(\phi,f)$, as Gan and Savin do for $\PGL_3$ \cite[(7.1)--(7.3)]{GS03} and after \cite[Proposition~5.13 and Lemma~5.14]{BHLS24}, into the integral of a Whittaker function of $\sigma$ against a Fourier coefficient of $\vartheta(\phi)$ along the unipotent radical $\tilde N$ of the Heisenberg parabolic subgroup of $\tilde G$ (\cref{prop:unfold}). The product of the two functions is integrable and can be made non-zero at the identity. Translating $\phi$ by $\tilde N(\A)$ turns the integral into the Fourier transform of a finite measure on the vector space $\tilde X(\A)$ of \cref{ss:theta-inputs}: the image, under the map $g\mapsto g^{-1}X_0$, which is injective, of the measure with density this product on the quotient of $G'(\A)$ by the stabilizer of a point $X_0$ of the minimal orbit. A non-zero finite measure has a non-zero Fourier transform, so some translate has a non-zero coefficient (\cref{ss:whittaker}). For $\PGL_3$ this is the argument of \cite[Section~7]{GS03}, except at the last step: Gan and Savin convolve with a Schwartz function on a subgroup of this unipotent radical, chosen at a finite set of places \cite[(7.4)--(7.13) and Remark~7.1]{GS03}, where we use the non-vanishing of the Fourier transform of a finite measure.

Part (b) asks for the condition at one finite place split in $K$, where \cite[Proposition~5.7]{BHLS24} asks for another, a Satake eigenvalue of $\sigma_v$ of absolute value at least $q_v^{1/2}$, at infinitely many split places where $\sigma_v$ is unramified. By \cref{prop:cusp-criterion}, after \cite[Theorem~5.8]{BHLS24}, it is enough that the constant term of $\Theta(\sigma)$ along the unipotent radical of the maximal parabolic subgroup $P_\alpha$ vanishes. At each finite place this constant term factors through the coinvariants of $\sigma_v$ against a Jacquet module of the minimal representation, and at the place $v$ of (b) these coinvariants are zero, by the theta correspondence for the pair $(\GL_2,\GL_3)$ \cite[Th\'eor\`eme~1(2)]{Min08} (\cref{prop:cusp-criterion} with \cref{lem:local-split}). The steps are those of \cite[Proposition~5.7 and Theorem~5.8]{BHLS24}, and \cref{ss:constant} gives the proof. In \cite[Proposition~5.7]{BHLS24} the contradiction is between the Satake classes of $\sigma_v$ and those of an irreducible constituent of this constant term, a cuspidal automorphic representation of $M_\alpha(\A)\cong\GL_2(\A)$ not known in advance, so $v$ must be a place where that constituent is unramified, and the infinitely many places provide one; here the local lift $\Theta_v(\sigma_v)$ of \cref{lem:factor} is itself zero, so no constituent enters and one place suffices. Part (b) leaves aside the representations $\sigma$ whose Langlands parameter contains the trivial character at every finite place split in $K$.

\subsection*{The classes of the lift}
By (a) with (b), the closure of $\Theta(\sigma)$ in the space of cusp forms contains a globally generic cuspidal automorphic representation $\pi$ of $G_2(\A)$ such that $\pi_v\otimes\sigma_v^\vee$ is a quotient of $\Omega_v$ at every finite place $v$ (\cref{prop:summand}), and the minimal representation determines $\pi_v$ from $\sigma_v$ at the unramified places (\cref{lem:unramified}). This gives \cref{thm:theta-classes}.

\subsection*{The minimal representation}
\cite[Section~2.8]{BHLS24} states an automorphic realization of $\Omega$, citing \cite[Section~14.3]{GS22}. With $\chi_K$ the quadratic character of $F^\times\backslash\A^\times$ attached to $K$, it is a residue of the Eisenstein series on $\tilde G(\A)$ induced from the character of the Heisenberg parabolic subgroup given by $\chi_K$ (\cref{ss:quasi-split-residue}). We take the residues of the sections in the space $I'(s)$ of \cref{ss:quasi-split-residue}, spanned by the translates of the sections that are spherical at the complex places of $F$, for the reason given at the head of \cref{sec:residue-E6}. These residues form a direct sum of irreducible representations, each with the component $\Omega_v$ at every finite place $v$ (\cref{lem:GS-quasi-split}), and $\Omega$ is the space of the smooth vectors of one of them. \Cref{thm:intro-theta} holds for every such choice and over every number field, since its proof uses the embedding only through the properties \textup{(M1)} to \textup{(M5)} of \cref{ss:hypothesis-C}, which every choice has. \Cref{lem:GS-quasi-split} states what the theorem needs from the residue: the pole is at most simple, the residues are square integrable and not all zero, their local components at the finite places are the minimal representations of \cite[Section~8.1]{GS22}, their smooth vectors have uniform moderate growth, and the stabilizer of a point of the minimal orbit acts by a character on the corresponding space of coinvariants.

\subsection*{The plan of this part}
\Cref{sec:theta-inputs} fixes the groups, states the realization of the minimal representation (\cref{lem:GS-quasi-split}) and lists the five properties of the minimal representation that are used. \Cref{sec:unitary} proves \cref{thm:intro-theta,thm:theta-classes}, and \cref{sec:residue-E6} proves \cref{lem:GS-quasi-split}.
\section{The dual pair in type \texorpdfstring{$E_6$}{E₆} and its minimal representation}\label{sec:theta-inputs}

\subsection{The groups}\label{ss:theta-inputs}
Let $K$ be a quadratic field extension of $F$. Let $W$ be a free $K$-module of rank $3$ with a non-degenerate Hermitian form that has an isotropic vector, and let $\mathfrak{J}$ be the $F$-space of self-adjoint $K$-linear endomorphisms of $W$. It is a Jordan algebra for $x\circ y=\tfrac12(xy+yx)$, with trace $T_{\mathfrak{J}}$, norm $N_{\mathfrak{J}}=\det$, and adjoint $x^\#=x^2-T_{\mathfrak{J}}(x)x+S(x)$, where $S(x)=\tfrac12(T_{\mathfrak{J}}(x)^2-T_{\mathfrak{J}}(x^2))$. We have $T_{\mathfrak{J}}(x^\#)=S(x)$, $x\circ x^\#=N_{\mathfrak{J}}(x)$, $(x^\#)^\#=N_{\mathfrak{J}}(x)x$, and $x^3-T_{\mathfrak{J}}(x)x^2+S(x)x-N_{\mathfrak{J}}(x)=0$. The projective unitary group $G'$ of $W$ acts on $\mathfrak{J}$ by conjugation. It is the quasi-split group $\mathrm{PU}_3$ of $K/F$. At a place $v$ of $F$ split in $K$ we have $K\otimes_FF_v=F_v\times F_v$, $W\otimes_FF_v=W_1\oplus W_1^*$ for an $F_v$-space $W_1$ of dimension $3$, $\mathfrak{J}(F_v)$ is the algebra of endomorphisms of $W_1$, $G'(F_v)=\PGL_3(F_v)$, and $\tilde G$ is split over $F_v$.

We use the groups of \cite[Sections~2.1--2.6]{BHLS24}, with $G_2\times G'\subset\tilde G$ and the notation for $G_2$ of \cref{sec:theta-open}. Then $M_\alpha\cong\GL_2$ contains $N_\alpha$, $N_0=U_\alpha N_\alpha=U_\beta N_\beta$, the group $U_\alpha$ is a Heisenberg group with center $Z=N_{3\alpha+2\beta}$, and the roots of $U_\alpha/Z$ are $\beta$, $\alpha+\beta$, $2\alpha+\beta$ and $3\alpha+\beta$. Let $\lambda$ be the coroot of $3\alpha+2\beta$. Its image is the center of $M_\alpha$. Let $\tilde P=\tilde M\tilde N$ be the parabolic subgroup of $\tilde G$ attached to $\lambda$, so that $\tilde M$ is the centralizer of $\lambda$ and the Lie algebra of $\tilde N$ is the sum of the spaces of positive weight. Then $\tilde P\cap G_2=P_\alpha$, the group $\tilde N$ is a Heisenberg group with center $Z$, and $M_\alpha\times G'\subset\tilde M$. The dual of the vector group $\tilde N/Z$ is identified with $\tilde X=F\oplus \mathfrak{J}\oplus \mathfrak{J}\oplus F$, on which $G'$ acts through $\mathfrak{J}$. We fix a non-trivial character $\psi$ of $F\backslash\A$, and give $[D]$ the invariant measure of total mass $1$ when $D$ is unipotent. For $X\in\tilde X(F)$ we write $\psi_X$ for the corresponding character of $\tilde N(\A)$, trivial on $\tilde N(F)Z(\A)$. For $m\in\tilde M(F)$ we have $\psi_{mX}(\tilde n)=\psi_X(m^{-1}\tilde nm)$. Let $O_{\min}\subset\tilde X$ be the minimal non-zero orbit of $\tilde M$.

\subsection{The residue of the Eisenstein series for a quadratic field}\label{ss:quasi-split-residue}
Let $\chi_K$ be the quadratic character of $F^\times\backslash\A^\times$ attached to $K$. The minimal representation of $\tilde G(\A)$ is the residue at $s=\tfrac{7}{22}$ of the Eisenstein series induced from the character $\chi_K\circ\varkappa$ of the Heisenberg parabolic subgroup $\tilde P$, where $\varkappa$ is the character by which $\tilde M$ acts on $Z$, so that $\delta_{\tilde P}=|\varkappa|^{11}$.

Let $\mathcal{K}=\prod_v\mathcal{K}_v$ be a maximal compact subgroup of $\tilde G(\A)$ in good position with respect to a Borel subgroup of $\tilde G$ contained in $\tilde P$. For $s\in\C$ let $I(s)=\bigotimes'_vI_v(s)$ be the representation of $\tilde G(\A)$ induced with normalization from the character $(\chi_K\circ\varkappa)\,|\varkappa|^{11s}$ of $\tilde P(\A)$, on right $\mathcal{K}$-finite functions. A \emph{flat section} is a family $f=(f_s)$ with $f_s\in I(s)$ whose restriction to $\mathcal{K}$ does not depend on $s$. For a flat section $f$ let
\[
E(s,f)(g)=\sum_{\gamma\in\tilde P(F)\backslash\tilde G(F)}f_s(\gamma g),
\]
which converges for $\Re s$ large. Let $I'(s)\subset I(s)$ be the span of the translates, under $\tilde G(\A_f)$ and under the Lie algebra and the maximal compact subgroup at the archimedean places, of the flat sections that are fixed by $\mathcal{K}_v$ at the complex places $v$ of $F$; so $I'(s)=I(s)$ if $F$ has no complex place. We call an archimedean place $v$ \emph{split} if $K\otimes_FF_v$ is not a field, that is, if $\tilde G$ is split over $F_v$.

\needspace{6\baselineskip}
\begin{proposition}\label{lem:GS-quasi-split}
Let $K$ be a quadratic field extension of $F$, and let $I(s)$, $I'(s)$ and $E(s,f)$ be as above.
\begin{enumerate}
\item For every $f$ in $I'(s)$ the function $E(s,f)$ extends meromorphically in $s$ and has at most a simple pole at $s=\tfrac{7}{22}$. For some flat section $f=\otimes_vf_v$ the residue is not zero, and $f_v$ can be taken fixed by $\mathcal{K}_v$ at the split archimedean places, where $\chi_{K,v}$ is trivial, and at almost all finite places; in particular $f$ can be taken in $I'(s)$, since the complex places are split.
\item For every $f$ in $I'(s)$ the residue $\mathcal{R}(f)$ of $E(s,f)$ at $s=\tfrac{7}{22}$ is square integrable on $[\tilde G]$.
\item The space of the residues $\mathcal{R}(f)$, $f\in I'(s)$, is a direct sum of irreducible representations of $\tilde G(\A_f)$ and of the Lie algebra and the maximal compact subgroup at the archimedean places. Let $\pi\cong\bigotimes'_v\pi_v$ be one of them. For finite $v$ the representation $I_v(\tfrac{7}{22})$ has a unique irreducible quotient $\Omega_v$, and $\pi_v\cong\Omega_v$; moreover $\Omega_v$ is isomorphic to the unique irreducible subrepresentation of $I_v(-\tfrac{7}{22})$, which is the representation of \cite[Section~8.1]{GS22}, and its pull-back to the group of $F_v$-points of the simply connected covering group of $\tilde G$ is irreducible and minimal in the sense of \cite[Definition~3.6]{GS05}. For archimedean $v$ the representation $\pi_v$ is minimal in the sense of \cite[Definition~4.6]{GS05}. The smooth vectors of the closure of $\pi$ in $L^2([\tilde G])$ are smooth functions of uniform moderate growth.
\item Let $v$ be finite and $X\in O_{\min}(F_v)$. The space of coinvariants of $\Omega_v$ for $\tilde N(F_v)$ and $\psi_X$ has dimension $1$, and the stabilizer of $X$ in $\tilde M(F_v)$ acts on it by $\mu\circ\varkappa$ for a character $\mu$ of $F_v^\times$.
\end{enumerate}
\end{proposition}

\subsection{The minimal representation and the unitary group}\label{ss:hypothesis-C}
We fix an irreducible summand $\pi$ of the space of residues (we do not determine whether this space is irreducible, and all that follows holds for each summand), as in \cref{lem:GS-quasi-split}(c): then $\Omega$ is the space of the smooth vectors of the closure of $\pi$ in $L^2([\tilde G])$, which is stable under the translations by $\tilde N(\A)$ used in the proof of \cref{thm:intro-theta}\textup{(a)}, the embedding $\vartheta$ is its inclusion in the space of smooth functions of uniform moderate growth on $[\tilde G]$, and $\Omega_v$ for finite $v$ is the representation of \cref{lem:GS-quasi-split}(c). We order the four coordinates of $\tilde X$ as in the proof of \cite[Proposition~5.13]{BHLS24}, so that the first is dual to $N_\beta$. The lift uses the following five properties of $\Omega$ and $\vartheta$; their sources are given after the list.
\begin{enumerate}
\item[(M1)] For every place $v$ the representation $\Omega_v$ of $\tilde G(F_v)$ is irreducible and smooth, and unramified for almost all $v$, and $\vartheta$ is a $\tilde G(\A)$-equivariant embedding of $\Omega$ into the space of smooth functions of uniform moderate growth on $\tilde G(F)\backslash\tilde G(\A)$.
\item[(M2)] Let $v$ be finite and $X\in\tilde X(F_v)$. The space of coinvariants of $\Omega_v$ for $\tilde N(F_v)$ and $\psi_X$ has dimension $1$ if $X\in O_{\min}(F_v)$, and is zero if $X\ne0$ and $X\notin O_{\min}(F_v)$. In the first case, the stabilizer of $X$ in $\tilde M(F_v)$ acts on it by a character of the form $\mu\circ\varkappa$, with $\mu$ a character of $F_v^\times$.
\item[(M3)] An element $X=(a,x,y,d)\ne0$ lies in $O_{\min}$ exactly when $x^\#=ay$, $y^\#=dx$ and $l(x)\circ l^*(y)=ad$ for every linear automorphism $l$ of $\mathfrak{J}$ that preserves $N_{\mathfrak{J}}$, where $l^*$ is the inverse of the transpose of $l$ for the trace form. The restriction of $\psi_X$ to $U_\alpha(\A)$ depends only on $p(X)=(a,T_{\mathfrak{J}}(x),T_{\mathfrak{J}}(y),d)$, whose coordinates give its restrictions to the root groups of $\beta$, $\alpha+\beta$, $2\alpha+\beta$ and $3\alpha+\beta$.
\item[(M4)] For $\phi\in\Omega$ let $\vartheta_X(\phi)(h)=\int_{[\tilde N]}\vartheta(\phi)(\tilde nh)\psi_X(\tilde n)^{-1}\,d\tilde n$, and let $\vartheta(\phi)_Z$ and $\vartheta(\phi)_{\tilde N}$ be the constant terms of $\vartheta(\phi)$ along $Z$ and $\tilde N$. Then $\vartheta(\phi)_Z=\vartheta(\phi)_{\tilde N}+\sum_{X\in O_{\min}(F)}\vartheta_X(\phi)$.
\item[(M5)] Let $v$ be finite. As a representation of $\tilde M(F_v)$, the space of $\tilde N(F_v)$-coinvariants of $\Omega_v$ is the sum of a character $\mu_1\circ\varkappa$ and of $\Omega_{\tilde M,v}\otimes(\mu_2\circ\varkappa)$, with $\mu_i$ as in (M2) and $\Omega_{\tilde M,v}$ the minimal representation of $\tilde M(F_v)$.
\end{enumerate}

\emph{Sources.} Property (M1) is in the paragraph before the list. The others are at the following places.
\begin{center}\small
\begin{tabular}{@{}lp{0.66\textwidth}@{}}
(M2), the dimensions & \cite[Sections~8.1 and~8.2]{GS22}\\
(M2), the character & \cref{lem:GS-quasi-split}(d)\\
(M3), the equations & \cite[Proposition~2.2]{BHLS24}, \cite[Proposition~8.1]{GS22}\\
(M3), the statement on $p(X)$ & \cite[Lemma~2.3]{BHLS24}, after \cite[(4.7)]{GS03}\\
(M4) & \cite[Proposition~2.6]{BHLS24}, \cite[Section~14.3]{GS22}\\
(M5) & \cite[Proposition~5.4(1)]{BHLS24}, \cite[Section~8.4]{GS22}; at the places split in $K$, also \cite[Theorem~6.1(2)]{MS97}
\end{tabular}
\end{center}
For the statement on $p(X)$, the two short root spaces of $U_\alpha$ are the scalar lines in the two copies of $\mathfrak{J}$ \cite[Sections~6.1--6.4]{GS22}, and pairing $x$ and $y$ with $u1_{\mathfrak{J}}$ gives $uT_{\mathfrak{J}}(x)$ and $uT_{\mathfrak{J}}(y)$. In \cite{GS22} and \cite{MS97} the unipotent radical is the opposite one, which we identify with $\tilde N$.

For the map from the unitary group of $W$ to $G'$ and the cuspidal automorphic representations of the two groups we use \cite[Lemma~3.1]{BHLS24}, as recalled in \cref{ss:E4}.
\section{The theta lift from \texorpdfstring{$\mathrm{PU}_3$}{PU₃}}\label{sec:unitary}

This section proves \cref{thm:intro-theta,thm:theta-classes}. Here $K$ is a quadratic extension of $F$ and $G'=\mathrm{PU}_3$ is the group of \cref{ss:theta-inputs}. It follows the work of Baki{\'c}, Horawa, Li-Huerta and Sweeting \cite{BHLS24} and, for the unfolding, Gan and Savin's proof for $\PGL_3$ \cite[Sections~6 and~7]{GS03}. The character on $N_\alpha$, \cref{lem:nilpotent}\textup{(a)} and~\textup{(c)}, the proof of \cref{thm:intro-theta}\textup{(a)}, and \cref{lem:local-split,lem:unramified} at the places of the lift are what this section adds.

\subsection{The minimal representation}\label{ss:minimal-E6}
The notation is that of \cref{sec:theta-inputs}. The first lemma is used in \cref{lem:local-split}, at the places of $F$ that split in $K$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:M5-split}
Let $v$ be a finite place with $K_v=F_v\times F_v$, so that $G'(F_v)=\PGL_3(F_v)$. The restriction of $\Omega_{\tilde M,v}\otimes(\mu_2\circ\varkappa)$ to $\GL_2(F_v)\times\GL_3(F_v)$, mapped to $M_\alpha(F_v)\times G'(F_v)\subset\tilde M(F_v)$, is a quotient of the representation $(m,g')\mapsto|\det m|^{s_0}\,\omega_{2,3}({}^tm^{-1},g')$, where $s_0$ is a real number, and $\omega_{2,3}$ is the Weil representation of the pair $(\GL_2,\GL_3)$ on the Schwartz space of the matrices of size $2\times3$, in the normalization of \cite{Min08}.
\end{lemma}

\begin{proof}
Let $\omega_{1,6}$ be the Weil representation of $\GL_1(F_v)\times\GL_6(F_v)$ on the Schwartz space of $F_v^6$, in the normalization of \cite[(1.4)]{Min08}. In it an element $z$ of $\GL_1(F_v)$ and the scalar matrix $z^{-1}$ of $\GL_6(F_v)$ act by the same operator. So the largest quotient of $\omega_{1,6}$ on which $\GL_1(F_v)$ acts trivially, the lift of the trivial character, is a representation of $\GL_6(F_v)$ on which the center acts trivially, and it has as a quotient the minimal representation $\Pi(\PGL_6)$ of $\PGL_6(F_v)$ \cite[Proposition~6 and the remark in the proof of Lemma~16]{GS04}. The group $\GL_2\times\GL_3$ maps to $\GL_6$ by the tensor product $m\otimes g'$, as in the proof of \cite[Proposition~5.7]{BHLS24}. Identify $F_v^6$ with the space of matrices $X$ of size $2\times3$. By \cite[(1.4)]{Min08} the action of $m\otimes g'$ in $\omega_{1,6}$ is $\Phi\mapsto|\det m|^{3/2}|\det g'|\,\Phi({}^tmXg')$, since $\det(m\otimes g')=(\det m)^3(\det g')^2$, and by the same formula this is $\omega_{2,3}({}^tm^{-1},g')$. So the pull-back of $\Pi(\PGL_6)$ to $\GL_2(F_v)\times\GL_3(F_v)$ is a quotient of $(m,g')\mapsto\omega_{2,3}({}^tm^{-1},g')$. Finally the group $\tilde M$ maps onto $\PGL_6$, compatibly with $m\otimes g'$, and $\Omega_{\tilde M,v}\otimes(\mu_2\circ\varkappa)$ is the pull-back of $\Pi(\PGL_6)$ multiplied by a real power of the absolute value of an algebraic character of $\tilde M$ \cite[Theorems~6.1(2) and~7.6(3)]{MS97}, read as in (M5). The algebraic characters of $\tilde M$ are trivial on $G'$, so on $M_\alpha(F_v)\times G'(F_v)$ it is a real power $|\det m|^{s_0}$.
\end{proof}

The integral that defines the function $\vartheta(\phi,f)$ of \cref{ss:fromB-theta} converges because $\vartheta(\phi)$ has moderate growth and $f$ is rapidly decreasing, and $\vartheta(\phi,f)$ is smooth of uniform moderate growth on $G_2(F)\backslash G_2(\A)$. The lift of \cite[Definition~2.8]{BHLS24} is defined with $\bar f$ in place of $f$, and is $\Theta(\sigma^\vee)$ in our notation. Everything below applies to $\sigma$ and to $\sigma^\vee$ alike.

\needspace{6\baselineskip}
\subsection{Fourier coefficients of the minimal representation}\label{ss:coefficients}

\begin{lemma}[{after \cite[Lemma~2.7]{BHLS24}}]\label{lem:stab}
Let $X\in O_{\min}(F)$ and let $R$ be an algebraic subgroup of the stabilizer of $X$ in $\tilde M$, defined over $F$, on which every algebraic character of $\tilde M$ is trivial and such that $R(F)$ is dense in $R(F\otimes\mathbb{R})$. Then $\vartheta_X(\phi)(rh)=\vartheta_X(\phi)(h)$ for all $\phi\in\Omega$, $r\in R(\A)$ and $h\in\tilde G(\A)$.
\end{lemma}

\begin{proof}
The argument is that of \cite[Lemma~2.7]{BHLS24}, where $R$ is the stabilizer of $X$ in $G'$. Since $\vartheta_X(\phi)(rh)=\vartheta_X(h\phi)(r)$, it is enough to treat $h=1$. Let $\ell(\phi)=\vartheta_X(\phi)(1)$. For a finite place $v$, fix the components outside $v$ of a pure tensor; then $\ell$, as a linear form on $\Omega_v$, factors through the coinvariants of (M2), on which $R(F_v)$ acts trivially. So $\ell(r\phi)=\ell(\phi)$ for $r$ in the group $R(\A_f)$ of finite adelic points. For $\gamma\in R(F)$ the change of variable $\tilde n\mapsto\gamma\tilde n\gamma^{-1}$ gives $\vartheta_X(\phi)(\gamma h)=\vartheta_X(\phi)(h)$, because $\gamma$ fixes $X$. Hence the function $r\mapsto\ell(r\phi)$ on $R(F\otimes\mathbb{R})$ is continuous and invariant under left translation by $R(F)$, so it is constant. The three invariances together give the lemma.
\end{proof}

The hypotheses on $R$ hold for unipotent groups and for $G'$ itself. For $G'$ the density follows from the Cayley transform and \cite[Lemma~3.1]{BHLS24}.

Let $\mathbf{h}$ be a height on $\tilde G(\A)$. The following bound, against the rapid decrease of cusp forms on a Siegel set, justifies the exchanges of sums and integrals in this section.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:bound}
Let $\phi\in\Omega$, let $\mathfrak S$ be a Siegel set of $G'(\A)$ and $C$ a compact subset of $\tilde G(\A)$. There are constants $c$ and $B$ such that
\[
\sum_{X\in\tilde X(F)}|\vartheta_X(\phi)(kg')|\le c\,\mathbf{h}(g')^{B}\qquad(k\in C,\ g'\in\mathfrak S).
\]
\end{lemma}

\begin{proof}
For $h\in\tilde G(\A)$ the function $\tilde n\mapsto\vartheta(\phi)_Z(\tilde nh)$ is a smooth function on the compact abelian group $[\tilde N/Z]$, and the $\vartheta_X(\phi)(h)$ are its Fourier coefficients. The finite components of the elements $h=kg'$ lie in a compact set, so there is an open compact subgroup of the finite adelic points of $\tilde N$ under which all these functions are invariant. Their non-zero Fourier coefficients are therefore indexed by a lattice $\Lambda$ in $\tilde X(F\otimes\mathbb{R})$ that does not depend on $h$. A derivative of this function along an element $Y$ of the Lie algebra of $\tilde N(F\otimes\mathbb{R})$ is the function attached to $h$ and to the derivative of $\phi$ along $\Ad(h^{-1})Y$, whose coordinates in a fixed basis are bounded by a power of $\mathbf{h}(h)$. Each $\vartheta(\phi')$ has moderate growth, so for every $j$ we get $|\vartheta_X(\phi)(h)|\le c\,\mathbf{h}(h)^{B}(1+|X|^2)^{-j}$ for a Euclidean norm $|\cdot|$, with $c$ and $B$ depending on $j$, and for $2j$ larger than the real dimension of $\tilde X(F\otimes\mathbb{R})$ the sum over $\Lambda$ converges.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:rank-one}
\begin{enumerate}
\item The set $O_{\min}(F)$ is one orbit of $\tilde M(F)$.
\item For every non-zero $\phi\in\Omega$ there is $X\in O_{\min}(F)$ such that $\vartheta_X(\phi)$ is not identically zero. For every $X\in O_{\min}(F)$ there is $\phi\in\Omega$ with $\vartheta_X(\phi)(1)\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The lines through the points of $O_{\min}$ form a projective homogeneous space $\tilde M/P_0$, where $P_0$ is the parabolic subgroup that stabilizes the line through $X_1=(1,0,0,0)$. The points of $\tilde M/P_0$ over $F$ form one orbit of $\tilde M(F)$ \cite[Th\'eor\`eme~4.13]{BT65}. So every $X\in O_{\min}(F)$ is $mcX_1$ with $m\in\tilde M(F)$ and $c\in F^\times$. The torus $T$ acts on the first coordinate by the character $-\beta$, which takes every value in $F^\times$ on $T(F)$.

(b) The long roots of $G_2$ are the roots of a subgroup $\SL_3\subset G_2$ in which $N_\beta$, $N_{3\alpha+\beta}$ and $Z$ are the root groups of the entries $(1,2)$, $(2,3)$ and $(1,3)$, and $\lambda(t)=\operatorname{diag}(t,1,t^{-1})$. The group $A=N_\beta Z$ is abelian, and the subgroup $\SL_2$ of the entries with indices $2$ and $3$ normalizes it and acts on it by its standard representation. Let $f=\vartheta(\phi)$ and suppose that $\vartheta_X(\phi)=0$ for all $X\in O_{\min}(F)$. Let $\chi$ be a character of $[A]$ that is trivial on $Z$ and not on $N_\beta$. By (M4) and (M3), the coefficient $\int_{[A]}f(ag)\chi(a)^{-1}da$ is the sum of the $\vartheta_X(\phi)(g)$ over the $X\in O_{\min}(F)$ whose first coordinate is the one given by $\chi$, the term $\vartheta(\phi)_{\tilde N}$ being invariant under $N_\beta(\A)$. So it vanishes. Every non-trivial character of $[A]$ is conjugate to such a $\chi$ under $\SL_2(F)$, and $f$ is invariant under $\SL_2(F)$ on the left, so all the non-trivial Fourier coefficients of $f$ along $A$ vanish, and $f$ is invariant under $A(\A)$ on the left. Then $f=\vartheta(\phi)_Z=\vartheta(\phi)_{\tilde N}$ by (M4), so $f$ is left invariant under $\tilde N(\A)$. Let $n_0\in\SL_3(F)$ be the antidiagonal matrix with entries $1,1,-1$. It conjugates $\lambda$ to $\lambda^{-1}$ and $\tilde N$ to the opposite group $\tilde N^-$, so $f$ is also left invariant under $\tilde N^-(\A)$.

Let $v$ be a finite place and $H_v$ the subgroup of $\tilde G(F_v)$ generated by $\tilde N(F_v)$ and $\tilde N^-(F_v)$. It is normalized by $\tilde M(F_v)$. Every $y\in\tilde G(F_v)$ is a product of two points of the open cell $C=\tilde N^-\tilde M\tilde N$, because $C$ meets $yC^{-1}$ in a non-empty open set, which has a point over $F_v$. So $H_v$ is normal in $\tilde G(F_v)$, and the left invariance of $f$ under $H_v$ gives $f(gh)=f(ghg^{-1}g)=f(g)$ for $h\in H_v$. As $\vartheta$ is injective and equivariant, $\phi$ is fixed by $H_v$. The vectors of $\Omega_v$ fixed by $H_v$ form a subrepresentation, which is not $\Omega_v$ by (M2), hence is zero. So $\phi=0$.

This proves the first assertion of (b). The second follows from (a), since $\vartheta_{mX}(\phi)(h)=\vartheta_X(\phi)(m^{-1}h)$ for $m\in\tilde M(F)$.
\end{proof}

\subsection{The Whittaker coefficients of the lift}\label{ss:whittaker}
An element $x\in\mathfrak{J}$ is \emph{nilpotent} if $x^3=0$, that is, if $T_{\mathfrak{J}}(x)=S(x)=N_{\mathfrak{J}}(x)=0$. Then $x^\#=x^2$. For $t\in F^\times$ let $O_t=O_{\min}\cap p^{-1}(t,0,0,0)$.

\begin{lemma}[{\cite[Lemma~5.14(1)]{BHLS24}}]\label{lem:fiber}
The map $x\mapsto X_t(x)=(t,x,t^{-1}x^2,0)$ is a bijection, compatible with the action of $G'$, from the nilpotent elements of $\mathfrak{J}(F)$ to $O_t(F)$.
\end{lemma}

\needspace{4\baselineskip}
\begin{lemma}[{after \cite[Lemmas~5.1 and~5.14]{BHLS24}}]\label{lem:nilpotent}
\begin{enumerate}
\item The nilpotent elements $x\in\mathfrak{J}(F)$ with $x^2\ne0$ form one orbit of $G'(F)$. Let $x_0$ be one of them and $U'$ the unipotent radical of the Borel subgroup of $G'$ that stabilizes the flag $\ker x_0\subset\ker x_0^2$. There is a surjective homomorphism $c\colon U'\to\mathbb{G}_a$ with $ux_0u^{-1}=x_0+c(u)x_0^2$ for $u\in U'$. Its kernel $U'_0$ is the stabilizer of $x_0$ in $G'$, the map $U'(F)\to F$ is surjective, and $\psi\circ c$ is a generic character of $[U']$. All generic characters of $[U']$ are conjugate under the points over $F$ of the torus of the Borel subgroup.
\item The stabilizer in $G'$ of a nilpotent $x\ne0$ with $x^2=0$ contains as a normal subgroup the unipotent radical of a Borel subgroup of $G'$.
\item There is $d_0\in F^\times$ such that the element $e_\alpha(s)$ of $N_\alpha$ sends $(t,x,y,0)$ to $(t,x+d_0sy,y,0)$ when $T_{\mathfrak{J}}(x)=T_{\mathfrak{J}}(y)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b). If $x^3=0\ne x^2$, then $\ker x$ is the image of $x^2$ and is an isotropic line, with orthogonal $\ker x^2$. By Witt's theorem we may fix this flag. In a basis adapted to it, with Gram matrix antidiagonal with entries $1,d,1$, the entries of $x$ above the diagonal are $x_{12}=a$, $x_{23}=\bar a/d$, $x_{13}=b$ with $a\in K^\times$ and $b\in F$. A unitary unipotent $u$ with $u_{12}=p$ replaces $b$ by $b+\operatorname{Tr}_{K/F}(p\bar a)/d$, and the diagonal torus acts transitively on the values of $a$. So there is one orbit, and $c(u)$ is a non-zero multiple of $\operatorname{Tr}_{K/F}(p\bar a)$. The unitary elements among the invertible polynomials in $x_0$ are, up to scalars of norm $1$, the elements of $U'$ with $c(u)=0$. The generic characters of $[U']$ are the $\psi(\operatorname{Tr}_{K/F}(ep))$ with $e\in K^\times$, and the torus acts on $p$ through all of $K^\times$. Part (b) is \cite[Lemma~5.1]{BHLS24}.

(c) The coroot of $\alpha$ has the weights $3,1,-1,-3$ on the four summands of $\tilde X$. The subgroup $\SL_2$ of the root $\alpha$ commutes with $G'$, and the space $\mathfrak{J}_0$ of elements of trace zero is an absolutely irreducible representation of $G'$ that occurs in the second and third summands only. So these two copies of $\mathfrak{J}_0$ form a representation of $\SL_2\times G'$ isomorphic to the tensor product of the standard representation and $\mathfrak{J}_0$. The differential of $e_\alpha$ therefore maps the third summand to the second by a non-zero scalar $d_0$ on $\mathfrak{J}_0$, it maps the second copy of $\mathfrak{J}_0$ to zero in the first summand, and it annihilates the first summand, which $N_\alpha$ therefore fixes.
\end{proof}

Fix $t\in F^\times$ and $x_0$ as in \cref{lem:nilpotent}, and put $X_0=X_t(x_0)$. By (c) of the lemma, $uX_0=n(u)X_0$ for $u\in U'$, where $n(u)=e_\alpha(tc(u)/d_0)$ \cite[Lemma~5.14(2)]{BHLS24}, after \cite[Lemma~6.1]{GS03}, and $N_\alpha$ acts freely on the orbit of $X_0$ under $G'$. The elements $n(u)^{-1}u$ form a unipotent subgroup of the stabilizer of $X_0$ in $\tilde M$, so by \cref{lem:stab}
\begin{equation}\label{eq:graph}
\vartheta_{X_0}(\phi)(uh)=\vartheta_{X_0}(\phi)(n(u)h)\qquad(u\in U'(\A),\ h\in\tilde G(\A)).
\end{equation}

\needspace{4\baselineskip}
\begin{proposition}[{after \cite[(6.6)--(6.14) and (7.1)--(7.3)]{GS03} and \cite[Proposition~5.13]{BHLS24}}]\label{prop:unfold}
Let $\psi_\alpha$ be a character of $[N_\alpha]$, possibly trivial, and let $\psi_0$ be the character of $[N_0]$ that is $\psi_\alpha$ on $N_\alpha$ and $x\mapsto\psi(tx)$ on $N_\beta$. Let $\psi'=\psi_\alpha\circ n$, a character of $[U']$. For a cusp form $f$ on $G'(\A)$ let $W_f(g)=\int_{[U']}f(ug)\psi'(u)\,du$. Then for $\phi\in\Omega$
\[
\int_{[N_0]}\vartheta(\phi,f)(u)\psi_0(u)^{-1}\,du=\int_{U'_0(\A)\backslash G'(\A)}W_f(g)\,\vartheta_{X_0}(\phi)(g)\,dg,
\]
and the integral on the right converges absolutely. If $\psi_\alpha$ is trivial, both sides vanish.
\end{proposition}

\begin{proof}
We integrate first over $[U_\alpha]$. In (M3) and (M4) the first of the four coordinates of $\tilde X$ is dual to $N_\beta$. So for $h\in\tilde G(\A)$ the integral of $\vartheta(\phi)(nh)\psi_0(n)^{-1}$ over $[U_\alpha]$ is the sum of the $\vartheta_X(\phi)(h)$ over $X\in O_t(F)$, and the term $\vartheta(\phi)_{\tilde N}$ does not contribute because $t\ne0$. So the left side is
\[
\int_{[N_\alpha]}\psi_\alpha(m)^{-1}\int_{[G']}\sum_{X\in O_t(F)}\vartheta_X(\phi)(mg)f(g)\,dg\,dm.
\]
By \cref{lem:fiber} we may sort the $X$ by the orbits of $G'(F)$ on the nilpotent elements. Since $\vartheta_{\gamma^{-1}X}(\phi)(mg)=\vartheta_X(\phi)(m\gamma g)$ for $\gamma\in G'(F)$, the orbit of $X$, with stabilizer $G'_X$, contributes for each $m$ the integral of $\vartheta_X(\phi)(mg)f(g)$ over $G'_X(F)\backslash G'(\A)$.

The orbits of the $x$ with $x^2=0$ contribute zero, as in the proof of \cite[Proposition~5.13]{BHLS24}. By \cref{lem:stab} the function $g\mapsto\vartheta_X(\phi)(mg)$ is invariant on the left under $G'(\A)$ if $x=0$, and under $R(\A)$ if $x\ne0$, where $R\subset G'_X$ is the unipotent radical of \cref{lem:nilpotent}(b), and the integrals of the cusp form $f$ over $[G']$ and over $[R]$ are zero.

There remains the orbit of $x_0$, with $G'_X=U'_0$. By \eqref{eq:graph}, and since $c$ identifies $U'_0(F)\backslash U'(F)$ with $F$, the sum over this quotient unfolds the integral over $[N_\alpha]$ to an integral over $N_\alpha(\A)$, and the contribution is
\[
\int_{U'(F)\backslash G'(\A)}f(g)\,\Bigl(\int_{N_\alpha(\A)}\psi_\alpha(m)^{-1}\vartheta_{X_0}(\phi)(mg)\,dm\Bigr)dg.
\]
By \eqref{eq:graph} the inner integral is $\int_{U'_0(\A)\backslash U'(\A)}\psi'(u)^{-1}\vartheta_{X_0}(\phi)(ug)\,du$, and it is multiplied by $\psi'(u)$ when $g$ is replaced by $ug$ with $u\in U'(\A)$. Integrating over $[U']$ gives the formula. The same computation with $|\vartheta_X(\phi)|$ and $|f|$ in place of $\vartheta_X(\phi)$ and $f$, in which every step is allowed by Tonelli's theorem, proves the absolute convergence. The integral of $\sum_{X\in O_t(F)}|\vartheta_X(\phi)(mg)|\,|f(g)|$ over $[N_\alpha]\times[G']$ is finite by \cref{lem:bound}, applied to a compact set of representatives of $[N_\alpha]$ and a Siegel set of $G'(\A)$, and the rapid decrease of $f$. The orbit of $x_0$ contributes at most this amount, and the steps above turn its contribution into $\int_{U'(\A)\backslash G'(\A)}\bigl(\int_{[U']}|f(ug)|\,du\bigr)\Phi(g)\,dg$ with $\Phi(g)=\int_{U'_0(\A)\backslash U'(\A)}|\vartheta_{X_0}(\phi)(ug)|\,du$, a left $U'(\A)$-invariant function by \eqref{eq:graph}. Since $|W_f|$ is left $U'(\A)$-invariant and $|W_f(g)|\le\int_{[U']}|f(ug)|\,du$, the integral of $|W_f\,\vartheta_{X_0}(\phi)|$ over $U'_0(\A)\backslash G'(\A)$ is at most this. If $\psi_\alpha=1$ then $W_f$ is the constant term of $f$ along $U'$, which is zero.
\end{proof}

In this notation, a globally generic $\sigma$ (\cref{ss:fromB-theta}) has $W_f\ne0$ for some $f\in\sigma$ and some generic character of $[U']$, and then for all generic characters by \cref{lem:nilpotent}(a).

\needspace{4\baselineskip}
\begin{proof}[Proof of \cref{thm:intro-theta}\textup{(a)}]
Let $\psi_0$ be a generic character of $[N_0]$. The simple roots form a basis of the characters of $T$, so the generic characters of $[N_0]$ are conjugate under $T(F)$, and we may take $\psi_0$ as in \cref{prop:unfold} with $\psi_\alpha\ne1$. Then $\psi'$ is generic, and after a translation there is $f\in\sigma$ with $W_f(1)\ne0$. By \cref{prop:rank-one} there is $\phi$ with $\vartheta_{X_0}(\phi)(1)\ne0$. Let $\mathcal{Q}=U'_0(\A)\backslash G'(\A)$ and $h_0(g)=W_f(g)\vartheta_{X_0}(\phi)(g)$, a continuous integrable function on $\mathcal{Q}$ with $h_0(1)\ne0$. For $\tilde n\in\tilde N(\A)$ with image $a$ in $(\tilde N/Z)(\A)$ we have $\vartheta_{X_0}(\tilde n\phi)(g)=\psi(\langle g^{-1}X_0,a\rangle)\vartheta_{X_0}(\phi)(g)$. By \cref{prop:unfold} the coefficient of $\vartheta(\tilde n\phi,f)$ is
\[
I(a)=\int_{\mathcal{Q}}\psi(\langle g^{-1}X_0,a\rangle)\,h_0(g)\,dg,
\]
which is the Fourier transform of the image of the measure $h_0(g)\,dg$ under the map $j\colon g\mapsto g^{-1}X_0$ from $\mathcal{Q}$ to $\tilde X(\A)$. This map is continuous, and injective because the stabilizer of $X_0$ in $G'$ is $U'_0$. Let $C$ be a compact neighborhood of the identity coset with $\int_Ch_0\ne0$. Then $j(C)$ is compact with inverse image $C$, so the image measure is not zero, and a non-zero finite measure on $\tilde X(\A)$ has a non-zero Fourier transform. So $I(a)\ne0$ for some $a$.
\end{proof}

\needspace{6\baselineskip}
\subsection{The constant term along \texorpdfstring{$U_\alpha$}{U_α}}\label{ss:constant}

\begin{lemma}\label{lem:constant}
Let $\phi\in\Omega$, let $f$ be a cusp form on $G'(\A)$, and write $\vartheta(\phi)_{\tilde N}$ for the constant term of $\vartheta(\phi)$ along $\tilde N$. Then, for $g\in G_2(\A)$,
\[
\int_{[U_\alpha]}\int_{[G']}\vartheta(\phi)(ngg')f(g')\,dg'\,dn=\int_{[G']}\vartheta(\phi)_{\tilde N}(gg')f(g')\,dg'.
\]
\end{lemma}

\begin{proof}
By (M4) and (M3) the integral of $\vartheta(\phi)(nh)$ over $[U_\alpha]$ is $\vartheta(\phi)_{\tilde N}(h)$ plus the sum of the $\vartheta_X(\phi)(h)$ over the $X\in O_{\min}(F)$ with $p(X)=0$. We show that the orbit of each such $X$ under $G'(F)$ contributes zero to the integral against $f$.

The proof of \cite[Proposition~5.10]{BHLS24} applies to each realization of \cref{ss:hypothesis-C}, since it uses the realization only through \textup{(M1)} to \textup{(M4)}: the stabilizer of $X$ in $G'$ contains, as a normal subgroup, the unipotent radical of a Borel subgroup of $G'$ \cite[Lemma~5.11]{BHLS24}; by \cref{lem:stab} the function $\vartheta_X(\phi)$ is invariant under the adelic points of this radical, and unfolding the orbit as in \cref{prop:unfold} gives zero, because $f$ is a cusp form.

\end{proof}

\needspace{8\baselineskip}
\begin{lemma}\label{lem:factor}
Let $v$ be a finite place. For a smooth representation $\tau$ of $G'(F_v)$ let $\Theta_v(\tau)=((\Omega_v)_{\tilde N(F_v)}\otimes\tau)_{G'(F_v)}$, with subscripts denoting coinvariants, be its \emph{mini-theta lift}, as in \cite[Section~5.2]{BHLS24}; it is a representation of $M_\alpha(F_v)$. The space of the functions $m\mapsto\int_{[U_\alpha]}\vartheta(\phi,f)(nm)\,dn$ on $M_\alpha(\A)$, with $\phi\in\Omega$ and $f\in\sigma$, is as a representation of $M_\alpha(F_v)$ a quotient of a sum of copies of $\Theta_v(\sigma_v)$. If $\Theta_v(\sigma_v)=0$, the constant term of every function of $\Theta(\sigma)$ along $U_\alpha$ vanishes.
\end{lemma}

\begin{proof}
By \cref{lem:constant} the function attached to $(\phi,f)$ is the integral of $\vartheta(\phi)_{\tilde N}(mg')f(g')$ over $g'\in[G']$. It does not change when $\phi$ is replaced by $\tilde n\phi$ with $\tilde n\in\tilde N(\A)$, because $mg'$ normalizes $\tilde N(\A)$, nor when $(\phi,f)$ is replaced by $(g'_0\phi,g'_0f)$ with $g'_0\in G'(\A)$. So for fixed components outside $v$ the map from $\Omega_v\otimes\sigma_v$ factors through $\Theta_v(\sigma_v)$. The last assertion follows from $G_2(\A)=U_\alpha(\A)M_\alpha(\A)\mathcal{K}_2$ for a maximal compact subgroup $\mathcal{K}_2$ of $G_2(\A)$, since the constant term of $\vartheta(\phi,f)$ at $nmk$ is that of $\vartheta(k\phi,f)$ at $m$.
\end{proof}

The next lemma is what the lift from $\mathrm{PU}_3$ needs, at a place split in the quadratic extension (\cref{thm:intro-theta}(b)).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:local-split}
Let $v$ be a finite place with $K_v=F_v\times F_v$, and $\tau$ an irreducible smooth representation of $G'(F_v)=\PGL_3(F_v)$. If the Langlands parameter of $\tau$ does not contain the trivial character, then $\Theta_v(\tau)=0$. This holds if $\tau$ is unramified and $1$ is not an eigenvalue of its Satake class.
\end{lemma}

\begin{proof}
By (M5), and because the algebraic characters of $\tilde M$ are trivial on $G'$, the space $\Theta_v(\tau)$ is the sum of a twist of the coinvariants of $\tau$ under $G'(F_v)$ and of the coinvariants of $\Omega_{\tilde M,v}\otimes(\mu_2\circ\varkappa)\otimes\tau$. The first is zero when $\tau$ is not the trivial representation, whose parameter contains the trivial character. By \cref{lem:M5-split} the second is, up to the character $|\det m|^{s_0}$ and the automorphism $m\mapsto{}^tm^{-1}$, a quotient of the space $\mathcal Z(\tau)$ of $\GL_3(F_v)$-coinvariants of $\omega_{2,3}\otimes\tau$.

The space $\mathcal Z(\tau)$ is the big theta lift of $\tau^\vee$, a representation of $\GL_2(F_v)$ of finite length \cite[p.~718]{Min08}. If it is not zero it has an irreducible quotient $\pi_0$, and $\pi_0\otimes\tau^\vee$ is a quotient of $\omega_{2,3}$. By \cite[Th\'eor\`eme~1(2), p.~718]{Min08}, with $n=2$ and $m=3$, $\tau^\vee$ is then the Langlands quotient attached to the trivial character of $\GL_1(F_v)$ and to the contragredients of the data of $\pi_0$: in the normalization \cite[(1.4)]{Min08} of \cref{lem:M5-split}, the characters added there are $\nu^{-(m-n-1)/2},\dots,\nu^{(m-n-1)/2}$, here the single character $\nu^0$, and the twist $|\det m|^{s_0}$ of \cref{lem:M5-split} lies on $\GL_2(F_v)$. So the parameter of $\tau$ contains the trivial character.
\end{proof}

\needspace{5\baselineskip}
\begin{proposition}[{after \cite[Theorem~5.8]{BHLS24}}]\label{prop:cusp-criterion}
Let $\sigma$ be a cuspidal automorphic representation of $G'(\A)$. If the constant term along $U_\alpha$ of every function of $\Theta(\sigma)$ vanishes, then $\Theta(\sigma)$ consists of cusp forms. This holds in particular if $\Theta_v(\sigma_v)=0$ for one finite place $v$.
\end{proposition}

\begin{proof}
Let $\Phi\in\Theta(\sigma)$. Its constant term along $N_0$ is the constant term along $N_\alpha$ of its constant term along $U_\alpha$, so it is zero. Expand the constant term $\Phi_{U_\beta}$ along $[N_\beta]$: the constant term of this expansion is $\Phi_{N_0}=0$, and the other coefficients are Fourier coefficients of $\Phi$ along $N_0$ for characters trivial on $N_\alpha$ and not on $N_\beta$, which vanish by \cref{prop:unfold} with $\psi_\alpha$ trivial. So $\Phi_{U_\beta}=0$ and $\Phi$ is a cusp form. The last assertion is \cref{lem:factor}.
\end{proof}

\needspace{6\baselineskip}
\subsection{The classes of the lift}\label{ss:classes}

\begin{lemma}\label{lem:unramified}
Let $v$ be a finite place, and let $\pi$ and $\tau$ be irreducible smooth representations of $G_2(F_v)$ and $G'(F_v)$ such that $\pi\otimes\tau$ is a quotient of $\Omega_v$.
\begin{enumerate}
\item Let $K_v=F_v\times F_v$ and let $\tau$ be the unramified representation of $\PGL_3(F_v)$ with class $s\in\SL_3(\C)$. Then $\pi$ is the unramified representation whose class is the image of $s$ under the inclusion in $G_2(\C)$ of a subgroup $\SL_3(\C)$ whose roots are the long roots.
\item Let $K_v$ be the unramified quadratic extension of $F_v$, of residue characteristic at least $5$, and let $\tau$ be the normalized induction $I(\chi)$, from a Borel subgroup with torus $K_v^\times$, of an unramified unitary character $\chi$, with $z$ the value of $\chi$ at a uniformizer of $F_v$. Then $I(\chi)$ is irreducible, and $\pi$ is the unramified representation of $G_2(F_v)$ whose class acts on the space of $\std$ with the eigenvalues $1,-1,-1,\pm z^{1/2},\pm z^{-1/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \cite[Corollary~12]{GS04}. (b) This is the case of an unramified unitary character, which is invariant under $\operatorname{Gal}(K_v/F_v)$, of the description of the lift of a principal series in \cite[Introduction]{BS24}, which is stated there for characters that are not invariant; the proof below is that of \cite[Proposition~5.3(2)]{BS24}. Since \cref{thm:theta-classes}\textup{(b)} is used only at almost all places, we state \textup{(b)} for residue characteristic at least~$5$ and do not examine the others. The representation $I(\chi)$ is irreducible by \cite[Section~5.1]{BS24}. By Frobenius reciprocity there is a non-zero map, equivariant for $G_2(F_v)\times K_v^\times$, from the normalized Jacquet module of $\Omega_v$ along the unipotent radical of the Borel subgroup of $G'$ to $\pi\otimes\chi$. By \cite[Proposition~3.3]{BS24} this Jacquet module has a subrepresentation induced from $P_\beta(F_v)$ and from a Weil representation of $M_\beta(F_v)\times K_v^\times$, with a quotient on which a uniformizer of $F_v$, an element of $F_v^\times\subset K_v^\times$, acts by $q_v^{-2}$. This element acts on $\pi\otimes\chi$ by $z$, of absolute value $1$, so the map is not zero on the subrepresentation. By the second adjointness theorem, an irreducible quotient of the part of the Weil representation on which $K_v^\times$ acts by $\chi$ occurs in the Jacquet module of $\pi$ along the parabolic subgroup opposite to $P_\beta$. These quotients are the principal series of $\GL_2(F_v)$ attached to two unramified characters with values $a$ and $-a$ at a uniformizer, where $a^2=z^{\pm1}$ \cite[Section~3.4]{BS24}. The dual of $M_\beta$ is the Levi subgroup of $G_2(\C)$ containing a short root, and an element of it with eigenvalues $a,b$ has in $\std$ the eigenvalues $1,a^{\pm1},b^{\pm1},(a/b)^{\pm1}$. So $\pi$ is a subquotient of the unramified principal series of $G_2(F_v)$ with the class of the statement. This principal series is unitary, and it is irreducible by the theorem of Keys for $G_2$ \cite[p.~382]{Key82}, since reducibility there requires two distinct characters of order $2$, and $F_v^\times$ has only one non-trivial unramified character of order $2$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:summand}
Let $\sigma$ be a cuspidal automorphic representation of $G'(\A)$ such that $\Theta(\sigma)$ consists of cusp forms and contains a function with a non-zero Fourier coefficient along $N_0$ for a generic character. Then there is a globally generic cuspidal automorphic representation $\pi$ of $G_2(\A)$ such that $\pi_v\otimes\sigma_v^\vee$ is a quotient of $\Omega_v$ for every finite place $v$.
\end{proposition}

\begin{proof}
The functions of $\Theta(\sigma)$ are cuspidal of uniform moderate growth, hence rapidly decreasing \cite[Lemma~1.4]{Art80} and square integrable, and the same lemma applies to their right derivatives, which are cuspidal of uniform moderate growth and of the same level. The closure of $\Theta(\sigma)$ in the space of cusp forms is a Hilbert sum of irreducible representations $\pi_i$, with orthogonal projections $p_i$. Let $\Phi\in\Theta(\sigma)$ have a non-zero Whittaker coefficient. The projections commute with the derivatives and preserve the level, so $\sum_ip_i\Phi$ converges to $\Phi$ in every Sobolev norm, hence uniformly on compact sets. So the Whittaker coefficient of some $p_i\Phi$ is not zero, and $\pi=\pi_i$ is globally generic. The map $(\phi,f)\mapsto p_i\vartheta(\phi,f)$ is not zero, equivariant for $G_2(\A)$ acting on $\phi$, and invariant under the diagonal action of $G'(\A)$. Fixing the components outside a finite place $v$ and composing with a linear form on the components of $\pi$ outside $v$, we get a non-zero map from $\Omega_v\otimes\sigma_v$ to $\pi_v$, equivariant for $G_2(F_v)$ and invariant under $G'(F_v)$. As $\sigma_v$ is admissible, this is a non-zero map from $\Omega_v$ to $\pi_v\otimes\sigma_v^\vee$.
\end{proof}

\subsection{Proofs of the two theorems}\label{ss:theta-proofs}

\begin{proof}[Proof of \cref{thm:intro-theta}\textup{(b)}]
Let $v$ be a place as in the statement. Then $\Theta_v(\sigma_v)=0$ by \cref{lem:local-split}, and $\Theta(\sigma)$ consists of cusp forms by \cref{prop:cusp-criterion}.
\end{proof}

\begin{proof}[Proof of \cref{thm:theta-classes}]
By \cref{thm:intro-theta} the hypotheses of \cref{prop:summand} hold for $\sigma$. Let $\pi$ be the globally generic cuspidal automorphic representation that it gives, a summand of the closure of $\Theta(\sigma)$; for every finite $v$ the representation $\pi_v\otimes\sigma_v^\vee$ is a quotient of $\Omega_v$. At almost all split $v$ the representation $\sigma_v^\vee$ is unramified with class $c(\sigma_v)^{-1}$, so $c(\pi_v)$ is the image of $c(\sigma_v)^{-1}$ by \cref{lem:unramified}(a), and every semisimple element of $G_2(\C)$ is conjugate to its inverse. This gives \textup{(a)}. At an inert $v$ as in \textup{(b)}, of residue characteristic at least $5$, the contragredient of $I(\chi_v)$ is $I(\chi_v^{-1})$, and \cref{lem:unramified}(b) gives the eigenvalues of the statement, which do not change when $z$ is replaced by $z^{-1}$.
\end{proof}

\section[The residue on the quasi-split group of type \texorpdfstring{$E_6$}{E₆}]{The residue of the Eisenstein series on the quasi-split group of type \texorpdfstring{$E_6$}{E₆}}\label{sec:residue-E6}

This section proves \cref{lem:GS-quasi-split}, in the notation of \cref{ss:theta-inputs,ss:quasi-split-residue}. The constant term along the Borel subgroup is computed by the method of \cite[Section~5]{Gan00}, with \cite{BL24} for the continuation and \cite[Lemma~I.4.11]{MW95} for square integrability, and for the local components of the residue we pass to the simply connected covering group and follow the proof of \cite[Theorem~12.9]{GS05}. The Eisenstein series are taken on the space $I'(s)$ generated by the sections that are spherical at the complex places: the projection of these generators to an irreducible summand of the residues then contains a non-zero vector fixed by the maximal compact subgroup at each complex place, and by this vector the component there is identified from its infinitesimal character.

\emph{Notation.} Let $\tilde B=\tilde T\tilde U$ be the Borel subgroup of \cref{ss:quasi-split-residue}, with $\tilde T\subset\tilde M$ a maximal torus over $F$. Let $\alpha_1,\dots,\alpha_6$ be the simple roots of $\tilde T$ over an algebraic closure of $F$, numbered as in Bourbaki, so that $\alpha_2$ is joined to $\alpha_4$; the non-trivial automorphism of $K$ over $F$ fixes $\alpha_2$ and $\alpha_4$ and exchanges $\alpha_1$ with $\alpha_6$ and $\alpha_3$ with $\alpha_5$. Let $s_i$ be the reflection in $\alpha_i$, let $\rho$ be half the sum of the positive roots, and let $\operatorname{ht}(\gamma)=\langle\rho,\gamma^\vee\rangle$ be the height of a root $\gamma$. The simple roots of $\tilde M$ are the $\alpha_i$ with $i\ne2$, and $\varkappa$ is the highest root $\alpha_1+2\alpha_2+2\alpha_3+3\alpha_4+2\alpha_5+\alpha_6$, of height $11$, which is orthogonal to the roots of $\tilde M$. The other $20$ roots of $\tilde N$ have coefficient $1$ at $\alpha_2$, and we say that they have \emph{grade one}. For such a root $\gamma$ we have $\langle\varkappa,\gamma^\vee\rangle=1$, and $\varkappa-\gamma$ is again a root of grade one. The sum of the roots of $\tilde N$ is a multiple of $\varkappa$ with coefficient $22$ at $\alpha_2$, which gives $\delta_{\tilde P}=|\varkappa|^{11}$. The roots of grade one are the weights of an irreducible representation of $\tilde M$, so each of them other than the highest, $\gamma_{10}=\varkappa-\alpha_2$, becomes a root of grade one on adding some $\alpha_i$ with $i\ne2$. From the values $\langle\gamma,\alpha_i^\vee\rangle$ one finds that the only one of height $9$ is $\gamma_9=\gamma_{10}-\alpha_4$, and that those of height $8$ are $\gamma_9-\alpha_3$ and $\gamma_9-\alpha_5$, which the automorphism of $K$ exchanges. Put
\[
u=11s-\tfrac72,\qquad\lambda(u)=(9+u)\varkappa-\rho ,
\]
so that $u=0$ is the point $s=\tfrac{7}{22}$, and $\lambda(u)+\rho=(11s+\tfrac{11}{2})\varkappa$ is the inducing exponent, that of $|\varkappa|^{11s}\delta_{\tilde P}^{1/2}$. For $t\in\tilde T(\A)$ and $\mu$ in the complexified character group of $\tilde T$, invariant under the automorphism of $K$, we write $|t|^\mu$ for the corresponding quasicharacter, so that $\delta_{\tilde B}^{1/2}=|\cdot|^\rho$. A section $f_s$ of $I(s)$ satisfies $f_s(tng)=\chi_K(\varkappa(t))\,|t|^{\lambda(u)+\rho}f_s(g)$ for $t\in\tilde T(\A)$ and $n\in\tilde U(\A)$.

\emph{The constant term.} For a flat section $f$ of $I(s)$, the constant term of $E(s,f)$ along $\tilde U$ is, by \cite[(6.17)]{BL24},
\[
E_{\tilde B}(s,f)=\sum_wA(w,s)f_s,\qquad (A(w,s)f_s)(g)=\int_{\tilde U_w(\A)}f_s(w^{-1}ng)\,dn\quad(\Re s\text{ large}),
\]
where $w$ runs over the elements of the Weyl group of $\tilde T$ that commute with the automorphism of $K$ and map the positive roots of $\tilde M$ to positive roots, and $\tilde U_w$ is the product of the root subgroups of the positive roots $\gamma$ with $w^{-1}\gamma<0$. The function $A(w,s)f_s$ transforms on the left under $\tilde T(\A)$ by the character $(\chi_K\circ w\varkappa)\,|\cdot|^{w\lambda(u)+\rho}$. The operators $A(w,s)$ extend meromorphically and satisfy $A(w'w,s)=A(w',\cdot)A(w,s)$ \cite[Section~2.3, Theorem, (3) and~(5)]{BL24}.

For $w$ as in the sum let $\operatorname{Inv}(w)$ be the set of positive roots $\gamma$ with $w\gamma<0$; they are roots of $\tilde N$, and $\operatorname{Inv}(w)$ determines $w$. For $\Re s$ large $A(w,s)$ is the product of local operators $A_v(w,s)$ given by the same integrals, and each $A_v(w,s)$ is a composite of integrals over groups of rank one, one for each orbit of the automorphism of $K$ in $\operatorname{Inv}(w)$. Two roots of grade one exchanged by the automorphism are orthogonal: their sum has grade $2$ and an even coefficient at $\alpha_4$, so it is not $\varkappa$ and hence not a root, and their difference is not a root, since the automorphism of $K$ maps it to its negative and preserves the positive roots. For a root $\gamma$ of grade one fixed by the automorphism it is the integral for $\SL_2(F_v)$ and the character $\chi_{K,v}|\cdot|^{z}$ with $z=\langle\lambda(u),\gamma^\vee\rangle=9+u-\operatorname{ht}(\gamma)$; for $\varkappa$ it is the one for the character $|\cdot|^{7+2u}$; for a pair of roots of grade one exchanged by the automorphism it is the integral for $\SL_2(K\otimes_FF_v)$ and the character $|\cdot|^{z}$ of $(K\otimes_FF_v)^\times$, with the same $z$. These integrals converge absolutely when $\Re z>0$. Let $\Lambda_F$ and $\Lambda_K$ be the completed zeta functions of $F$ and $K$ and $\Lambda(z,\chi_K)$ the completed $L$-function of $\chi_K$, with local factors $L_v$. By the formula of Gindikin and Karpelevich the integral of rank one multiplies the section fixed by $\mathcal{K}_v$, at almost all $v$, by $L_v(z)/L_v(z+1)$, where $L_v$ is the local factor of $\Lambda(\cdot,\chi_K)$ for a fixed root of grade one, of $\Lambda_F$ for $\varkappa$, and of $\Lambda_K$ for a pair. So, writing $A^\circ_v(w,u)$ for $A_v(w,s)$ divided by the product of these local quotients over the orbits in $\operatorname{Inv}(w)$, and $r_w(u)$ for the product of the corresponding quotients $\Lambda(z)/\Lambda(z+1)$,
\begin{equation}\label{eq:A8-factor}
A(w,s)f_s=r_w(u)\,\bigotimes_vA^\circ_v(w,u)f_v\qquad\text{for }f=\otimes_vf_v,
\end{equation}
where $A^\circ_v(w,u)f_v=f_v$ (here and below, after restriction to $\mathcal{K}_v$) at almost all $v$, and $A^\circ_v(w,u)$ is holomorphic where all the $z$ have positive real part. Recall that $\Lambda_F$ and $\Lambda_K$ are holomorphic and non-zero for $\Re z>1$ with a simple pole at $z=1$, and that $\Lambda(z,\chi_K)$ is entire and does not vanish at $z=-1$, $0$, $1$ and $2$, since it does not vanish for $\Re z\ge1$ and has a functional equation.

Let $w_1=s_\varkappa$ be the reflection in $\varkappa$, which fixes the roots of $\tilde M$ and maps a root $\gamma$ of grade one to $\gamma-\varkappa$, and let $w_2=s_2w_1$ and $w_3=s_4w_2$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:A8-three}
Let $K$ be a field, and let $f=\otimes_vf_v$ be a flat section of $I(s)$ with $f_v$ fixed by $\mathcal{K}_v$ for almost all $v$.
\begin{enumerate}
\item At every point the order of the pole of $E(s,f)$ is that of $E_{\tilde B}(s,f)=\sum_wA(w,s)f_s$.
\item If $w\notin\{w_1,w_2,w_3\}$, then $A(w,s)f_s$ is holomorphic at $u=0$.
\item For $w\in\{w_1,w_2,w_3\}$ we have $A(w,s)f_s=r_w(u)\bigotimes_vA^\circ_v(w,u)f_v$ with $A^\circ_v(w,u)f_v=f_v$ for almost all $v$, where
\begin{gather*}
r_{w_3}(u)=\frac{\Lambda_K(1+u)}{\Lambda_K(2+u)}\,c(u),\\
r_{w_2}(u)=r_{w_3}(u)\frac{\Lambda(u,\chi_K)}{\Lambda(u+1,\chi_K)},\qquad r_{w_1}(u)=r_{w_3}(u)\frac{\Lambda(u-1,\chi_K)}{\Lambda(u+1,\chi_K)},
\end{gather*}
with $c$ holomorphic and non-zero near $u=0$. Each $r_{w_i}$ has a simple pole at $u=0$, and $A^\circ_v(w_3,u)f_v$ is holomorphic for $\Re u>-1$ at every place $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cite[Section~2.3, Theorem]{BL24} the series $E(s,f)$ extends to a meromorphic function of $s$ with values in the smooth functions of uniform moderate growth on $[\tilde G]$, and the leading coefficient of its Laurent expansion at a point $s_0$ is an automorphic form: it is of uniform moderate growth and right $\mathcal{K}$-finite, and an element $Z$ of the center of the enveloping algebra at the archimedean places, which acts on $E(s,f)$ by a scalar $p_Z(s)$ polynomial in $s$, acts on it by $p_Z(s_0)$. The cuspidal components of $E(s,f)$ \cite[Section~6.2]{BL24} along a standard parabolic subgroup other than $\tilde B$ vanish: by \cite[(6.18)]{BL24} they are obtained from the cuspidal components of $f_s$ along parabolic subgroups of $\tilde M$ whose Levi subgroup is not a torus, and these are zero because $f_s$ transforms under $\tilde M(\A)$ by a character, which is orthogonal to the cusp forms on such a Levi subgroup. If $E(s,f)$ has a pole of order $m$ at $s_0$, the cuspidal components of its leading coefficient along these parabolics vanish as well, since the integrals against rapidly decreasing test functions commute with extracting the coefficient of $(s-s_0)^{-m}$. An automorphic form all of whose cuspidal components vanish is zero \cite[Section~6.2, Proposition]{BL24}. Hence the order of the pole of $E(s,f)$ at a point is that of its constant term along $\tilde U$, which is $E_{\tilde B}(s,f)$.

(b) and (c). Let $w$ be as in the sum. If $\gamma\in\operatorname{Inv}(w)$ has grade one and $\gamma-\alpha_i$ is a root for some $i\ne2$, then $w(\gamma-\alpha_i)=w\gamma-w\alpha_i$ is negative, so $\gamma-\alpha_i\in\operatorname{Inv}(w)$. Since $w$ commutes with the automorphism of $K$, the set $\operatorname{Inv}(w)$ contains both roots of height $8$ or neither. If neither, it contains no root of grade one of height at least $8$, so $\Re z\ge2+\Re u$ for all its roots when $u$ is near $0$, and $A(w,s)f_s$ is holomorphic at $u=0$ by \eqref{eq:A8-factor}. If both, it contains all roots of grade one of height at most $8$, and $\varkappa=(\gamma_9-\alpha_3)+(\alpha_2+\alpha_3+\alpha_4)$; and if it contains $\gamma_{10}$ it contains $\gamma_9$. So $w$ is one of three elements, for which $\operatorname{Inv}(w)$ is the set of all roots of $\tilde N$, this set without $\gamma_{10}$, and this set without $\gamma_{10}$ and $\gamma_9$. They are $w_1$, $w_2$ and $w_3$ in this order, since $w_1\gamma_{10}=-\alpha_2$ and $w_2\gamma_9=-\alpha_4$. The roots in $\operatorname{Inv}(w_3)$ have $\Re z\ge1+\Re u$ for $u$ near $0$, with equality for the pair of height $8$ only, and the roots $\gamma_9$ and $\gamma_{10}$ are fixed and have $z=u$ and $z=u-1$. This gives the formulas for $r_{w_3}$, $r_{w_2}$ and $r_{w_1}$ in \textup{(c)}, with $c$ holomorphic and non-zero near $u=0$. Each $r_{w_i}$ has a simple pole at $u=0$, and $A^\circ_v(w_3,u)$ is holomorphic for $\Re u>-1$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:A8-local}
Let $v$ be a place of $F$ and $f_v$ a flat section of $I_v(s)$.
\begin{enumerate}
\item If $v$ is not complex, then $A^\circ_v(w_2,u)f_v$ and $A^\circ_v(w_1,u)f_v$, restricted to $\mathcal{K}_v$, are holomorphic at $u=0$.
\item If $v$ is complex and $f_v$ is fixed by $\mathcal{K}_v$, then $A^\circ_v(w,u)f_v=f_v$ on $\mathcal{K}_v$ for every $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) This is the formula of Gindikin and Karpelevich.

(a) Let $v$ be a place that is not complex; all functions are restricted to $\mathcal{K}_v$. Write $k=F_v$, $\eta=\chi_{K,v}$ and $L(z,\eta)$ for the local factor of $\Lambda(z,\chi_K)$. Let $h_u=A^\circ_v(w_3,u)f_v$. It is a holomorphic family for $\Re u>-1$, whose restrictions to $\mathcal{K}_v$ lie in a space of smooth functions of finite dimension. Since $w_3\varkappa=-\varkappa+\alpha_2+\alpha_4$ and $w_3\lambda(u)=(2-u)\varkappa-\rho-(1-u)\alpha_2+u\alpha_4$, we have, for $a\in k^\times$,
\[
h_u(\alpha_2^\vee(a)g)=h_u(g),\qquad h_u(\alpha_4^\vee(a)g)=\eta(a)|a|^{1+u}h_u(g).
\]
Moreover $h_u$ is left invariant under the root subgroups of $\pm\alpha_2$. Indeed $w_3^{-1}\alpha_2=\alpha_4$, so $w_3^{-1}$ conjugates them to the root subgroups of $\pm\alpha_4$, under which $f_v$ is left invariant, and they normalize $\tilde U_{w_3}$ and preserve its Haar measure: if $\gamma\ne\alpha_2$ is a positive root with $w_3^{-1}\gamma<0$ and $\gamma\pm\alpha_2$ is a root, then $\gamma\pm\alpha_2$ is positive and $w_3^{-1}(\gamma\pm\alpha_2)=w_3^{-1}\gamma\pm\alpha_4$ is negative. Let $\iota\colon\SL_3\to\tilde G$ be the homomorphism onto the subgroup generated by the root subgroups of $\pm\alpha_2$ and $\pm\alpha_4$ for which these are the roots $e_1-e_2$ and $e_2-e_3$ of the diagonal torus and the upper triangular unipotent matrices map to $\tilde U$. For fixed $g$ the function $x\mapsto h_u(\iota(x)g)$ on $\SL_3(k)$ is left invariant under the stabilizer of the row $(0,0,1)$, so
\[
h_u(\iota(x)g)=D_u((0,0,1)x)
\]
for a smooth function $D_u$ on $k^3\smallsetminus\{0\}$, holomorphic in $u$, with $D_u(ab)=\eta(a)|a|^{-1-u}D_u(b)$ for $a\in k^\times$ and $b\in k^3\smallsetminus\{0\}$.

We use the following fact about the integral $\int_{|r|<1}\phi(r)\eta(r)|r|^{t-1}\,dr$, for a function $\phi$ that is smooth near the closed unit ball of $k$: it converges for $\Re t>0$ and is the product of $L(t,\eta)$ and a function holomorphic in $t$, and in $u$ if $\phi$ depends holomorphically on $u$. This follows from the expansion of $\phi$ at $0$, by Taylor's formula if $v$ is archimedean and because $\phi$ is locally constant if $v$ is finite. Now $w_2=s_4w_3$, and for $\Re u>0$ the integral of rank one for $s_4$ applied to $h_u$ is, up to sign,
\[
\int_kD_u(0,1,x)\,dx=\int_{|x|\le1}D_u(0,1,x)\,dx+\int_{|r|<1}\eta(r)|r|^{u-1}D_u(0,r,1)\,dr ,
\]
by the substitution $r=1/x$. By the fact, with $t=u$, its quotient by $L(u,\eta)$ is holomorphic for $\Re u>-1$, and so is $A^\circ_v(w_2,u)f_v$, which is this quotient times $L(u+1,\eta)$. For $w_1=s_2s_4w_3$ we take the two integrals together: dividing the integral for $s_2$ by its own quotient would bring in the pole of $L(u,\eta)$ at $u=0$ when $\eta$ is trivial. The positive roots $\gamma$ with $(s_2s_4)^{-1}\gamma<0$ are $\alpha_2$ and $\alpha_2+\alpha_4$, so for $\Re u>1$ the composite of the two integrals applied to $h_u$ is, up to sign, $\int_{k^2}D_u(1,x,y)\,dx\,dy$. The part with $|x|,|y|\le1$ is holomorphic in $u$. On the part with $|x|>1$ and $|y|\le|x|$ put $r=1/x$ and $z=y/x$, so that $dx\,dy=|r|^{-3}dr\,dz$ and the integral is
\[
\int_{|z|\le1}\int_{|r|<1}\eta(r)|r|^{u-2}D_u(r,1,z)\,dr\,dz ,
\]
and the remaining part, with $|y|>1$ and $|x|<|y|$, is treated in the same way with $x$ and $y$ exchanged. By the fact, with $t=u-1$, the quotient of the composite by $L(u-1,\eta)$ is holomorphic for $\Re u>-1$. The two local quotients for $s_4$ and $s_2$ are $L(u,\eta)/L(u+1,\eta)$ and $L(u-1,\eta)/L(u,\eta)$, with product $L(u-1,\eta)/L(u+1,\eta)$, so $A^\circ_v(w_1,u)f_v$ is holomorphic at $u=0$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:A8-sc}
Let $\mathrm{pr}\colon G_{\mathrm{sc}}\to\tilde G$ be the simply connected covering group, $P_{\mathrm{sc}}=\mathrm{pr}^{-1}(\tilde P)$, and $I^{\mathrm{sc}}_v(s)$ the representation of $G_{\mathrm{sc}}(F_v)$ induced with normalization from the pull-back to $P_{\mathrm{sc}}(F_v)$ of $(\chi_K\circ\varkappa)\,|\varkappa|^{11s}$.
\begin{enumerate}
\item For every field $k\supset F$ we have $\tilde G(k)=\mathrm{pr}(G_{\mathrm{sc}}(k))\tilde T(k)$, and $\mathrm{pr}$ induces a bijection of $P_{\mathrm{sc}}(k)\backslash G_{\mathrm{sc}}(k)$ onto $\tilde P(k)\backslash\tilde G(k)$. Hence $f\mapsto f\circ \mathrm{pr}$ identifies $I_v(s)$, as a representation of $G_{\mathrm{sc}}(F_v)$, with $I^{\mathrm{sc}}_v(s)$, and $E(s,f)\circ \mathrm{pr}$ is the Eisenstein series of $f\circ \mathrm{pr}$.
\item Let $v$ be finite. The largest proper subspace $J_v$ of $I_v(\tfrac{7}{22})$ stable under $G_{\mathrm{sc}}(F_v)$ \cite[Proposition~12.5]{GS05} is stable under $\tilde G(F_v)$ and contains every proper subspace stable under $\tilde G(F_v)$. So $\Omega_v=I_v(\tfrac{7}{22})/J_v$ is the unique irreducible quotient of $I_v(\tfrac{7}{22})$, and $\Omega_v\circ \mathrm{pr}$ is the unique irreducible quotient $\Omega^{\mathrm{sc}}_v$ of $I^{\mathrm{sc}}_v(\tfrac{7}{22})$.
\item Let $v$ be archimedean. Then $\mathrm{pr}$ is surjective on the points over $F_v$, so the pull-back by $\mathrm{pr}$ of an irreducible representation of $\tilde G(F_v)$, or of its Lie algebra and maximal compact subgroup, is irreducible.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first assertion holds by the Bruhat decomposition, and it gives the bijection. The other two assertions follow.

(b) By \cite[Proposition~12.5]{GS05} and duality, $I_v(\tfrac{7}{22})$ has a largest proper subspace $J_v$ stable under $G_{\mathrm{sc}}(F_v)$, with quotient $\Omega_v^{\mathrm{sc}}$. The image of $G_{\mathrm{sc}}(F_v)$ is normal in $\tilde G(F_v)$, so $J_v$ is stable under $\tilde G(F_v)$ and contains every proper subspace stable under $\tilde G(F_v)$. Hence $\Omega_v=I_v(\tfrac{7}{22})/J_v$ is the unique irreducible quotient, and $\Omega_v\circ \mathrm{pr}=\Omega_v^{\mathrm{sc}}$.

(c) The center of $G_{\mathrm{sc}}$ has order $3$, so $\mathrm{pr}$ is surjective on the points over $F_v$.
\end{proof}

\begin{proof}[Proof of \cref{lem:GS-quasi-split}]
\emph{The pole.} By \cref{lem:A8-three,lem:A8-local}, the identity \eqref{eq:A8-factor}, whose two sides are meromorphic, shows that $E_{\tilde B}(s,f)$, and so $E(s,f)$, has at most a simple pole at $s=\tfrac{7}{22}$ for every flat section $f$ fixed by $\mathcal{K}_v$ at the complex places. The same follows for every $f$ in $I'(s)$, since $E(s,f)$ commutes with the translations that define $I'(s)$. At the complex places the formula of Gindikin and Karpelevich takes the place of the local analysis of \cref{lem:A8-local}\textup{(a)} for these sections.

\emph{Proof of \textup{(a)}.} It remains to find $f$ with a non-zero residue. At almost all $v$ let $f_v$ be the section fixed by $\mathcal{K}_v$, so that $A^\circ_v(w_3,0)f_v=f_v$. At a split archimedean place $\chi_{K,v}$ is trivial and the section fixed by $\mathcal{K}_v$ is positive, so $A_v(w_3,s)f_v$, a convergent integral at $u=0$, is not zero. At any other place we argue as in \cite[Lemma~5.6]{Gan00}. The group $w_3^{-1}\tilde U_{w_3}w_3$ lies in the unipotent radical opposite to $\tilde N$, so $n\mapsto\tilde P(F_v)w_3^{-1}n$ embeds $\tilde U_{w_3}(F_v)$ in $\tilde P(F_v)\backslash\tilde G(F_v)$ as a closed subset of an open cell. Let $C$ be a compact neighborhood of $1$ in the group of $F_v$-points of that radical. A smooth function that transforms on the left as the elements of $I_v(\tfrac{7}{22})$ do, is supported in $\tilde P(F_v)Cw_3^{-1}$, is non-negative on $Cw_3^{-1}$ and is positive at $w_3^{-1}$ has a non-zero image under $A_v(w_3,s)$ at $u=0$. If $v$ is finite it is $\mathcal{K}_v$-finite. If $v$ is archimedean the integral is continuous for the uniform norm on $\mathcal{K}_v$, in which the $\mathcal{K}_v$-finite elements are dense, so some $\mathcal{K}_v$-finite element has a non-zero image. We take for $f_v$ the flat section with this value at $s=\tfrac{7}{22}$. For the resulting $f$ the term of $w_3$ has a non-zero residue at $u=0$, by \eqref{eq:A8-factor}. As the poles are simple, the residues of the terms of $w_1$, $w_2$ and $w_3$ transform under $\tilde T(\A)$ by the characters $(\chi_K\circ w_i\varkappa)\,|\cdot|^{w_i\lambda(0)+\rho}$, where
\[
w_1\lambda(0)=2\varkappa-\rho,\qquad w_2\lambda(0)=w_3\lambda(0)=2\varkappa-\rho-\alpha_2,
\]
and $w_1\varkappa=-\varkappa$, $w_2\varkappa=-\varkappa+\alpha_2$, $w_3\varkappa=-\varkappa+\alpha_2+\alpha_4$. These three characters are distinct: the first differs from the others in absolute value, and the last two differ by $\chi_K\circ\alpha_4$, which is not trivial on $\alpha_2^\vee(\A^\times)$ because $K$ is a field. Distinct characters are linearly independent, so the residue of $E_{\tilde B}(s,f)$ is not zero.

\emph{Proof of \textup{(b)}.} Let $f$ be in $I'(s)$. The residue $\Phi=\mathcal{R}(f)$ is an automorphic form whose cuspidal components along the standard parabolic subgroups other than $\tilde B$ vanish. Its cuspidal support along $\tilde B$ consists of characters whose real parts are among the $w_i\lambda(0)$ above, which in the basis $\alpha_1,\dots,\alpha_6$ have the coefficients $(-6,-7,-11,-15,-11,-6)$ and $(-6,-8,-11,-15,-11,-6)$; their restrictions to the maximal split torus are combinations of the relative simple roots with negative coefficients, and the translations that define $I'(s)$ do not change them. So $\Phi$ is square integrable \cite[Lemma~I.4.11]{MW95}.

\emph{Proof of \textup{(c)}.} The map $\mathcal{R}$ commutes with the translations that define $I'(s)$ \cite[Section~12.7]{GS05}, and as the pole is at most simple the center of the enveloping algebra acts on every $\mathcal{R}(f)$ by the infinitesimal character of $\lambda(0)$; so the space $\mathcal{A}$ of the $\mathcal{R}(f)$, $f\in I'(s)$, is a space of automorphic forms with a fixed infinitesimal character, hence admissible, and by (b) it is unitary for the inner product of $L^2([\tilde G])$. So it is a direct sum of irreducible representations, and for a summand $\pi\cong\bigotimes'_v\pi_v$ and $v$ not complex, $\pi_v$ is an irreducible quotient of $I_v(\tfrac{7}{22})$: at such $v$ every flat section of $I_v(s)$ is the component at $v$ of elements of $I'(s)$, whose Eisenstein series have at most a simple pole at $s=\tfrac{7}{22}$, so $\mathcal{R}$ vanishes on the sections whose component at $v$ vanishes at $s=\tfrac{7}{22}$.

Let $G$ be $\tilde G$ or $G_{\mathrm{sc}}$, and let $\Phi$ be a smooth vector of a closed $G(\A)$-stable subspace of $L^2([G])$, fixed by a compact open subgroup $\mathcal{K}'$ of $G(\A_f)$. For $\varpi$ sufficiently positive the weight $w_\varpi^{-2}$ of \cite[Section~7.3]{BL24} is bounded on a Siegel domain, so $L^2([G])$ lies, continuously and $G(\A)$-equivariantly, in the space $\mathfrak H^\varpi([G])$ of \cite[Section~7.4]{BL24}. Hence $\Phi$ is a smooth vector of $\mathfrak H^\varpi([G])$ fixed by $\mathcal K'$, and so it has uniform moderate growth \cite[Section~7.4, after the Lemma]{BL24}.

Let $\mathrm{pr}$, $P_{\mathrm{sc}}$ and $I_v^{\mathrm{sc}}(s)$ be as in \cref{lem:A8-sc}. Let $\mathcal{A}_{\mathrm{sc}}$ be the space of the functions $\Phi\circ \mathrm{pr}$ on $[G_{\mathrm{sc}}]$ with $\Phi\in\mathcal{A}$. They are residues of Eisenstein series on $G_{\mathrm{sc}}$, and the proof of (b), which uses only the roots, shows that they are square integrable. So $\mathcal{A}_{\mathrm{sc}}$ is a direct sum of irreducible representations $\pi'$, and each $\pi'_v$ with $v$ finite is an irreducible quotient of $I_v^{\mathrm{sc}}(\tfrac{7}{22})$. The proof of \cite[Theorem~12.9]{GS05} applies to $\pi'$: for finite $v$ the representation $\pi'_v$ is the unique irreducible quotient $\Omega_v^{\mathrm{sc}}$ of $I_v^{\mathrm{sc}}(\tfrac{7}{22})$ \cite[Proposition~12.5]{GS05}, at a finite place that splits in $K$ it is minimal \cite[Theorem~12.3]{GS05}, and then $\pi'_v$ is minimal at every finite and every real place \cite[Theorem~5.4, Corollaries~5.8 and~11.10]{GS05}; here \cite[Theorem~5.4]{GS05} is applied to the smooth vectors of the closure of $\pi'$ in $L^2([G_{\mathrm{sc}}])$, which are automorphic forms by the argument on uniform moderate growth above, with $G=G_{\mathrm{sc}}$. Let $v$ be complex. The space $\mathcal{A}_{\mathrm{sc}}$ is spanned by the translates of functions fixed by the maximal compact subgroup at $v$, namely the $\mathcal{R}(f)\circ \mathrm{pr}$ with $f_v$ fixed by $\mathcal{K}_v$, so $\pi'_v$ is spherical; since the pole is simple, the center of the enveloping algebra acts on it by the infinitesimal character of $\lambda(0)$ on both factors, which is that of the Joseph ideal. Hence $\pi'_v$ is the minimal representation $\pi_0$ of \cite[Section~12.1]{GS05}, as in \cite[Section~12.2]{GS05}.

Let $v$ be finite, and let $J_v$ and $\Omega_v$ be as in \cref{lem:A8-sc}\textup{(b)}, so that $\pi_v\cong\Omega_v$. Complex conjugation of functions preserves $I_v(\tfrac{7}{22})$, since $\chi_K$ has real values, so $\Omega_v$ is isomorphic to its complex conjugate, which is its contragredient because $\pi_v$ is unitary. The contragredient of $I_v(\tfrac{7}{22})$ is $I_v(-\tfrac{7}{22})$, so $\Omega_v$ is isomorphic to the unique irreducible subrepresentation of $I_v(-\tfrac{7}{22})$. Now $I_v(-\tfrac{7}{22})$ is induced without normalization from $(\chi_{K,v}\circ\varkappa)\,|\varkappa|^2$, and its unique irreducible subrepresentation is the minimal representation of \cite[Section~8.1]{GS22}.

Let $v$ be archimedean. By \cref{lem:A8-sc}\textup{(c)}, $\pi_v\circ \mathrm{pr}$ is irreducible. As a representation of the Lie algebra and the maximal compact subgroup at $v$, the space $\pi$ is a sum of copies of $\pi_v$ and $\mathcal{A}_{\mathrm{sc}}$ is a sum of copies of the $\pi'_v$. For a non-zero $\Phi\in\pi$ there is $g\in\tilde G(\A_f)$ such that $x\mapsto\Phi(\mathrm{pr}(x)g)$ is not zero on $G_{\mathrm{sc}}(\A)$, because $\mathrm{pr}$ is surjective at the archimedean places, and for every $\Phi'\in\pi$ the function $x\mapsto\Phi'(\mathrm{pr}(x)g)$ lies in $\mathcal{A}_{\mathrm{sc}}$, because $\mathcal{A}$ is stable under $\tilde G(\A_f)$. This gives a non-zero map from $\pi$ to $\mathcal{A}_{\mathrm{sc}}$ that commutes with the Lie algebra and the maximal compact subgroup at $v$. So $\pi_v\circ \mathrm{pr}$ is isomorphic to some $\pi'_v$, and is minimal.

\emph{Proof of \textup{(d)}.} Write $k=F_v$. The group $\tilde N$ is the same for $G_{\mathrm{sc}}$ and for $\tilde G$, and $\Omega_v\circ \mathrm{pr}$ is minimal. The lines in $O_{\min}$ form a flag variety of $\tilde M$, so $\mathrm{pr}(M_{\mathrm{sc}}(k))$ is transitive on its points over $k$, where $M_{\mathrm{sc}}=\mathrm{pr}^{-1}(\tilde M)$. Let $X_{-\alpha_2}\in\tilde X(k)$ be a vector of weight $-\alpha_2$, the highest weight of $\tilde X$. Since $\alpha_4^\vee(a)$ multiplies $X_{-\alpha_2}$ by $a$, the set $O_{\min}(k)$ is the orbit of $X_{-\alpha_2}$ under $\mathrm{pr}(M_{\mathrm{sc}}(k))$, and we may take $X=X_{-\alpha_2}$. The space $L$ of coinvariants has dimension $1$ \cite[Proposition~11.5(ii)]{GS05}, and the stabilizer of $X$ in $M_{\mathrm{sc}}(k)$ acts on it by a character of $k^\times$ composed with $\varkappa$ \cite[Section~11.6 and Proposition~11.7]{GS05}. Let $\xi$ be the character by which the stabilizer $\tilde M_X(k)$ of $X$ in $\tilde M(k)$ acts on $L$. The cocharacter $c=\alpha_2^\vee+2\alpha_4^\vee$ of $\tilde T$ satisfies $\langle\alpha_2,c\rangle=0$ and $\langle\varkappa,c\rangle=1$, so $c(k^\times)\subset\tilde M_X(k)$ and $\varkappa\circ c$ is the identity. It therefore suffices to show that $\xi(m)=1$ for $m\in\tilde M_X(k)$ with $\varkappa(m)=1$, and then $\mu=\xi\circ c$.

The stabilizer of the line $kX_{-\alpha_2}$ in $\tilde M$ is a parabolic subgroup $Q_0$ containing $\tilde B\cap\tilde M$, which acts on the line by $-\alpha_2$, and $Q_0(k)=\mathrm{pr}(Q_{0,\mathrm{sc}}(k))\tilde T(k)$ by the Bruhat decomposition, with $Q_{0,\mathrm{sc}}=\mathrm{pr}^{-1}(Q_0)$. The cocharacters $\alpha_2^\vee$ and $\alpha_4^\vee$ of the maximal torus of $G_{\mathrm{sc}}$ give all values of the pair $(\alpha_2,\varkappa)$ on its points over $k$, since $\alpha_2^\vee(x)\alpha_4^\vee(y)$ has the values $(x^2y^{-1},x)$. So $m=\mathrm{pr}(m')t$ with $m'\in M_{\mathrm{sc}}(k)$ fixing $X$, $\varkappa(\mathrm{pr}(m'))=1$, and $t\in\tilde T(k)$ with $\alpha_2(t)=\varkappa(t)=1$. Then $\xi(\mathrm{pr}(m'))=1$, and it remains to see that $\xi(t)=1$. A lift of $t$ to the torus of $G_{\mathrm{sc}}$ over an algebraic closure is determined up to the center, of order $3$, so its cube is defined over $k$; hence $t^3=\mathrm{pr}(t')$ with $t'$ in the stabilizer of $X$ in $M_{\mathrm{sc}}(k)$ and $\varkappa(\mathrm{pr}(t'))=1$, and $\xi(t)^3=1$. On the other hand, complex conjugation of functions preserves $I_v(\tfrac{7}{22})$ and $J_v$ and commutes with $\tilde G(k)$, so it induces an antilinear bijection of $\Omega_v$, which maps $L$ onto the space of coinvariants for $\psi_X^{-1}=\psi_{-X}$. The element $a=\alpha_4^\vee(-1)$ of $\tilde T(k)$ maps $X$ to $-X$, so $\Omega_v(a)$ maps that space back onto $L$. The composite is an antilinear bijection of the line $L$ that commutes with $t$, so $\xi(t)$ is real. Being a cube root of $1$, it is $1$.
\end{proof}
\appendix
\addtocontents{toc}{\protect\addvspace{\medskipamount}}
\section{Lines in the Lean library}\label{sec:lean-lines}

Line numbers are those of \texttt{Challenge.lean} at commit \texttt{9924a353b} of \cite{gln}. The declarations cited in \cref{sec:hypD} are at the following lines, grouped under the items of the list.\par
\begingroup\small\smallskip
\providecommand{\conrow}[2]{\noindent\hspace*{0.08\textwidth}\makebox[0.42\textwidth][l]{\texttt{#1}}#2\par}%
\providecommand{\congroup}[1]{\par\needspace{3\baselineskip}\smallskip\noindent\hspace*{0.04\textwidth}\emph{#1}\par}%
\congroup{The two descriptions}
\conrow{Param.OneGroup}{23510--23512}
\providecommand{\conrow}[2]{\noindent\hspace*{0.08\textwidth}\makebox[0.42\textwidth][l]{\texttt{#1}}#2\par}%
\providecommand{\congroup}[1]{\par\needspace{3\baselineskip}\smallskip\noindent\hspace*{0.04\textwidth}\emph{#1}\par}%
\congroup{The group}
\conrow{Langlands}{20135--20150}
\conrow{Shape.Shape}{20906--20914}
\conrow{}{\texttt{split} and \texttt{components} at 20907--20908}
\conrow{LocalLanglandsTheory.Datum}{9804--9829}
\conrow{Param.Identifies}{23384--23393}
\conrow{Grp}{22988}
\congroup{Frobenius elements}
\conrow{Datum.loc, Datum.Weil}{9848--9851}
\conrow{Deg}{9801--9802}
\conrow{WeilDeligneTheory.T.Weil}{2349--2365}
\conrow{Param.LocalMaps}{23078--23080}
\conrow{Datum.P}{9812}
\conrow{Datum.w\_mul, Datum.w\_gal}{9815--9816}
\conrow{Datum.s}{9818}
\conrow{WeilDeligneTheory.T.Weil.dense}{2356}
\congroup{The unitary correspondence}
\conrow{Param.Bijection}{23082--23089}
\conrow{IsAttachedParameter}{9956}
\conrow{Datum.Laws}{9876--9888}
\conrow{Datum.Laws.unique}{9879--9880}
\conrow{Datum.Unr}{9863}
\congroup{The Weil group}
\conrow{Weil2.Candidate}{21396--21403; $\mathrm{artin}_E$ at 21403}
\conrow{Abelianises}{21421--21426; conjugation at 21426}
\conrow{ArtinLaw}{21429--21430}
\conrow{Weil2.Candidate.IsWeil}{21432--21440}
\conrow{}{transfer at 21437--21439, intersection at 21440}
\conrow{Matches}{21456--21457}
\conrow{Weil2.Candidate.IsQuotient}{21459--21465}
\conrow{Free.law}{21555--21556}
\conrow{Weil2.Shape.quotient}{21564--21565}
\conrow{LanglandsGroupOverWeilGroup}{32209--32212}
\conrow{IsFinMap.artin}{32095}
\conrow{IsTied.fin}{32113}
\conrow{weilReciprocityMap}{1336--1337}
\conrow{WeilDeligneTheory.T.Rec}{2380--2389; \texttt{val} at 2384}
\conrow{Param.Characters}{23109--23113; local images at 23111}
\congroup{The Ramanujan property}
\conrow{Model.Ramanujan}{23632}
\conrow{Results.ramanujan\_selberg}{37630; for every number field}
\congroup{The archimedean places}
\conrow{FunctorialLifts.Lifts}{32764--32772; the clauses used at 32764--32765}
\conrow{FunctorialLifts.IsLift, IsWeakLift}{32302--32308}
\conrow{HasFrobeniusEigenvalues}{9400--9401}
\conrow{Along.frobenius}{32811}
\conrow{FunctorialLifts.One}{32292}
\conrow{Model.Forms}{23593--23597}
\congroup{Galois representations}
\conrow{Model.AdicReciprocity}{23721--23730}
\conrow{Geometric, Algebraic, Matching}{23677--23714}
\conrow{Place.Compatibility}{32017--32018}
\conrow{IsCompatible.hodgeTate}{32000--32002}
\conrow{IsHodgeBasis}{31961--31962}
\conrow{Field.HasWeights}{24131--24135}
\congroup{Extensions of the ground field}
\conrow{Datum.IsLanglands}{9890}
\conrow{Param.OverField}{23120--23128}
\conrow{GlobalCorrespondence}{23132--23133}
\conrow{AllSums.Groups}{32671--32674}
\conrow{Model.Ramanujan}{23632}
\conrow{Results.ramanujan\_selberg}{37630; for every number field}
\congroup{Infinitesimal characters}
\conrow{Cusp.inf}{844--848}
\conrow{complexQuasiCharacter}{8734}
\endgroup
\needspace{10\baselineskip}
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}\addcontentsline{toc}{section}{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Data availability}
No data or programs are used in this paper. The computations behind \cite{Jas26a} are in the record cited there.

\subsection*{Versions}
A first version, a single paper \cite{Jas26v1} that this paper, \cite{Jas26a} and \cite{Jas26b} replace, was posted on December 30, 2026.

\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}